\documentclass[11pt,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xcolor}
\usepackage[letterpaper,margin=1in,top=1in,bottom=1in,headheight=14pt]{geometry}
\usepackage[colorlinks,linkcolor=blue!38!black,citecolor=blue!38!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Beyond the Halo Conjecture: Exact Halo Coincidence and Opposite Differentiation},pdfauthor={Fengyou Sun},pdfsubject={Exact Halo Coincidence and Opposite Differentiation}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\B}{\mathcal B}

\newcommand{\G}{\mathcal G}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\newcommand{\oD}{\overline D}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\av}{avg}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Orb}{Orb}
\allowdisplaybreaks[1]
\title[Exact halo coincidence and opposite differentiation]{Beyond the Halo Conjecture: Exact Halo Coincidence and Opposite Differentiation}
\author{Fengyou Sun}
\date{}
\subjclass[2020]{Primary 42B25. Secondary 28A15, 46E30}
\keywords{Halo conjecture, differentiation bases, homothety invariance, maximal operators, exact halo functions}
\begin{document}
\raggedbottom
\begin{abstract}
In each finite dimension we construct nested homothety-invariant
Busemann--Feller density bases which agree pointwise on every nonnegative
simple function with at most a prescribed number of positive values, even
when the allowed diameters are restricted arbitrarily. Only the smaller
basis differentiates the class determined by the common halo. At the
logarithmic boundary a single pair has the exact profile
$tF(4+\log t)$ for all $t>1$ and every nonempty set of allowed diameters,
where $F$ is increasing and concave and $F(x)/x\to1$. The coefficient
one is optimal. A compactly supported function in the common class has
infinite upper derivative for the larger basis throughout the unit cube.
We characterize the doubling growth orders that admit this separation
under a monotonicity condition and determine the range of leading
coefficients at the logarithmic boundary.
\end{abstract}
\maketitle

\section*{Introduction}

The Halo Conjecture asks whether a homothety-invariant density basis
differentiates the class prescribed by its halo \cite{guzman,hagelstein}.
The counterexamples with power halos reported by Goel \cite{goel}
motivate a stronger comparison. Suppose that two bases produce the same
maximal function for each indicator, with equality at every point.
Can they still differ on differentiation of the class prescribed by
their common halo? We obtain such a pair even if the tests may involve
any fixed finite number of positive values. We also arrange that
prescribing a single diameter leaves the entire halo unchanged.

\subsection*{Definitions}
We work with Lebesgue measure in $\R^d$. A basis $\B$ consists of
bounded nonempty open sets, with arbitrarily small members through each
point. We use the Busemann--Feller convention. Every $x\in R\in\B$ may
use the average on $R$. Homothety invariance means closure under
$R\mapsto u+sR$ for every $u\in\R^d$ and $s>0$. Write $\Orb(R)$ for
the corresponding orbit. For $I\subseteq(0,\infty)$ put
\[
 \av_R f=\frac{1}{|R|}\int_R f,\qquad
 M_{\B,I}f(x)=
 \sup_{\substack{x\in R\in\B\\ \diam R\in I}}\av_R|f|.
\]
The diameter is Euclidean. The empty supremum here is zero. For any
$I$, each strict positive superlevel set of this operator is a union
of open members, hence open even when $I$ is nonmeasurable. The halo is
\[
 \Phi_{\B,I}(t)=
 \sup_{0<|E|<\infty}
 \frac{|\{M_{\B,I}\ind_E>1/t\}|}{|E|}
 \quad(t>1),\qquad
 \Phi_{\B,I}(t)=t\quad(0\le t\le1),
\]
with measurable $E$. We omit $I$ for $(0,\infty)$ and the basis
subscript when the basis is understood or the halo is common to several
bases.

Differentiation of $f$ means that $\av_R f\to f(x)$ for almost every
$x$ as $\diam R\to0$ through members containing $x$. For real inputs
the upper derivative is
\[
 \oD_{\B} f(x)=\lim_{\rho\downarrow0}
 \sup_{\substack{x\in R\in\B\\ \diam R<\rho}}\av_R f .
\]
A basis differentiating all indicators is a \emph{density basis}.
We call such a basis positive if it differentiates every member of
its \emph{native class}
$\{f:\int_{\R^d}\Phi_{\B}(|f|)<\infty\}$, and negative otherwise.
The logarithm is natural unless a base is displayed. We write
$\log^+t=\max(0,\log t)$ for $t>0$ and $\log^+0=0$.
The symbol $\lesssim$ suppresses a constant independent of the
varying parameters, and $\asymp$ denotes two such inequalities.
All simple functions and all inputs to the operators are measurable.
By cubes we mean axis-parallel cubes unless otherwise indicated.
We use the weak $(1,1)$ bound for the uncentered cube maximal operator.
Indeed, for any finite list of active open cubes, keep disjoint ones in
decreasing order of side. The concentric triples of the retained
cubes cover the list. Summing the active integral inequalities gives
the bound with constant $3^d$. A countable subcover of the open output
and continuity from below pass the estimate to arbitrary lists. We use
this same exhaustion for finite-list bounds throughout.
We take $\N=\{1,2,\ldots\}$. For $G\subset\R^d$ bounded and nonempty,
$W_{\min}(G)$ is the minimum over unit vectors $e$ of
$\sup_{y\in G} e\cdot y-\inf_{y\in G} e\cdot y$.

\subsection*{The main result}
Fix $d,K\in\N$. Theorem~\ref{sharpinv} produces a pair
$\B_{\rm g}\subset\B_{\rm b}$ of homothety-invariant density bases of
finite unions of open boxes. They have opposite signs. For every
nonnegative simple $h$ taking at most $K$ distinct positive values,
\[
 M_{\B_{\rm g},I}h(x)=M_{\B_{\rm b},I}h(x)
 \qquad(x\in\R^d,\ I\subseteq(0,\infty)).
\]
For the same pair, with $F$ increasing and concave on $[4,\infty)$ and
$F(x)/x\to1$, one has
\[
 \Phi_{\B_{\rm g},I}(t)=\Phi_{\B_{\rm b},I}(t)
   =tF(4+\log t)
 \qquad(t>1,\ \varnothing\ne I\subseteq(0,\infty)).
\]
Thus the native class consists exactly of the functions satisfying
$\int_{\R^d}|f|(1+\log^+|f|)<\infty$. Theorem~\ref{gammalower}
forces the leading coefficient at this order to be at least one for a
negative invariant basis. Corollary~\ref{sharpexactrange} realizes
every finite coefficient at least one.

The two displayed equalities address different questions. The first
compares the operators for the same $I$. The second also compares
different $I$. Invariance alone identifies singleton halos with one
another. Proposition~\ref{invsep} shows that these can be much smaller
than the unrestricted halo on prescribed compact height intervals.

\subsection*{Outline of the proof}
In Section~\ref{homsec} we retain enough of each of the $K$ positive
levels to recover its contribution to an average. The smaller basis
admits only a limited number of unrestricted columns in each region.
A function using many levels can exploit all the columns of the
larger basis. This gives the divergence witness. The construction
also identifies all admissible growth orders in
Corollary~\ref{invboundary}.

Section~\ref{gammasec} proves the universal lower bound and gives a
finite tree comparison. Sections~\ref{calibrate} and~\ref{highercoeff}
treat coefficient prescription, including a quantitative estimate for
large coefficients. Section~\ref{unitsec} transfers the tree comparison
to spatial averages with asymptotically unit loss.
Section~\ref{invexact} gives exact coincidence at large coefficients.
Section~\ref{uniformapproxsec} gives a uniform approximation at the
optimal coefficient. In Section~\ref{sharpinvsec} a uniform estimate
for the residual contribution allows the profile to be chosen once
for all heights. We conclude in Section~\ref{lastdirections} with
the freedom in this choice, a comparison as the number of test levels
grows and questions about the next term and the endpoint at one.
The appendices give the geometric estimates from \cite{paperone}
used in the constructions and in the lower bound.

\section{Coincidence under full homothety invariance}\label{homsec}

In \cite{papertwo} two translation-invariant bases have the same indicator operators and opposite differentiation behavior. We now impose invariance under all positive dilations as well. Theorem~\ref{eugap} precludes the growth order $t\log t/\log\log t$ for a negative basis under this invariance. At the logarithmic boundary and above it, we recover the prescribed finite tests without changing the observation point or diameter.

\begin{theorem}[Identical tests and opposite differentiation]\label{homopposite}
Let $d,K\ge1$ be integers. Let $A:[0,\infty)\to[0,\infty)$ be finite, equal to $t$ on $[0,1]$, with
\begin{equation*}\tag{1.a}\label{homgauge}
 A(t)/t\ \text{nondecreasing for }t>0,\qquad A(2t)\lesssim A(t),\qquad
 A(t)\gtrsim t(1+\log t)\quad(t\ge1).
\end{equation*}
There are nested homothety-invariant Busemann--Feller density bases $\B_{\rm g}\subset\B_{\rm b}$ of finite unions of open axis-parallel boxes in $\R^d$ with the following properties.
\begin{enumerate}
\item For every $I\subset(0,\infty)$, every $x\in\R^d$ and every finite-valued nonnegative simple function $h$ taking at most $K$ distinct positive values,
\begin{equation*}\tag{1.b}\label{homidentity}
                M_{\B_{\rm g},I}h(x)=M_{\B_{\rm b},I}h(x).
\end{equation*}
In particular all their indicator operators agree. The common halo satisfies $\Phi_I(t)\asymp A(t)$ for $t>1$, uniformly over nonempty $I$.
\item The smaller basis satisfies
\begin{equation*}\tag{1.c}\label{homweak}
 |\{M_{\B_{\rm g}}f>\lambda\}|
       \lesssim_{A,d,K}\int_{\R^d} A(|f|/\lambda)\qquad(\lambda>0)
\end{equation*}
and differentiates the native class. For the larger basis there is a compactly supported $f\ge0$ with $\int A(f)<\infty$ and $\oD_{\B_{\rm b}}f=\infty$ throughout $[0,1]^d$.
\end{enumerate}
The bases may be chosen as the ends of a triple with two positive members and one negative member, with the same tests in \eqref{homidentity} and three distinct maximal operators on general functions, even modulo null sets.
\end{theorem}

Here $K$ is fixed before constructing the bases. Equality on all nonnegative simple functions for a single pair would extend to all nonnegative functions by increasing approximation. Also, \eqref{homidentity} compares the bases for the \emph{same} restriction $I$. We assert two-sided comparison with $A$ across different nonempty restrictions. Full invariance implies that the singleton halos are identical to one another by a common dilation of shapes and input.

\smallskip\noindent\emph{Dependencies of the invariant constructions.}
The recovery of simple functions below is a finite measure argument. The modular estimate uses the block measures of Appendix~\ref{moments} and the private and column estimates of Appendix~\ref{logline}. At the sharp coefficient we replace the block measures by the weights of Section~\ref{unitsec}, retaining the level summation and the recovery argument of this section. Theorem~\ref{gammalower} proves optimality for actual bases. Proposition~\ref{treeoptimal} supplies coefficients for finite ideal trees, whose comparison with the spatial construction is proved in Lemmas~\ref{unitunion}--\ref{unitmoment}.

\subsection{The rows and the height intervals}

Use the two families of Corollary~\ref{generalF}, with the dimensional version of Corollary~\ref{loglift}. Put $b=3/2$ and $F(x)=A(b^{x-1})/b^{x-1}$ for $x\ge1$. Then $F(x)\gtrsim x$, $F$ is nondecreasing and $F(x+1)\lesssim F(x)$. A stage has $N$ rows and $N$ columns. Its common depth is $D=\lceil\log_b N\rceil$. Column $j$ has integer parameter $x_j$ and length $\ell_j=x_j+\lceil\log_b F(x_j)\rceil$. Put
\[
 d_{ij}=1+((i-j)\bmod N),\quad
 a_{ij}=\lfloor\log_b(NF(x_j)/d_{ij})\rfloor,\quad
 M=1+\max_{i,j}a_{ij},\qquad B=b^M.
\]
Write $Q=(0,1)^{d-1}$, suppressing this factor on the line. The full parent of row $i$ is
\[
 R_i=G_i\times Q,\qquad
 G_i=X_{i,>0}\ \cup\ \bigcup_{j=1}^N(E_j\cap X_{i,>a_{ij}})
\]
as in \eqref{rows}. Here $X_{i,>a}$ requires the private masks of row $i$ after step $a$, and $E_j=S\cap Y_j$ uses the common initial and column masks. Specifically, Subsection~\ref{stage} of Appendix~\ref{logline} puts a common mask before each of the first $D$ private depths. It then places every column mask before private depth $D+1$. The intersections of the $D$ common masks and of the $\ell_j$ masks of column $j$ are $S$ and $Y_j$, respectively. Take $F(x_j)\ge b^{D+2}$ so $a_{ij}>D$. Thus all tests defining $E_j$ precede the required private suffix, and $X_{i,>a}$ increases with $a$ up to null sets. Assign the ordinary part $X_{i,>0}\times Q$ first and then each column in order, suppressing previously assigned points. Denote the disjoint column parts by $C_{ij}$. This convention partitions the parent for integration and leaves the open parent unchanged. By the balance argument for \eqref{rowmass}, with the lengths and ranks of Corollary~\ref{generalF},
\begin{equation*}\tag{1.d}\label{homsize}
 |R_i|\asymp B^{-1},\quad
 |C_{ij}|/|R_i|\le C_* b^{-x_j},\quad
 B|E_j\cap X_{i,>a_{ij}}|\asymp b^{a_{ij}}|E_j|.
\end{equation*}
Indeed $|E_j|\asymp b^{-\lceil\log_b N\rceil-\ell_j}$ and $b^{a_{ij}}\le NF(x_j)$. In particular $B|X_{i,>0}|\gtrsim1$ and
$b^{a_{ij}}|E_j|\lesssim N b^{-D-x_j}\le b^{-x_j}$.
This fixes $C_*$ before choosing the last parameter of the stage, even though that choice may change $B$.

In the first family take $N$ increasing through sufficiently large powers of two. Keep the choices of Corollary~\ref{generalF}, in particular
\begin{equation*}\tag{1.e}\label{homtail}
 N\le b^{x_j/12},\qquad
 F(x_j)/x_j\le 2\inf_{m\in\mathbb N,\ m\ge x_j}F(m)/m .
\end{equation*}
The second family has one row and one column per stage with $x$ running through every sufficiently large integer. There $B\asymp F(x)$. Take all orbits of its full parents in both bases.

Choose $D_0'>128(K+1)(1+C_*)$. For each first-family column put
\begin{equation*}\tag{1.f}\label{heightwindows}
 r_j=b^{x_j}/D_0',\qquad T_j=b^{\lceil(NF(x_j))^2\rceil},\qquad
 c_j=2^{-j-8}/T_j .
\end{equation*}
The index $j$ starts afresh in each stage. Choose the parameters successively with $1<r_j<T_j$ and with each next $r$ greater than the preceding $T$, also across stages. In each row require
\begin{equation*}\tag{1.g}\label{homcaps}
 \sum_{l>j}|C_{il}|<\frac{c_j}{16K}|R_i|,\qquad
        |X_{i,>0}\times Q|>\tfrac78|R_i|.
\end{equation*}
For instance at step $l$ impose $C_* b^{-x_l}<2^{-l-5}\min(1,c_1,\ldots,c_{l-1})/K$. These are finite lower bounds on the next parameter. The positive tail infima in \eqref{homtail} allow arbitrarily large choices, and the meshes are chosen after the parameters. Thus all the windows $(r_j,T_j]$ of the first family are pairwise disjoint. In the second family use just the lower threshold $r=b^x/D_0'$.

\subsection{Recovering several levels at the same diameter}

Both bases contain all ordinary cubes. In addition to the second family, include in both bases the orbits of all $V=R_i\cap O$ from the first family, where $O$ is a finite union of bounded rational open boxes in $\R^d$ and
\begin{equation*}\tag{1.h}\label{homvar}
\begin{gathered}
     \diam V=\diam R_i,\qquad |V|>|R_i|/2,\\
 \text{for some }J\subseteq\{1,\ldots,N\},\quad
 \#J\le K,\qquad |V\cap C_{ij}|<c_j |R_i|\quad(j\notin J).
\end{gathered}
\end{equation*}
Call the columns in $J$ free. Add all first-family full parents and their orbits to $\B_{\rm b}$. The subsets in \eqref{homvar} may be cut in all $d$ coordinates.

\begin{lemma}[Simultaneous recovery]\label{homrecover}
Given an observer in $R_i$ and $h$ as in \eqref{homidentity}, every strict lower bound for $\av_{R_i}h$ holds strictly for the average on some variant through that observer, at the same diameter.
\end{lemma}
\begin{proof}
Write the distinct positive levels on the parent as disjoint sets $L_\nu$ of relative measures $z_\nu>0$, ignoring null sets. For each choose the first $k_\nu$ with $z_\nu>c_{k_\nu}/(2K)$, defaulting to $N$. Take their union of indices as $J$. For a zero function on the parent use $J=\varnothing$. From each positive level keep its ordinary part and the portions in columns through $k_\nu$. If $k_\nu<N$, the discarded fraction of the parent is below $z_\nu/8$ by \eqref{homcaps}. No mass is discarded when $k_\nu=N$. The default choice $N$ also has $z_\nu\le c_j/(2K)$ for every $j<N$. On a nonfree column $j$ only levels with $j<k_\nu$ contribute, each by at most $c_j|R_i|/(2K)$.

By nonatomicity choose exactly three quarters of each original positive level from the mass kept. From the zero level choose the smaller of three quarters of its mass and all its ordinary mass, using only the ordinary part. The zero-level choice also works if the zero level has measure zero. The shortfall from $3|R_i|/4$ is at most $|R_i|/8$. The average is at least the parent average and every nonfree cap has at least half its allowance left. 
Let $U$ be the selected measurable set and $s$ the given strict lower bound.
Then $|U|\ge5|R_i|/8$ and $\int_U(h-s)>0$. By regularity of
Lebesgue measure take a compact subset of $U$ and an open superset of
$U$ differing in measure by less than $\delta$. Cover the compact set
by finitely many bounded rational open boxes inside this open set.
The intersection of their union with $R_i$ differs from $U$ in
measure by less than $\delta$.

Choose $y,z\in\overline{R_i}$ with $|y-z|=\diam R_i$, using
compactness. Adjoin rational open boxes about $y,z$ and the observer
of total volume below $\delta$ to the union before intersecting with
$R_i$. The resulting $V$ contains the observer and both $y,z$
belong to its closure, so $\diam V=\diam R_i$. Since
$|V\mathbin{\triangle}U|<2\delta$, each volume changes by at most
$2\delta$ and the integral of $h-s$ changes by at most
$2\delta(\|h\|_\infty+|s|)$. Taking $\delta$ sufficiently small
preserves all the finitely many strict bounds, proving the lemma.
\end{proof}

Undoing and restoring the similarity proves \eqref{homidentity}. This part uses neither covering estimates nor restrictions on the dilation parameters.

\subsection{One selection for all heights}

Write $Tz=u_T+L_T z$ for a homothety and include the row and stage in its index. Use finite lists of the \emph{full} parents $TR_i$ with union $U$. A list belongs to one family at a time. Keep only one representative for each repeated map with the same row and stage. Use the block weights from Subsection~\ref{rowweights} and Corollary~\ref{loglift}, with $\sum_T\omega_T L_T^d=|U|$. We give details of uniformity in the moment order because summing indicator estimates alone would not give \eqref{homweak}.

\begin{lemma}[Two simultaneous moment bounds]\label{homweights}
For integers $l\ge1$ put $n_l=l+2$ and $a(l)=\lfloor(\log_b l)/2\rfloor$. Use only maps with $B_T\ge l$ at level $l$, where $B_T$ is the $B$ of the map's stage. In each of the following two situations a \emph{single} selection $\mathcal S$ of weight $\sum_{T\in\mathcal S}\omega_T L_T^d\ge |U|/2$ gives
\begin{equation*}\tag{1.i}\label{homnorm}
 \left\|H_l\right\|_{n_l}\lesssim F(l)|U|^{1/n_l},\qquad
 H_l=\sum_{\substack{T\in\mathcal S\\B_T\ge l}}\omega_T f_{T,l}
\end{equation*}
simultaneously at the specified levels.
\begin{enumerate}
\item For either family and all $l$ use
$ f_{T,l}=B_T\ind_{T(X_{i,>a(l)}\times Q)}$.
\item For a single first-family stage and one fixed column $j$ use
$ f_{T,l}=B_T\ind_{T((Y_j\cap X_{i,>a_{ij}})\times Q)}$
at all $l$ with $b^l>r_j$.
\end{enumerate}
\end{lemma}
\begin{proof}
The selection uses one list at a time. In a block of dyadic size $D_0$, assign a disjoint part of the full-parent union, of volume $W$. Project onto horizontal translation and dilation, taking one original lift per projected parameter, and denote the block probability of Subsection~\ref{rowweights} by $\mu$. Set $\omega_T=W\mu(T)/L_T^d$. Projection is legitimate since $W/D_0^d\le3^{d-1} V$ for the normalized horizontal union length $V$. Use the charge $C(T,T')$ in \eqref{rowcharge} on the two horizontal parameters, multiplied by the indicator that the transverse cubes intersect. Denote this product by $C_\perp(T,T')$. Then
\[
                    \sum_T\omega_T C_\perp(T,T')\lesssim_d 1 .
\]
Indeed a charge forces comparable scales and boundedly many possible horizontal blocks. Transverse intersection leaves only boundedly many transverse blocks. Within each use \eqref{ball}. On the line the extra indicator is one. In taking a single lift, assign the original block volume before projecting. All maps on the list have the required input lower bound, including the chosen lift. The enclosing block still contains the entire assignment. No claim about the union of the lifts alone is needed.

The cube $J_T$ of side $20L_T$ concentric with $T(0,1)^d$ contains the entire assigned set of the block. For $H\ge0$ with $\int H\le C_1|U|$ one can impose $\av_{J_T}H\le C_{\varepsilon,d}C_1$ at loss at most $\varepsilon |U|$ by \eqref{pruning}, now using cubes. All functions used for these tests are formed before deletion.

\smallskip\noindent\emph{The private selection.}
Prune once at loss at most $|U|/4$ using
\[
 H_*=\sum_{a\ge0}b^{-2a}
        \sum_{T:M_T>a}\omega_T B_T\ind_{T(X_{i,>a}\times Q)} .
\]
By balance its integral is at most $C|U|\sum_{a\ge0}b^{-a}$. Thus on every selected $J_T$ the local average of the inner sum at $a$ is at most $Cb^{2a}$, simultaneously for all $a$. For $B_T\ge l$ we have $b^{a(l)}\le\sqrt l<B_T$ since $B_T>1$, and $n=n_l\le\lceil10 B_T\rceil$. The order bound is required only on participating maps.

Fix a positive-integral product at this level and put a smallest side $s=L_{T_1}$ first. With $J=J_{T_1}$ and $a=a(l)$ the tuple bound is
\[
 \int\prod_{v=1}^n f_{T_v,l}
 \le C_d^n s^d b^a
   \prod_{v=2}^n\left(\av_J f_{T_v,l}+
                            \sum_{u<v}C_\perp(T_v,T_u)\right).
\]
In fact the first slot costs at most $b^{a+1}$. If $k$ initial factors have been extracted and $c'\ge1$ further private multipliers omitted, the last omission has level $h\ge a+k+c'$. Its partner contributes $b^{h-1}$ to the charge since the test at $h$ uses the preceding private mesh and $h-1\ge1$. This pays the whole extracted scalar up to $b$. Without omissions use \eqref{prefix}. At an active deletion step $p$, the immediately preceding \emph{global} mesh satisfies $L_*\sigma_p<s/128$, since each active slot has already crossed on a strictly earlier grid. Thus the horizontal deletion errors sum to at most $s/128$, irrespective of the other stages in the tuple. The transverse intersection costs at most $s^{d-1}$ and each transverse cube overlaps the enlarged first cube in at least $s^{d-1}$. These facts give the displayed bound, including repeated slots.

Sum backwards, bounding charges and averages by the original sums. The first index can be chosen in at most $n$ ways, whence
\begin{equation*}\tag{1.j}\label{homprivate}
        \int H_l^n\le n C_d^n b^a|U|(b^{2a}+n)^{n-1}.
\end{equation*}
Since $b^{2a}\le l$ and $F(l)\gtrsim l$, this proves \eqref{homnorm}. Only an upper bound on the weight left after the level cutoff has been used.

\smallskip\noindent\emph{The selection for a specified column.}
Put $x=x_j$, $\ell=\ell_j$, and use the normalized horizontal squares of side $\lambda\rho_*/4$ from Lemma~\ref{column}, within each full block. The weight of one row in a square is at most $C_d/N$ by \eqref{ball} at private level $D$. Here $\rho_*=\min_i\rho_{i,D}$ is the least private mesh at that depth, and $\lambda$ is the stage separation parameter from Subsection~\ref{rowweights}. Combine rows within each common dyadic scale and full translation block before applying the rank deletion. For total square weight $m$, delete the rows with $d_{ij}<cNm$. At most $cNm$ ranks are removed. Choosing $c$ sufficiently small gives loss at most $|U|/8$, including the factor $2^d$ from comparing $L_T^d$ within a block. Each square retained has $\sum\omega_T b^{a_{ij}}\le F(x)/c$, with zero contribution for $m=0$. This proves the rank bound with $F(x)$ in \eqref{rank}, again keeping transverse intersection. A close parameter neighborhood meets only boundedly many squares in each of boundedly many blocks.

Impose also the two original local tests on $\sum_T\omega_T f_{T,l}$ and $\sum_T\omega_T\ind_{T(0,1)^d}$. Their integrals divided by $|U|$ are at most $CNF(x)b^{-\ell}$ and $1$. Neither function depends on $l$ in this case. The three deletions together lose at most $3|U|/8$ before considering any order. For $l>B$ the sum is empty. Otherwise $n_l\le\lceil10B\rceil$.

Use Lemma~\ref{column} with the split at $k=x/2$. A representative costs at most $Nb^{-x/2}\le b^{-x/3}$. A large prefix after summation costs $O(NF(x)b^{-x/2})$, using $b^{\ell-x/2}\av_J f_{T,l}$ before summation. Private omissions cost $O(n)$, and slots close to representatives cost $O(F(x))$ per earlier representative. The first slot is a representative. Summing backwards for the four possible slot types gives
\[
 \int H_l^n\le n C_d^n |U|\max_{1\le R\le n}
       b^{-xR/3}\big[n+(1+R)F(x)\big]^{n-R},
\]
where $R$ counts representatives. The order-independent selection is the same in every expansion. Taking roots and maximizing $Rb^{-xR/(3n)}$ gives the bound
$C_d |U|^{1/n}[n+F(x)+nF(x)/x]$.
For $l\ge x$, \eqref{homtail} gives $lF(x)/x\le2F(l)$. Otherwise $x-l<\log_b D_0'$ whenever $b^l>r_j$, and bounded step growth applies. This proves \eqref{homnorm}.

The two selections may differ. A single selection across all columns is unnecessary because the middle-height estimates below charge disjoint parts of the input.
\end{proof}

\begin{lemma}[Summation of height levels]\label{homlevels}
Let $E_l\subseteq\{b^{l-1}<h\le b^l\}$ be measurable, $l\ge1$, and let $H_l$ satisfy \eqref{homnorm} at the contributing levels. For every $\epsilon>0$,
\begin{equation*}\tag{1.k}\label{homabsorb}
 \sum_l\int_{E_l}h H_l\le
       \epsilon|U|+C_\epsilon\int_{\bigcup_l E_l} A(h).
\end{equation*}
\end{lemma}
\begin{proof}
Assume $|U|>0$ and finite input cost. Put $e_l=|E_l|/|U|$. By H\"older the normalized term is at most $C b^l F(l)e_l^{1-1/(l+2)}$. For $e_l\ge b^{-Ll}$ the factor $e_l^{-1/(l+2)}$ is at most $b^L$, and $b^lF(l)\le b A(h)$ on $E_l$. Otherwise the normalized term is at most $C b^l F(l)b^{-2Ll/3}$. Since $F(l)$ grows at most exponentially, a sufficiently large $L$ makes the sum of the latter bounds smaller than $\epsilon$.
\end{proof}

\subsection{Proof of the modular estimate}

Set $h=16|f|/\lambda$ and assume $\int A(h)<\infty$. Consider a finite list of active variants and second-family members, meaning that their averages of $|f|$ exceed $\lambda$. Pass to their full parents $TR_i$, keeping the originating test and the free columns in each case. The integral of $h$ on the test divided by $|TR_i|$ exceeds $8$ by \eqref{homvar}. We give the estimates in this parent normalization.

The part $h\le1$ costs at most one. Put $L_l=\{b^{l-1}<h\le b^l\}$ for $l\ge1$. On the levels $l>B_T$ one has $B_T h\lesssim A(h)$ because $F(l)\gtrsim l$. If the total contribution of these levels exceeds one, the enclosing cube $T(0,1)^d$ has average of $A(h)$ bounded below by a fixed positive constant, by \eqref{homsize}. All such parents together cost $O(\int A(h))$ by the ordinary cube maximal inequality. Separately, if the normalized contribution exceeds one on the part of a second-family column where $h>r=b^x/D_0'$, use the enclosing cube once more, since there $B_T\asymp F(x)\lesssim A(h)/h$. Its remaining column contribution is at most $C_*/D_0'$. Ordinary cube tests themselves satisfy the required estimate since $A(h)\ge h$.

For a first-family variant, on the nonfree columns the portions where $h\le T_j$ contribute together at most $\sum_j c_j T_j<1/128$. On free columns the portions where $h\le r_j$ cost at most $KC_*/D_0'<1/128$. The unestimated terms, on levels $l\le B_T$, now consist of
\begin{enumerate}
\item the ordinary part and, in the first family, all column portions with $h>T_j$,
\item the free column portions with $r_j<h\le T_j$ in the first family.
\end{enumerate}
It suffices to bound the parents where the first total exceeds one, and those where a single term of the second kind exceeds $1/K$. Otherwise the total is below eight. Even counting both cube exceptions separately, the unselected contributions sum to at most $1+1+1+2/128+1+1<8$. The components were assigned disjointly before making these splits. For repeated full maps it suffices to keep a single originating active test. The union of those parents still covers the entire initial output.

\smallskip\noindent\emph{The first total.}
On $L_l$ the inequality $h>T_j$ implies
\[
              b^{2a_{ij}}\le (NF(x_j))^2<l.
\]
Hence all such portions and the ordinary part lie in the single private set $T(X_{i,>a(l)}\times Q)$, by nesting. There is no factor counting the number of contributing columns. Form the list of these parents separately in each family. For each of its maps,
\[
                \sum_{l\le B_T}\int_{L_l}h f_{T,l}\gtrsim L_T^d
\]
with the first choice in Lemma~\ref{homweights}, by \eqref{homsize}. Multiply by the selected weights and sum over maps. Since this selection is common to all $l$, the left side after summation is $\sum_l\int_{L_l}hH_l$, and the right side is at least $c|U|$. Lemma~\ref{homlevels} with $\epsilon<c/2$ gives $|U|\lesssim\int A(h)$.

\smallskip\noindent\emph{The middle heights of a free column.}
Assign one witnessing column to each remaining parent. Group by stage and assigned column. On a given group, take a new set of weights for its own full-parent union $U_j$. Use the second choice in Lemma~\ref{homweights}, dropping the common factor $S$ in the column majorant. With
\[
             E_{j,l}=L_l\cap\{r_j<h\le T_j\}
\]
the same argument gives
\[
 c_K|U_j|\le\sum_l\int_{E_{j,l}} hH_l
 \le \tfrac12 c_K|U_j|+C_K\int_{\{r_j<h\le T_j\}}A(h).
\]
Only $b^l>r_j$ occurs. By construction the integration sets on the right are disjoint over all first-family columns in all stages. Summing proves the desired bound. This is why one fixed-column estimate suffices, even when different variants use different columns. In particular, repeat the weight construction on each resulting sublist. Restricting the original weights without recomputing them would give no lower bound for the assigned volume of that sublist.

Finite exhaustion of the open output and doubling of $A$ prove \eqref{homweak}. In particular $\Phi_I(t)\lesssim A(t)$ for both bases by \eqref{homidentity}. The smaller basis differentiates every function with finite $A$-integral. For a fixed tolerance $\eta>0$, truncate the function in value and support. The discarded part tends to zero in the modular with argument $2|f|/\eta$ by doubling and integrability. Approximate the bounded truncation by continuous functions with a common bound and compact support in a fixed cube, converging almost everywhere. The corresponding error modular converges to zero by dominated convergence since $A(t)=t$ near zero. The inequality $A(s+t)\le A(2s)+A(2t)$ combines the errors even if $A$ has jumps away from zero. The continuous approximants differentiate everywhere. Apply \eqref{homweak} to the error, and use $A(s)\ge s$ for the pointwise error in measure. For indicators of sets of finite measure the two unrestricted maximal functions of the indicator of the symmetric difference from a finite union of boxes coincide. This and the common finite halo give differentiation of indicators for both bases by approximation. Localizing to bounded cubes gives density for arbitrary measurable sets.

\subsection{Every diameter and the divergence witness}

For the lower bound take a one-row stage of the second family with parameter $x$. As in Appendix~\ref{logline}, let $\rho$ be the mesh after the column steps and let $E_1^+$ be the open $\rho$-neighborhood of $E_1$. Its measure is at most $3|E_1|\lesssim b^{-\ell_1}$. Every horizontal point in $(0,1)$ is within $\rho$ of a point of the ordinary part by balance on each of these mesh cells. Thus translates by less than $\rho$ horizontally cover $(0,1)^d$ while the translated unpartitioned column $(E_1\cap X_{1,>a_{11}})\times Q$ stays inside $E_1^+\times Q$. The density of that input in each translate is at least $c b^{-x}$ by \eqref{homsize}. All the tests have one diameter. Dilate the input and all these translates together to any prescribed diameter $r>0$. Consequently
\[
          \Phi_{\{r\}}(C b^x)\gtrsim b^{\ell_1}\asymp b^x F(x)
\]
for a fixed $C$ and all sufficiently large integers $x$. Doubling and monotonicity fill the heights between them, and one member gives the lower bound on bounded height ranges. This proves the stated uniform comparison. In particular the common native class is exactly the class with finite $A$-integral.

The larger basis contains all the full rows in the proof of Corollary~\ref{generalF}. We spell out why the extra gaps and caps have no adverse effect on the witness. In a first-family stage put
\[
 g_N=\sum_{j=1}^N (N F(x_j)|E_j|)^{-1}\ind_{E_j^+}.
\]
The heights are comparable to $b^{x_j}$, and may be required to at least double successively. Each summand costs $O(1/N)$ in the $A$-integral since $|E_j^+|\le3|E_j|$. The sum is at most twice its largest term, so $\int A(g_N)\lesssim1$. Through every point of the corresponding $P_i$ of Appendix~\ref{logline} a translate of the full row has average at least
\[
          c\sum_{j=1}^N \frac{b^{a_{ij}}}{NF(x_j)}
                   \gtrsim\sum_{k=1}^N\frac1k .
\]
Here one uses the original, possibly overlapping column pieces for each separate summand, exactly as in \eqref{harmonicrows}. The union of the $P_i$ has measure bounded below uniformly by \eqref{rowmass}.

For clarity, take $N=N(q)$ increasing so fast that $\sum_{q\ge1} q(q+1)/\log N(q)<\infty$. Translate each pattern $O(q+1)$ times to leave length below $2^{-q}$ uncovered in $[0,1]$. Indeed averaging a translate of the covered set over $[-1,1]$ captures a fixed positive fraction of any remainder. Use the maximum of the translated inputs scaled by $Cq/\log N(q)\le1$, then repeat this maximum on a partition into intervals of length $1/m_q$ by similarities, retaining the outside portions. Take $m_q>2q\sqrt d$ and use the maximum over tiles. The cost is $O(q(q+1)/\log N(q))$ since $A(\theta t)\le\theta A(t)$ for $0\le\theta\le1$. The superposition by supremum over $q$ has bounded support and finite cost. Indeed summability implies the terms tend to zero almost everywhere, so any positive supremum there is attained, also when $A$ has jumps. The set missed infinitely often has measure zero by the tail sum. Each tile carries a copy of the whole pattern with its portion beyond the tile left in place. The spatial integral over that copy acquires a factor $1/m_q$, canceled by summing over the tiles. Tile boundaries may be included in the exceptional set. Add by maximum the functions $q\ind_{O_q}$ on open neighborhoods of this null set in $(-1,2)$ with $A(q)|O_q|<2^{-q}$. Redefine infinite values on a null set.

Extend the resulting line input constantly on $(-1,2)^{d-1}$ and by zero outside the transverse box. Center the transverse cubes at the observer with the same side as the horizontal dilation factor. On the covered points these give averages above $q$ at diameters below $1/q$. On the exceptional set use arbitrarily small ordinary cubes in the open neighborhoods. This proves the everywhere divergence in Theorem~\ref{homopposite}.

Finally, on the witness the smaller maximal function is finite almost everywhere by \eqref{homweak} and $A(f/t)\le A(f)/t$ for $t\ge1$. The larger one is infinite throughout the unit cube. The additional orbits are indexed by countably many rows and stages, so one orbit exceeds the smaller maximal function on a set of positive measure. Adjoin this entire orbit to the smaller basis. Its separate maximal operator is dominated by a fixed multiple of the ordinary cube maximal operator by enclosure. Thus the intermediate basis is positive and its maximal function on the witness remains finite almost everywhere. Inclusion preserves \eqref{homidentity}. This proves the assertion for the triple and completes the proof.\hfill$\square$

In fact, enumerating all the additional orbits and adjoining them successively gives an increasing sequence of positive invariant bases with negative union. All the prescribed tests are constant along this sequence. On arbitrary inputs the maximal functions increase pointwise to the maximal function of the union. The best constants in \eqref{homweak} are consequently unbounded, since a common bound would pass to the union by monotone convergence of the superlevel sets.

\begin{corollary}[The invariant boundary]\label{invboundary}
Among finite doubling $A$ with $A(t)=t$ up to one and $A(t)/t$ nondecreasing, the existence of an invariant pair of opposite signs with identical indicator tests and halo comparable to $A$ is equivalent to $A(t)\gtrsim t(1+\log t)$ for $t\ge1$. This holds in each finite dimension, even with the prescribed finite test bound of Theorem~\ref{homopposite}.
\end{corollary}
\begin{proof}
For necessity a negative basis cannot have bounded ratio $(\diam R)^d/|R|$, since otherwise ball comparison gives differentiation of all integrable functions and its native class is contained in $L^1$. Apply Theorem~\ref{eugap}. Sufficiency is Theorem~\ref{homopposite}.
\end{proof}

In particular the result includes $t(1+\log t)^\beta$ for every $\beta\ge1$ and $t^p$ for every $p>1$ above one. To see why taking homothety closures alone would change the problem, consider any two translation-invariant bases with identical indicator operators and unrestricted halo of order $t\log t/\log\log t$. Passing to all positive dilates preserves the equality of the indicator operators by rescaling the input and the observer for each dilation separately. The new halo dominates the original superlinear one. If the closure is a density basis with finite halo, Theorem~\ref{eugap} forces at least logarithmic growth above linear. Thus the original asymptotic equivalent cannot persist.

\section{A coefficient bound at the invariant logarithmic boundary}\label{gammasec}

The dependence on the fixed-height constant in Theorem~\ref{eugap} can be eliminated for bases satisfying an upper estimate of logarithmic order. The argument below uses a critical tree of copies. It accounts for possible variations of mass from point to point by normalizing the final overlap with an average taken along a path.

\begin{theorem}[A finite-height lower bound]\label{gammalower}
Suppose that $\B$ is a homothety-invariant Busemann--Feller density basis in $\R^n$, that $\sup_{G\in\B}(\diam G)^n/|G|=\infty$ and that $\Phi(t)=O(t\log t)$ at infinity. For $t>1$ let $a_t$ be the unique positive solution of $(1+a_t)e^{-a_t}=1/t$. Then
\[
 \Phi(t)\ge e^{a_t}=t(1+a_t)\ge t(1+\log t),\qquad
 \liminf_{t\to\infty}\frac{\Phi(t)}{t\log t}\ge1 .
\]
If $W_{\min}(G)/\diam G$ stays bounded away from zero along some sequence with the displayed geometric ratios tending to infinity, then $\Phi_I(t)\ge e^{a_t}$ for every interval $I$ with nonempty interior. This includes the line. In particular $e^{a_t}=t(\log t+\log\log t+1+o(1))$.
\end{theorem}
\begin{proof}
\smallskip\noindent\emph{Unbounded width ratios.}
For completeness, we improve the lower bound in Lemma~\ref{widecase} in its unbounded-width case. Fix $0<a<a_t$ and choose $m$ so large that $p=e^{-a/m}$ satisfies $p^m(1+m(1-p))>1/t$. For any $k$ use the $k+1$ shapes and the $2k$ grids there, now with this value of $p$. The geometric choices are independent of $p$. Our strict margin is the one just imposed at $m$, so we need no condition on $p^k$. In each of the two directions append $m$ independent grids of mesh at most $\eta$ times the minimum width in that direction. Order the $e$ tests by $k,k-1,\ldots,1$ followed by the additional tests, and the $f$ tests by $1,\ldots,k$ followed by the additional tests. Let $X,Y$ be the lengths of the respective initial runs of ones at a point. For $0\le l\le k+m$, conditioning on the first failed $e$ test, if any among the first $l$, gives
\[
  \Pr(X+Y\ge l)=p^l(1+l(1-p)).
\]
Use $E=\{X+Y\ge k+m\}\cap(0,L)^n$. The original coarse events $C_j=\{X\ge k-j,\,Y\ge j\}$ have union $\{X+Y\ge k\}$. Away from the coarse boundary exceptions, on $C_j$ the first $k$ required successes hold throughout $x+G_j$. For this fixed $j$, conditional on these shifts and the $k$ required coarse successes for this $j$, leaving every other bit unconditioned, the mean fraction of $E$ in this translate is $p^m(1+m(1-p))$. Indeed each list has at least $m$ unused tests and the additional requirement is that the two further runs total at least $m$. All $k+2m$ remaining tests are fine, so the conditional variance of this fraction is at most $(k+2m)\Omega(\eta)$ by the same two-point argument. Chebyshev's inequality, the union bound and the two limits $L\to\infty$, $\eta\downarrow0$ in the lemma give
\[
   \Phi(t)\ge p^{-m}\frac{1+k(1-p)}{1+(k+m)(1-p)}.
\]
Let $k\to\infty$ with $m,p$ fixed and then $a\uparrow a_t$ to obtain $\Phi(t)\ge e^{a_t}$. The diameters in this argument need not lie in one prescribed bounded interval.

\smallskip\noindent\emph{Widths bounded below.}
It remains to treat the additional hypothesis, which necessarily holds on a sequence if the preceding case is unavailable. Normalize $G\subset(0,1)^n$ to diameter one, writing $\delta=|G|\to0$. All edges of a path together will change diameters by factors tending uniformly to one. A common dilation then puts every terminal copy at a diameter in $I$, by fixing an interior diameter first.

\smallskip\noindent\emph{Local mass and a reference path.}
As in Appendices~\ref{sharpboundary}--\ref{euclidean}, use the maximum norm for parallel neighborhoods. At any $r>0$ with $w=|G_r|$, partition space into half-open cubes of side $r$. Denote the mass of a cube $C$ divided by $\delta$ by $p_C$. If the cubes satisfying $wp_C/r^n>H$ have total mass $\alpha>0$, enlarge them by $r$. Their union after enlargement has measure at most $3^n w\alpha/H$ and tests every $G+u$, $\|u\|_\infty\le r$, at level $1/t=\alpha/2$. Hence
\[
 H\le 3^n\alpha\Phi(2/\alpha)\le C_0\log(2/\alpha).
\]
This proves a uniform exponential tail for $wp_C/r^n$ at a point sampled from normalized volume on $G$. At most $w/r^n$ cubes meet $G$. The mass of those with $wp_C/r^n<h$ is therefore at most $h$.

Fix a large depth $D$, and a much larger finite integer $L$ to be specified. Use the $L$ intermediate scales
\[
 w_j=\delta^{1-j/(L+1)}=|G_{r_j}|,\qquad
 1\le j\le L,\qquad w_0=\delta,\quad r_0=0,\quad v=\delta^{1/(L+1)} .
\]
The radii exist for small $\delta$. Indeed $|\overline G|\le\Phi(2)\delta$ by testing small translates on $G$ itself, whereas $w_1/\delta\to\infty$. Use the positive-radius continuity and volume comparison from Appendix~\ref{sharpboundary} on the line and Appendix~\ref{euclidean} in higher dimensions. In both cases $G_r=G+[-r,r]^n$ and $|G_s|\le(s/r)^n |G_r|$ for $s\ge r>0$. Here $r_L\to0$ since $(2r_L)^n\le w_L$, and $r_{j-1}/r_j\le v^{1/n}$. Discard from $G$ the points at which at any scale $j$ either the cube containing the point has mass below $h_D r_j^n/w_j$, or the cube of radius $100r_j$ about the point has mass above $H_D r_j^n/w_j$, in normalized units. By first making the discarded mass less than $\delta/(2D)$ and then using inner regularity, we can leave a compact set $A$ with $|A|\ge(1-1/D)\delta$ by taking $h_D$ small and $H_D$ large depending on $L,D$. Indeed the latter failure lies in a bounded number of neighboring cells of heavy cells. The heavy cells themselves have exponentially small mass. Their number is at most their total mass divided by the heavy threshold, so their lighter neighbors also have small total mass.

Use independent edges $F_j(z)=u_j+s_jz$, with $u_j$ uniform on $[-r_j,r_j]^n$ and $s_j^n$ uniform on $[1-r_j,1+r_j]$, independently. On the reference path start with $X_0$ uniform on $A$ and let $X_j=F_j X_{j-1}$ using the edge law multiplied by the determinant $s_j^n$. This is a probability law. The density $f_j$ of $X_j$ satisfies $f_j(x)=\E f_{j-1}(F_j^{-1}x)$ with the original edge law on the right. Indeed the Jacobian factor $s_j^{-n}$ is canceled by the tilt $s_j^n$. Composing several edges multiplies the two reciprocal factors in the same way. Put
\[
 m=\lfloor1/v\rfloor,\qquad b_j=m^j|A|,\quad
 v_j(x)=b_j f_j(x),\qquad V_j=v_j(X_j).
\]
Since $b_j/w_j=(|A|/\delta)(mv)^j$ and $1-v\le mv\le1$, requiring $Lv<1/4$ gives $b_j\asymp w_j$ with absolute constants. Partial compositions move points by at most $10r_j$ through level $j$ and their determinants tend uniformly to one. The support bound $|G_{10r_j}|\le10^n w_j$ gives $\E(1/V_j)\le C$. We also have
\[
                         \sup_j \E e^{c V_j}\le C
\]
with $c>0$ and $C$ independent of $D,L,\delta$. Indeed on each grid cube $C'$ of side $r_j$ the last uniform translation gives
\[
 v_j(x)\lesssim \frac{w_j}{r_j^n}\sum_{C\sim C'}p_C,\qquad
 \Prob(X_j\in C')\lesssim \sum_{C\sim C'}p_C ,
\]
where the neighborhood has bounded size. If the first bound exceeds $H$, one neighbor has $w_jp_C/r_j^n\gtrsim H$. Charge the second bound to the heaviest neighbor and apply the exponential tail already proved. More precisely each such neighbor is charged by boundedly many $C'$, and $\sum_{C\sim C'}p_C$ is bounded by a dimensional multiple of that neighbor's mass. This gives $\Prob(V_j>H)\le C e^{-c' H}$ and hence the displayed estimate for sufficiently small $c>0$. The case $j=0$ uses $V_0=1$.

\smallskip\noindent\emph{Choosing the levels.}
Color each pair $j<k$ by rounding the two numbers
\[
               \E V_j V_k,\qquad \|\E(V_j\mid X_k)\|_2^2
\]
down to multiples of $D^{-4}$. The uniform exponential bound, whose constants precede the choices of $h_D,H_D$, bounds the color count independently of $L,\delta$. Taking $L$ sufficiently large gives $D$ indices homogeneous in both colors. For instance one can successively retain a single vertex and its largest single-color class of later neighbors. With $r$ colors, $L>(r+1)^{rD+1}$ suffices. After $rD$ such steps some $D$ retained vertices have the same outgoing color. From here on relabel the chosen levels $1,\ldots,D$, preserving $0$, and keep $b_i,v_i,V_i$ at the chosen indices. An edge to level $i$ is the composition through the intervening original levels, with independent underlying variables. Its branching number $m_i$ is $m$ to the power of the index gap, so $b_i=m_i b_{i-1}$. The reference path is unchanged at these indices.

Write $P_i$ for conditional expectation given $X_i$ on this path. For a variable $Y$ measurable up to time $k$, $P_D P_kY=P_DY$ by the Markov property. This is the projection identity we use even though the individual state sigma fields need not be nested. For $j<k<D$ the Markov property gives
\[
 \|P_k V_j-P_D V_j\|_2^2
       =\|P_k V_j\|_2^2-\|P_D V_j\|_2^2\le D^{-4}.
\]
Consequently $|\E V_j V_k-\E(P_D V_j)(P_D V_k)|\le C D^{-2}$, and the same bound holds trivially for $k=D$. Put
\[
                Q=Q(X_D)=P_D\left(D^{-1}\sum_{j=1}^D V_j\right).
\]
For any consecutive block of $h$ levels, its average $\overline V$ satisfies
\[
              \|\overline V-Q\|_2\le C(h^{-1/2}+D^{-1}).
\]
To see this let $a_j=h^{-1}\ind_{\{j\text{ in block}\}}-D^{-1}$. Then $\sum a_j=0$, $\sum |a_j|\le2$ and $\sum a_j^2\le 1/h$. Subtract the common rounded first color from every entry of the matrix $(\E V_j V_k)_{jk}$. This leaves the quadratic form at $a$ unchanged, with bounded diagonal entries and off-diagonal entries of size at most $D^{-4}$. For the projection error of the full average the diagonal contribution is $O(1/D)$ and the off-diagonal one is $O(D^{-2})$ by the second color and the projection identity. Since $h\le D$ this proves the bound. Thus for $i\ge \sqrt D$, also $\|Q-P_i Q\|_2=o(1)$ uniformly. To see this, average the first $\lfloor\sqrt D\rfloor$ terms and project onto $X_i$. For this early average $R$ we have $P_D P_i R=P_D R$ and therefore
$\|P_D R\|_2\le\|P_iR\|_2$. Orthogonality gives
$\|R-P_iR\|_2\le\|R-P_D R\|_2\le\|R-Q\|_2$, whence
\[
 \|Q-P_iQ\|_2\le\|Q-R\|_2+\|R-P_iR\|_2
             \le2\|Q-R\|_2=O(D^{-1/4}).
\] Moreover Jensen gives $\E(e^{cQ}+1/Q)\le C$.

\smallskip\noindent\emph{Counts and the Laplace recursion.}
At every vertex of level $i$ use $m_i$ independent children at level $i-1$ with independent incoming edges as specified above, now with their original laws. The leaves carry $A$. Write $N_i(x)$ for the multiplicity of terminal copies at $x$ in a level-$i$ subtree in its own coordinates. Thus $N_0=\ind_A$ and $\E N_i=v_i$. Let $s>0$ be fixed and put
\[
 L_i(x)=\frac{D}{v_i(x)}\big(1-\E e^{-sN_i(x)/D}\big),\qquad
 B_i=P_i L_{i-1}(X_{i-1}).
\]
Set $L_i=0$ at zero density and abbreviate $L_i(X_i)$ to $L_i$ below. Both variables are in $[0,s]$. The determinant weighting of the path gives the exact recursion
\[
 L_i=\frac{D}{V_i}\left[1-\left(1-\frac{V_i B_i}{Dm_i}\right)^{m_i}\right].
\]
Indeed the expected loss $1-\E e^{-sN_{i-1}(F^{-1}x)/D}$ for a single child, averaged also in its incoming edge, is $v_i(x)B_i(x)/(Dm_i)$ by change of variables. Taylor expansion with remainder bounded by the third binomial term gives
\[
 L_i=B_i-\frac{V_i B_i^2}{2D}+R_i,\qquad
                   \sum_{i=1}^D\E|R_i|=O_s(D^{-1}+m^{-1}).
\]
In fact the single-child loss lies in $[0,1]$ and
$|R_i|\le s^2 V_i/(2Dm_i)+s^3V_i^2/(6D^2)$.
Here and below we let $D\to\infty$, taking $\delta$ sufficiently small at each $D$. Since $L_0=D(1-e^{-s/D})$ almost surely, iteration by the Markov property yields, uniformly in $i$,
\[
 B_i=P_i\left(s-\frac1{2D}\sum_{k<i}V_k B_k^2\right)+o_{L^1}(1).
\]

For all sufficiently small fixed $s>0$ we claim
\[
 \sup_{i\ge\sqrt D}\E|B_i-g_i(Q)|\to0,\qquad
 g_i(q)=g((i-1)/D,q),\qquad g(u,q)=\frac{s}{1+suq/2}.
\]
Indeed the same recursion with $B_k$ replaced by $g_k(Q)$ gives $g_i(Q)+o_{L^1}(1)$ uniformly for $i\ge\sqrt D$. In the sum replace $V_k$ by $Q$ using the block estimate. Explicitly, subdivide into blocks of length $\lfloor\sqrt D\rfloor$, freezing $g_k(Q)^2$ at each left endpoint. The normalized freezing error in $L^1$ is $O_s(D^{-1/2})$ by $|\partial_u g^2|\le s^3 Q$ and the second moments. Full blocks then cost $O_s(D^{-1/4})$ altogether, with a final partial block costing $O_s(D^{-1/2})$. The remaining sum is a Riemann sum for the equation $\partial_u g=-qg^2/2$. Projection changes $g_i(Q)$ by $o_{L^1}(1)$ since it is uniformly Lipschitz in $q$ and $Q-P_i Q=o_{L^2}(1)$. Thus for $e_i=\E|B_i-g_i(Q)|$, splitting at $V_k=H$ gives
\[
 e_i\le o(1)+C_s e^{-cH/2}
                  +\frac{sH}{D}\sum_{\sqrt D\le k<i}e_k \qquad(i\ge\sqrt D).
\]
The first $\sqrt D$ terms are absorbed using $\sup_k\E V_k\le C$. Iteration bounds the limit superior by $C_s e^{(s-c/2)H}$. Take $s<c/2$ and then $H\to\infty$. The same block estimate, now for $g$ instead of $g^2$, proves
\[
 \frac1D\sum_i V_i B_i
     = \int_0^1 Qg(u,Q)\,du+o_{L^1}(1)
     =2\log(1+sQ/2)+o_{L^1}(1),
\]
using Cauchy--Schwarz and boundedness of $B_i,g_i$ for the substitution.

\smallskip\noindent\emph{A marked leaf.}
Fix one path in the tree, with map $T$, sample its edges and point as on the reference path, and leave all other edges independent with their original laws. Let $Z=N_D(X_D)/D$. Conditional on the marked edges and point, its Laplace transform is
\[
 e^{-s/D}\prod_{i=1}^D
      \left(1-\frac{V_i B_i}{Dm_i}\right)^{m_i-1}
        =(1+sQ/2)^{-2}+o_{L^1}(1).
\]
The product counts all siblings of the path. On $\max_i V_i\le\sqrt D$, taking logarithms costs an error bounded by $C_s\sum_i(V_i/(Dm_i)+V_i^2/D^2)$ besides $s/D$. The complementary event has vanishing probability by the exponential bound.

Take a subsequence along which $Q$ converges in distribution to $Q_*$ with $0<Q_*<\infty$ almost surely and $\E(1/Q_*)<\infty$. Here $Q$ is computed from the deterministic densities and the marked point. It does not depend on the sibling realizations. The conditional law of $Z$ approaches the law of $QY/2$, with $Q$ held fixed and $Y$ having density $ye^{-y}$ on $(0,\infty)$. More precisely their conditional tail probabilities at $Z>aQ/2$ differ by $o_{L^1}(1)$ for every fixed $a>0$, and $(Q,Z)$ converges jointly to $(Q_*,Q_*Y/2)$ with $Y$ independent. To justify this, restrict $Q$ to a compact subinterval of $(0,\infty)$ at arbitrarily small cost. On this interval any sequences of numbers $Q$ and conditional probability measures for which the transform differences tend to zero at all rational $0<s<c/2$ have the asserted approximation. Pass to a convergent subsequence of the numbers and to weak limits of the measures on $[0,\infty]$. Continuity and uniqueness of Laplace transforms give the indicated law, with no mass at infinity by the limit as $s\downarrow0$. Its continuity handles the moving threshold. Compactness thus reduces a given tolerance to finitely many transform tests, each converging in probability by the displayed formula.

For clarity, the marked law satisfies the counting identity
\[
 \E_{\rm mark} h(Q,Z)
   =\frac1{b_D}\E\int N_D(x)\,h\big(Q(x),N_D(x)/D\big)\,dx .
\]
Indeed sum over all terminal copies and change variables from $x$ to $X_0$ in each copy. All leaves give the same expectation. In this change of variables the product of the path determinants is precisely the density of the tilted edge law relative to the original law. The number of leaves times $|A|$ equals $b_D$. Define $Q(x)$ by any Borel version, with a positive default outside the support. Only points of positive density matter in this identity.

\smallskip\noindent\emph{The indicator and its output.}
Fix $a>0$ with $p=(1+a)e^{-a}>1/t$. At a continuity point $\eta>0$ of the law of $Q_*$ use the input
\[
 E=\{x: Q(x)\ge\eta,\ N_D(x)/D>aQ(x)/2\}.
\]
On either threshold event below the multiplicity is positive. The counting identity converts the expected volume multiplied by $D/b_D$ into the marked expectation of the event indicator divided by $Z$. In the limit the conditional density of $Y$ is $ye^{-y}$, so the reciprocal weight contributes
\[
 \int_a^\infty \frac{2}{Q_*y}\,ye^{-y}\,dy=\frac{2e^{-a}}{Q_*}.
\]
By joint convergence,
\[
 \lim\frac{D}{b_D}\E|E|
 =2 e^{-a}\E\left[\frac{\ind_{\{Q_*\ge\eta\}}}{Q_*}\right].
\]
The integrand on the marked side is bounded by $2/(a\eta)$. Similarly, for every $\chi>0$,
\[
 \lim\frac D{b_D}\E|\{N_D\ge \chi D\}|
                =2\E\left[\frac{e^{-2\chi/Q_*}}{Q_*}\right].
\]

We detail why a marked copy of $G$ is active with probability approaching one as first $D\to\infty$ and then $\eta\downarrow0$. For a path with its edges fixed, consider $|TA|^{-1}\int_{TA}\ind_E$. Its conditional mean is the average over $X_0$ of the conditional marked probabilities. Since $\Prob(Q<\eta)\le C\eta$, its mean absolute departure from $p$ is at most $C\eta+o(1)$. The marked edge law differs from the original path law by a density tending uniformly to one.

The conditional variance tends to zero uniformly in the path, by the two-point argument of Appendix~\ref{euclidean}. We spell out the uniformity for the selected levels. For fixed $D,L$ and a composed edge ending at original level $j$ and starting at level $k<j$, first fix its internal edges except the last edge at $j$. The support in that last edge's input of an entire incoming subtree is contained in $A_{10r_k}$ displaced by a fixed similarity of scale near one, with the displacement $O(r_{j-1})$. Its volume in each cube of radius $8r_j$ is at most
\[
              C_{D,L}(w_k/w_j)r_j^n .
\]
Indeed use the packing argument preceding \eqref{twopointavg} with the two regularity thresholds on $A$. Cubes of radius $r_k$ centered in $A$ have $G$-mass at least $h_D\delta r_k^n/w_k$, and the radius-$100r_j$ bound controls their total mass. For $k=0$ the upper estimate alone suffices. The constants in the packing are unchanged up to a dimensional factor by the internal similarity. The slab modulus for normalized volume on the marked copy follows from Lemma~\ref{slabmass} and the assumed width bound. On the line use \eqref{treecon} in its place. The change of variables and the two frequency ranges in \eqref{twopointavg} require only the local volume bound, the slab modulus and an edge density bounded by $C_n r_j^{-n-1}$. All hold here. Thus \eqref{twopointavg}, with $v$ there replaced by $w_k/w_j$, gives an averaged joint nonzero probability $o_{D,L}(w_k/w_j)$; the one-point probability is $O_{D,L}(w_k/w_j)$. These bounds persist after averaging the internal edges. There are at most $w_j/w_k=v^{-(j-k)}$ siblings at that level. The total variation estimate in Appendix~\ref{sharpboundary} now gives conditional variance $o_{D,L}(1)$ as $\delta\to0$, uniformly in the path and in the deterministic spatial threshold defining $E$. Explicitly, writing $\rho=w_k/w_j$ and $\Lambda$ for a common slab modulus, take $H=\rho^{-1/(2n)}$ in \eqref{twopointavg}. After summing over siblings the bound per selected edge is
\[
 C_{D,L}\{\sqrt\rho+\Lambda(\rho^{1/(2n)}/4)+\rho\}.
\]
Here two bounded functions of the respective count vectors are compared by total variation. For each sibling the discrepancy from the product law is bounded by a fixed multiple of the joint nonzero probability plus the product of the two marginal nonzero probabilities. Sum these discrepancies by independence between sibling subtrees. This also handles the spatial cutoff, which is deterministic at each point. All $\rho\le v$ tend to zero at fixed $D,L$. At each $D$ take $\delta$ so small that the variance is at most $1/D$. This works for every possible selected sublist, since $L$ is fixed before choosing $\delta$. The order is to fix $D$, bound the color count by the untrimmed upper mass estimate and $|A|\ge(1-1/D)\delta$, choose $L$, then choose the trimming thresholds and finally shrink $\delta$. No constant depending on the trimming thresholds enters the choice of $L$.

Since $|A|/\delta\to1$ and $p>1/t$, the probability of an inactive terminal copy of $G$ is at most $C_{a,t}\eta+o(1)$. Let $U$ be the union of the active copies. Outside $U$ every contribution to $N_D$ comes from an inactive copy. By symmetry, and since the determinants tend uniformly to one,
\[
 \frac{D}{b_D}\E|\{N_D\ge\chi D\}\setminus U|
 \le\frac1{\chi b_D}\E\sum_{\rm inactive}|TA|
 \le\frac{C_{a,t}\eta+o(1)}{\chi}.
\]
The cutoff $\chi D$ permits this estimate without a rate of convergence for the marked probabilities. Apply $|U|\le\Phi_I(t)|E|$ after the common dilation. Take the indicated subsequential limit, then $\eta\downarrow0$ and finally $\chi\downarrow0$. The strictly positive finite factor $2\E(1/Q_*)$ cancels, giving $\Phi_I(t)\ge e^a$. Let $a\uparrow a_t$. Finally $a_t=\log t+\log(1+a_t)$ gives the stated expansion.
\end{proof}

\subsection{Sharpness for independent branching trees}

The following comparison isolates a place where the unit coefficient can also be proved from above. It concerns an auxiliary class of finite tests. Its upper bound uses the exact independence at a split, a property that would require additional justification for overlapping affine copies.

Start with the certain event on a probability space. Allow any finite sequence of the following operations on lists of events. A serial step intersects every event of one list with a new event independent of the entire list, of probability $p\in(0,1]$. A parallel step joins lists carried by independent coordinates of a product space. Write $\Psi(t)$ for the supremum of
\[
 \frac{\Pr(\bigcup_{j:\,\Pr(E\mid A_j)>1/t} A_j)}{\Pr(E)}
\]
over all resulting lists $(A_j)$ and events $E$ of positive probability. Any nonempty sublist can be made by the same rules.

\begin{proposition}\label{treeoptimal}
For every $t>1$ the independent tree tests satisfy $\Psi(t)=e^{a_t}$.
More precisely, if a list has union probability $u$, it admits coefficients $c_j\ge0$ with $\sum_j c_j\Pr(A_j)=u$. The same coefficients work for every sublist $J$ in the following inequality. Set $H_J=\sum_{j\in J}c_j\ind_{A_j}$ and $z=\E H_J$. Then
\begin{equation*}\tag{2.a}\label{treeexcess}
                    \E(H_J-r)_+\le z e^{-r}\qquad(r\ge0).
\end{equation*}
\end{proposition}
\begin{proof}
Here and below $x_+=\max(x,0)$. The right side is the mean excess of a variable $Y_z$ that is zero with probability $1-z$ and otherwise has the exponential distribution of mean one. For negative thresholds the two excesses are equal by equality of means. A single certain event with coefficient one uses $(1-r)_+\le e^{-r}$. A serial step multiplies a sum by an independent bit. The mean and the nonnegative-threshold excess both acquire the same factor.

Merge parallel lists two at a time. If the two union probabilities are $a,b$, write $u=a+b-ab$ and $c=u/(a+b)$. Multiply the coefficients in both children by $c$. This gives the required full mean. On arbitrary retained leaves the two old means $a',b'$ satisfy $0\le a'\le a$, $0\le b'\le b$, and the new mean is $z=c(a'+b')$. Condition first on one summand and then on the independently replaced other one, using the comparison at real thresholds. Thus the new excess is bounded by that of $c(Y_{a'}+Y_{b'})$ with independent variables. Integrating the density $x e^{-x}$ when both terms are positive gives
\[
             \E\big(c(Y_{a'}+Y_{b'})-r\big)_+
              = e^{-r/c}(z+a'b'r)\le z e^{-r}.
\]
Indeed if $z>0$, then $a'b'/z\le ab/[c(a+b)]=1/c-1$ by monotonicity of $a'b'/(a'+b')$ in each entry. This proves \eqref{treeexcess} by induction. If $z=0$ the retained sum is zero almost surely. This induction uses the coefficients fixed by the full tree even on a proper sublist. It also persists with the scaled mean upon multiplying the entire sum by a factor in $[0,1]$.

Apply the full comparison after first discarding inactive leaves. Write $H$ for the sum on this whole active list, with weights chosen for the list. If $R=u/\Pr(E)>1$, use $r=\log R$ to get
\[
              u/t<\E(\ind_E H)\le r\Pr(E)+u e^{-r}
                                 =u(1+r)e^{-r}.
\]
Hence $r<a_t$. This gives the upper bound.

For the lower estimate use two independent copies of the previous list, each independently thinned by $1/2$, at each of $D$ steps. The terminal count $N_D$ has generating function $f^{\circ D}$ with $f(x)=(1+x)^2/4$. The recursion $u_{j+1}=u_j-u_j^2/4$ for $u_j=1-f^{\circ j}(x)$ gives $\Pr(N_D>0)\sim4/D$ at $x=0$, by taking reciprocal differences. At $x=e^{-4s/D}$, $s>0$ fixed, those differences are $1/4+O_s(1/D)$ uniformly, so $D(1-\E e^{-4sN_D/D})\to 4s/(1+s)$. Thus $4N_D/D$ conditional on survival converges in law to the exponential distribution of mean one. Its conditional mean tends to one since $\E N_D=1$, giving uniform integrability. Indeed subtract the converging expectations of the bounded continuous truncations at height $M$ from the converging first moments. The resulting limiting mean excess tends to zero as $M\to\infty$, which also controls the first-moment tails at $2M$. For $E=\{4N_D/D>a\}$, symmetry gives
\[
 \Pr(E\mid A_j)=\E[N_D\ind_E]\to(1+a)e^{-a}.
\]
For $0<a<a_t$ all leaves are therefore active eventually, and the ratio tends to $e^a$. Let $a\uparrow a_t$.
\end{proof}

\section{Exact coefficients for invariant pairs at the logarithmic boundary}\label{calibrate}

Here and below logarithms without a subscript are natural. Whenever a coefficient $c$ is prescribed, the implicit constants in \eqref{homweak} and the growth comparisons may depend on it as well. The indicator tests alone require such dependence as $c$ increases. Constants specified to depend only on dimension in the proof are uniform in $c$ and $K$. We show that a whole half-line of coefficients is attainable. This proof gives a quantitative remainder. Section~\ref{unitsec} will treat the optimal threshold by a different argument.

\begin{theorem}[Prescription at logarithmic order]\label{caltheorem}
For every $d\ge1$ there is a finite $c_0(d)$ such that for every $c\ge c_0(d)$ and every positive integer $K$ the pair and triple in Theorem~\ref{homopposite} can be chosen with
\begin{equation*}\tag{3.a}\label{callimit}
 \sup_{\varnothing\ne I\subset(0,\infty)}
       \left|\frac{\Phi_I(t)}{t\log t}-c\right|\lesssim_{c,d,K}(\log t)^{-1/2}\quad(t\to\infty).
\end{equation*}
The smaller basis satisfies \eqref{homweak} with $A(t)=t(1+\log^+ t)$. The divergence witness belongs to that class.
\end{theorem}

The private masks already have an upper estimate of order $t\log t$. Adding this estimate to one with the desired coefficient would leave a fixed error. We assign part of the output to small central cubes in the input. Outside the assigned output a local moment estimate charges the same input only for the logarithm of the reciprocal of its density in those cubes.

\subsection{The family responsible for divergence}\label{calbad}

Keep only the first family of Section~\ref{homsec}, its variants and the ordinary cubes. In a stage with $N$ columns put
\[
 R_N=\sqrt{1+\log N},\qquad G(x)=x/R_N .
\]
Use $G(x)$ in place of $F(x)$ in the lengths, ranks and windows \eqref{heightwindows}. Require $G(x)\ge b^{D+2}$, $N\le\min(x^{1/4},b^{x/12})$ and, for consecutive columns even across stages,
\[
              x_{\rm next}>(N x)^8 .
\]
Choose parameters in order as in \eqref{homcaps}. We may require the heights below to double successively. All these conditions are lower bounds on the next choice. For each stage with parameter $B=b^M$ require products up to order $\lceil 100 B^4\rceil$, and make each successive mesh at most $\exp(-B^4)$ times the preceding mesh, including at the initial step of a stage. These are finite additional requirements at each step.

The estimates \eqref{homsize} hold with the new lengths, since $b^{a_{ij}}\le NG(x_j)$ and $|E_j|\asymp b^{-x_j}/(NG(x_j))$. Consequently the proof of Lemma~\ref{homrecover} is unchanged. For the smaller basis use the proof of \eqref{homweak} with the desired norm bound in \eqref{homnorm} now $C l |U|^{1/n_l}$. The private proof gives this bound. In the column proof the expression is
\[
       n_l+G(x)+n_l G(x)/x\lesssim l
       \qquad (b^l>b^x/D_0')
\]
where $D_0'$ denotes the fixed lower-threshold constant in \eqref{heightwindows}. This follows from $x<l+\log_b D_0'$ and $R_N\ge1$. The high-window inclusion uses $b^{2a_{ij}}\le(NG(x_j))^2$. All other steps, including the grouping by disjoint windows, use just these bounds. For the larger basis take the stage function in Section~\ref{homsec} with coefficients $(N x_j |E_j|)^{-1}\asymp b^{x_j}/R_N$. Each term costs $O(1/N)$ and the harmonic sum is divided by $R_N$. In detail $|E_j^+|\lesssim |E_j|$ and the logarithm of the height is $O(x_j)$. Thus the modular of one summand is $O((1+x_j)/(Nx_j))$. In a row the separate summands give a lower bound
\[
   \sum_j\frac{b^{a_{ij}}}{N x_j}
      \gtrsim \frac1{R_N}\sum_{k=1}^N\frac1k .
\]
The estimate uses the original column pieces, which need not be disjoint. Since $\log N/R_N\to\infty$, the same construction with $\sum_q q(q+1)R_{N(q)}/\log N(q)<\infty$ gives the required witness.

\subsection{A family common to both bases}\label{centralcommon}

Take heights $s_j\to\infty$ and desired inverse volumes $P_j\to\infty$. For this section take $s_j=e^j$ and $P_j=cj$, with $c\ge1$. Start sufficiently far out. The construction also works with other heights. Write $O=(0,1)^d$. In $O$ place a concentric open cube $D_j$ of side $\delta_j=(s_jP_j)^{-1/d}$. Put
\[
 M_j=\lfloor\log_b P_j\rfloor-1,\qquad B_j=b^{M_j},\qquad
                  b\le P_j/B_j<b^2 .
\]
Use a private mask $X_j$ of $M_j$ successive grids of cubes, with independent pairs of neighboring cells in the first coordinate on each line of cells, as in Appendix~\ref{random}. Use a separate global order for this family. Impose the balance errors $2^{-p-4}$ at global step $p$, the enlarged orders and mesh gaps above with $B=B_j$, and first mesh $\rho_{j,1}<\delta_j^2$. Thus $B_j|X_j|\to1$. Contract each final surviving cube about its center by the same factor to obtain $X'_j\subset X_j$ of volume $1/P_j$. The common basis contains all homotheties of
\[
                  H_j=X'_j\cup D_j,\qquad
                  1\le P_j|H_j|\le1+s_j^{-1}.
\]
Every point of $O$ is within maximum-norm distance $3\rho_{j,1}$ of $X'_j$, by pairing and balance on later grids.

We give the localization of the block estimate needed for $H_j$. A block first fixes $j$, a dyadic scale $L_0\le L_T<2L_0$ and a cube of side $L_0$ for $u_T$. Normalize the parameters into $[0,1]^d\times[1,2]$. In this block allow any finite sublist, including the lists in parameter boxes of side $\zeta_j=\delta_j^2$ used below. Write $\tau=(\sum_{a=0}^{M_j}b^a)^{-1}$. Choose the separation parameter $\lambda_j$ smaller than $\zeta_j/100$ and small enough that the endpoint strips of the block proof have total volume at most $\tau e_j$, where $e_j=\min(j^{-2},s_j^{-1/2})$. This choice precedes the grids.

\begin{lemma}[Local block estimate]\label{localshell}
For each nonempty such list there is a number $\tau\le v\le2$ and a probability $\mu$ on its maps satisfying \eqref{ball} with $v$ in place of $V$, using all $d+1$ parameters and radii $\lambda_j\rho_{j,a}$. The union of the copies of $X_j\cup D_j$ in the normalized block meets every axis-parallel box $J\subset[0,3]^d$ in volume at most
\[
                        C_d v (|J|+e_j).
\]
Here and throughout this section $C_d$ denotes a variable dimensional bound, independent of $c$ and $K$.
\end{lemma}
\begin{proof}
Run the greedy additions in Lemma~\ref{block} with the maximum norm on the $d+1$ parameters. Take $v$ to be the final mass, at most $\tau\lceil1/\tau\rceil$, and take the same restricted probability on the retained atoms. The potential calculation gives the asserted inequality. If $v\ge1/2$ the volume estimate is immediate.

For smaller $v$ use the process of Subsection~\ref{stop} with initial weight $A_0\tau$ per addition on its unit cube and all $M_j$ private steps. Require the integral inequality \eqref{stopped} on each box $J$ with error $\tau e_j/M_j$ per step. Its initial integral on $J$ is at most $A_0 v |J|$. The covariance calculation is unchanged, with $A_0=2000$ and $\kappa=1/64$ as in Subsection~\ref{stop}. The union of the private parts, except for the strips, is covered by the stopped set by the same reciprocal decrease as in Lemma~\ref{block}, with $a=0$. In fact neighbors at distance $\lambda_j\rho_{j,h}$ agree off the strips in every coordinate through step $h$, so the incoming weights have the same lower bound there. The strips cost at most $C_d\lceil1/\tau\rceil M_j\lambda_j$ before the choice of $\lambda_j$. The final integral controls the stopped volume since $\psi(1)=7/8$. Every target map has a neighbor among the additions within $\lambda_j\rho_{j,1}$, by termination and $v<1/2$. The central cubes thus cost at most $C_d(v/\tau)\delta_j^d\lesssim_d v/s_j$. For the sequences used here $s_j^{-1}\le e_j$ eventually.

For completeness the required choices of the grids are simultaneous. With earlier grids fixed, changing one pair at mesh $\rho$ changes a stopped integral by $O_{d,j}(\rho^d)$, and there are $O_d(\rho^{-d})$ pairs. Rounding the map parameters and all test-box endpoints to precision $\rho^2$ costs $O_{d,j}(\rho)$ by the strips at the grid faces. The number of choices grows polynomially in $1/\rho$ for each fixed order and stage, since the stopped list has length at most $\lceil1/\tau\rceil$. Thus the bounded differences estimate of Appendix~\ref{random} enforces all tests, including balance. For the separated product tests replace intervals by boxes in \eqref{raw} and $L_*$ by $L_*^d$ in the error scaling. After normalizing by the larger of two active maps, sharing a pair requires
\[
                 \|(1-s)y-u\|_\infty\le 2s\rho .
\]
At fixed positive separation this is empty for small $\rho$ or $|1-s|$ is bounded below by a fixed multiple of the separation. The exceptional volume tends to zero. The same sensitivity and rounding estimates now give the raw product tests with any fixed tolerance. A nonzero product requires each enclosing cube to meet the largest one, so normalized translations are bounded. If a normalized side is below $\rho$, its enclosing volume bounds both integrals by $O_{d,j,n}(\rho^d)$ at fixed order $n$. Otherwise rounding moves faces by $O_d(\rho^2)$ at total volume cost $O_d(\rho)$ per map. Use half the separation margin after rounding. A changed pair affects volume $O_d(\rho^d)$ per slot. This justifies uniformity without a lower bound on the original side ratios. Use representatives in occupied parameter boxes to retain the separation. Splitting along the finitely many earlier grid faces and allowing their maximum product height gives the error $2^{-p}(L_*\sigma_p)^d$ at step $p$ in place of \eqref{newdisc}. This proves feasibility in the global order, including for arbitrary earlier subsets of multipliers.
\end{proof}

In particular the full block bound and the charge \eqref{rowcharge} hold for enlarged outputs $X_j\cup D_j$, with distance in all parameters. The private proof of Lemma~\ref{homweights} applies with $a=0$, and with $f_T=B_j\ind_{TX_j}$. In the prefix estimate a cube passing through a surviving point contains a subbox in the enlarged test cube of side comparable to the smaller of the two sides. Complete pairs and later balance give \eqref{prefix} there. Reverse deletion costs at most $2r^d$ for smallest side $r$ by the error just proved.

The common family satisfies \eqref{homweak} whenever $A$ obeys \eqref{homgauge} and $P_j\lesssim A(s_j)/s_j$. Indeed, for $h=16|f|/\lambda$, the part of $D_j$ with $h\le s_j$ contributes at most one in parent normalization. On $h>s_j$ use $P_jh\lesssim A(h)$ and the enclosing cube, as for the second family in Section~\ref{homsec}. For $X'_j$ use $P_j\lesssim B_j$, discarding $l>B_j$ by cube comparison and using the simultaneous private bound and Lemma~\ref{homlevels} on the remaining levels. In particular on indicators the union of the whole copies triggered by
\begin{equation*}\tag{3.b}\label{ordinaryonly}
              P_j L_T^{-d}|E\cap TX_j|>1/u
\end{equation*}
has measure $O_d(u(1+\log u)|E|)$ for $u>1$, for either sequence of heights. For example, put $b^{l-1}<16u\le b^l$. On $B_j<l$ use the enclosing cube at reciprocal level $O_d(ul)$. For the other indices the weighted sum $H$ with private cutoff zero satisfies $|\mathcal U|/u\lesssim_d\int_E H$ and $\|H\|_{l+2}\lesssim_d l|\mathcal U|^{1/(l+2)}$ for their union $\mathcal U$. The full block bound includes $D_j$. H\"older and boundedness of $(ul)^{1/(l+1)}$ give \eqref{ordinaryonly}.

\smallskip\noindent\emph{Lower bound at a single diameter.}
Use as input the concentric cube of side $\delta_j+8\rho_{j,1}$. All translations of $H_j$ by vectors of maximum norm below $4\rho_{j,1}$ have at least $|D_j|$ input mass and cover $O$. They are active for $t>s_j+1$. A common dilation gives the same ratio at any one prescribed diameter. The thinning argument at the start of Appendix~\ref{sharpboundary} preserves any diameter restriction. In particular, on a finite list at diameter $r$, keep the fraction $u/t$ of the input on every membership atom. All strict tests at $1/u$ then remain strict at $1/t$ on the same list. Thus for $s_j+1<u<t$ we have
\[
 \frac{\Phi_{\{r\}}(t)}{t}\ge\frac{\Phi_{\{r\}}(u)}u
 \ge \frac{(\delta_j+8\rho_{j,1})^{-d}}{u}.
\]
Let $u\downarrow s_j+1$. With $j=\lfloor\log t\rfloor-1$ this gives at least $c\log t-O_{c,d}(1)$, since $\rho_{j,1}/\delta_j\le\delta_j$. The thinning is needed here because $e^j/t$ need not tend to one. The upper bound will use all diameters.

\subsection{Dividing the output at a fixed height}\label{caldivision}

Write $h=\log t$, $\epsilon=h^{-1/2}$, and take $h$ large. All estimates with $o(1)$ below are uniform in the finite active list and in $0<|E|<\infty$, for fixed $c,d,K$. For variants we will use the containing parents at half the original threshold. All copies of the common family will be tested at the original threshold.
 
For the common family with $j<\sqrt h$ the enclosing cubes give cost $O_{c,d}(t\sqrt h\,|E|)$. For $j>h+1$ the central cube contributes at most $e^{-1}/t$ in parent normalization. Keep these maps on the common list below, with the ordinary integral supplying a fixed fraction of the threshold. Estimating their union separately by \eqref{ordinaryonly} would lose the coefficient. For each active $T$ in the remaining range $\sqrt h\le j\le h+1$ write
\[
 D_T=TD_j,\quad m_T=\min\big(|D_T\cap E|,L_T^d/(tP_j)\big),
 \qquad q_T=tP_j m_T/L_T^d .
\]
If $q_T\ge\epsilon$ place a cube $S_T$ concentric with $D_T$ of volume $q_T L_T^d$. In decreasing order of the side of $S_T$ retain the index if $D_T$ is disjoint from all previously retained central cubes. Denote the retained indices by $i$ and their stage numbers by $j_i$. Put $r_i^d=|S_i|$ and choose $E_i\subset E\cap D_i^{\,*}$ of measure $m_i$, where $D_i^{\,*}$ denotes the actual retained central cube. Thus
\begin{equation*}\tag{3.c}\label{calallocation}
 E_i\ \text{are disjoint},\qquad r_i^d=t c j_i |E_i|,\qquad
 |D_i^{\,*}|/|E_i|=e^{h-j_i}/q_i .
\end{equation*}
Use homothetic enlargement about centers to put
\[
                        V=\bigcup_i (1+10\epsilon)S_i .
\]
Every $(1+4\epsilon)S_T$ is in $V$. Indeed the ratio of the side of $D_T$ to that of $S_T$ is at most $\delta_j\epsilon^{-1/d}=o(\epsilon)$, and any rejection touches an earlier central cube with at least as large a corresponding $S_i$.

\smallskip\noindent\emph{Mixed contributions.}
For each middle stage subdivide the normalized parameter blocks into boxes of side $\zeta_j$. Within each nonempty group of active maps let $q$ be the largest $q_T$ and let $T_0$ realize it. If $q>1-\epsilon$, all its output cubes $TO$ are in $V$ for large $h$, by the preceding inclusion and $\zeta_j=o(\epsilon)$. Otherwise put $\Delta=1-q\ge\epsilon$. If $q\ge\epsilon$, the portions outside $V$ lie in the difference of a cube of side $(1+C_d\zeta_j)L_{T_0}$ and $S_{T_0}$, with the same center. This difference is a union, up to faces, of at most $2d$ boxes of total normalized volume $O_d(\Delta)$. Intersect the boxes with $[0,3]^d$ in normalized coordinates. When $q<\epsilon$ use the entire block. Since $e_j\le h^{-1}$, Lemma~\ref{localshell} bounds the group output outside $V$ by
\[
                          C_d v\Delta L_0^d .
\]
On every active map in the group the ordinary integral satisfies
\[
               \int_E B_j\ind_{TX_j}\ge b^{-2}\Delta L_T^d/t .
\]
This uses $P_j|H_j|\ge1$ and the actual maximum of the central contributions. In particular a small shortfall in that contribution incurs a proportionally small output bound. Treat the groups with $j>h+1$ as full blocks with $\Delta=1$ and a smaller absolute constant in the last inequality.

Assign the portion of this union outside $V$ disjointly to its first covering groups. For a group assigned volume $W$ set
\[
                   \omega_T=\frac{W\mu(T)}{\Delta L_T^d}.
\]
Groups with $W=0$ can be omitted. The charge \eqref{rowcharge} holds with a dimensional constant. Indeed $W/(\Delta L_0^d)\lesssim_d v$, so use \eqref{ball}. For a fixed partner at most boundedly many original blocks contribute, and in each the parameter neighborhood for every charge lies in a box of side $O(\lambda_j\rho_{j,1})<\zeta_j$ up to a fixed factor. It meets only boundedly many subdivisions. This also explains the use of a grid in all coordinates for these masks. Only a fixed partner's neighborhood is counted in this argument. No sum over all parameter subdivisions is taken in the charge estimate.

\smallskip\noindent\emph{The rows of Section~\ref{calbad}.}
For the moment consider the full parents alone at threshold $1/(2t)$. Discard $B<\sqrt h$ at cost $O_d(t\sqrt h\,|E|)$ by cube comparison. Put $a=\lfloor(\log_b h)/4\rfloor$. The columns with $x>\log_b t+C_1$ contribute at most $1/(8t)$ in total by \eqref{homsize} and the gaps, for a sufficiently large fixed $C_1$. Among all remaining columns at most one has $NG(x)>b^a$. Indeed $x_{\rm next}>(Nx)^8$ would then exceed $\log_b t+C_1$ for large $h$. All ordinary parts and all the other remaining columns are in $X_{i,>a}\times Q$ up to null sets.

Allowing the factor two in the threshold covers \emph{every} active variant by its actual full parent, since its relative volume is greater than $1/2$. A parent can now be assigned to one of two lists according as the aggregate contained in the private mask or the possible exceptional column supplies at least $1/(8t)$ in parent normalization. For the former use $f_T=B\ind_{T(X_{i,>a}\times Q)}$. For the latter drop $S$ and use the fixed column majorant in Lemma~\ref{homweights}. In either case
\[
                   \int_E f_T\gtrsim L_T^d/t .
\]
Use the original block probabilities, assigning just the output outside $V$ to blocks, and set $\Delta=1$ in the weight formula. In particular the charge estimate persists. The fixed-column rank selection uses this list's own weights. Ordinary cubes themselves cost $O_d(t|E|)$.

\subsection{Local moments on the central cubes}\label{calmoment}

There are at most three lists, the common family, private rows and the one exceptional column. Remove maps whose whole output is in $V$ before assigning any outside volume. In a middle group the maximum $q$ already used may be kept, since it is an upper bound for the remaining maps. Even if the maximizing map is removed, its contracted cube when $q\ge\epsilon$ is still covered by $V$. The same shell bounds the new group's output, and the box estimate applies to its recomputed mass. Recompute the block probability and $v$ on the remaining list. For each list write $W_*$ for the total assigned volume. It is enough to estimate nonzero $W_*$. For the common family use $f_T=B_j\ind_{TX_j}$. In each list we have
\[
 \sum_T\omega_T\Delta_T L_T^d=W_*,
 \qquad \sum_T\omega_T L_T^d\le W_*/\epsilon .
\]
Here $\Delta_T$ is constant in each group. We shall use a selected sum $H=\sum_{\rm sel}\omega_T f_T$. In each list define the nonnegative function $P$ using the \emph{original} weights. Use $P=\sum_T\omega_T f_T$ in the two private cases. For the exceptional column of parameter $x$ and length $\ell$ use
\[
                 P=b^{\ell-x/2}\sum_T\omega_T f_T+
                               \sum_T\omega_T\ind_{TO}.
\]
Balance gives
\begin{equation*}\tag{3.d}\label{calP}
                 \int P\le C_d\sqrt h\,W_* .
\end{equation*}
In the column case use $NG(x)b^{-x/2}\le x b^{-5x/12}$, and for the private rows $b^a\le h^{1/4}$ with $\Delta=1$. Only the common family needs the factor $1/\epsilon=\sqrt h$, and there $a=0$. Fix $A_d$ large enough that the cube maximal level set of $P$ at $A_d\sqrt h$ has volume at most $W_*/8$. This choice is uniform over all three lists.

\begin{lemma}[Two scales in the moment bound]\label{calmiddle}
There is a selection with $W_*\le C_d t\int_E H$. For $n=\lceil h\rceil+3$ it satisfies
\begin{equation*}\tag{3.e}\label{calglobal}
                \|H\|_n\le C_d h(W_*/\epsilon)^{1/n}.
\end{equation*}
For any retained $i$ for which $\av_{32 S_i}P\le A_d\sqrt h$ and any integer $3\le n\le\lceil h\rceil+3$, the same selection satisfies
\begin{equation*}\tag{3.f}\label{callocal}
       \left(\av_{D_i^{\,*}} H^n\right)^{1/n}
                    \le C_d \big(n+\sqrt h\big).
\end{equation*}

\end{lemma}
\begin{proof}
Prune by $\av_{J_T}P\le A_d\sqrt h$ as in \eqref{pruning}. The assigned sets of discarded groups are in the ordinary cube maximal level set, so the lost weight measured with $\Delta_T$ is $\le W_*/8$. In the column case impose also the rank selection of Lemma~\ref{column} at loss at most $W_*/8$. Its proof needs only the upper bound on assigned volume per block. Thus at least half the assigned weight remains. The integral lower bounds give the first assertion.
All lists have the required orders. In the first family $B\ge\sqrt h$, and in the common family $B_j\ge\sqrt h/b^2$. Thus $\lceil100B^4\rceil$ in the respective stage dominates $\lceil h\rceil+3$ for large $h$. For the global expansion use the smallest-side rule of Lemma~\ref{homweights}. For the local expansion integrate the product only on $D_i^{\,*}$ and use its side $u$ in place of the smallest side. Each contributing map has $L_T\ge r_i/4$. Otherwise $TO$ meets $D_i^{\,*}$ and is contained in $S_i$, contradicting its retention outside $V$. The additional box of integration is allowed by the raw product test. A kept multiplier is past its crossing at $u/128$, so reverse deletion leaves integral at most $2u^d$, including the transverse factor for line masks.

Here is the comparison between the two scales. Each slot has at most one transformed mesh in $[u/128,r_i/128]$, since
\[
                r_i/u\le (c j_i e^{j_i})^{1/d}
\]
and the successive ratios are bounded by $\exp(-c_d h^2)$ with a positive dimensional $c_d$. Hence the index $k$ at the smaller crossing exceeds the index at $r_i/128$ by at most one. At the latter crossing the prefix argument applies on $32 S_i$. In detail the common point lies in the central cube $D_i^{\,*}$, and $L_T\ge r_i/4$. At the first step use the enclosing cube as previous cell. If the previous surviving cell has transformed side at least $r_i/128$ but below $r_i$, take the whole cell for balance. If its side is at least $r_i$, take a subbox of side $r_i/2$ meeting the point in its closure and lying in the cell and $32S_i$. Complete pairs at the crossing and balance afterwards suffice. When there is no crossing the last cell suffices. On the line the transverse overlap has at least a fixed multiple of $r_i^{d-1}$. Thus the extracted prefix scalar is bounded by the corresponding local average as in \eqref{prefix}, losing at most one additional factor $b$.

In the private case sum backwards as in \eqref{homprivate}. In a local tuple the first slot too can use the average bound, with no omission. Each slot costs at most $C_d(\sqrt h+n)$ after summation. In the global tuple the first slot contributes at most $C_d b^a W_*/\epsilon$ including volume, with $a=0$ for the common family, and the other slots have the same bound as before.

For the column case a large prefix costs at most $C_d\sqrt h$ after summation by the first term of $P$. A representative costs at most $C_d b^{-x/3}\sqrt h$ by the second term, using the lower bound on the average of $\ind_{TO}$ for a contributing slot. For sufficiently large $h$ this is bounded by $C_d b^{-x/4}$. Indeed $N\le x^{1/4}$ implies $h^{1/4}/b<x^{5/4}$ and the asserted exponential saving follows. A private omission costs $C_dn$, and closeness to one of $R$ representatives costs $C_d R G(x)$ by the rank selection. With no distinguished smallest slot there may be $R=0$. Including all patterns, the local $n$th root is bounded by
\[
 C_d\max_{0\le R\le n} b^{-xR/(4n)}
        \big(\sqrt h+n+R G(x)\big)
       \lesssim_d \sqrt h+n+nG(x)/x .
\]
This uses $n-R$ ordinary factors, enlarged to $n$ factors of size at least one. The global bound follows in the same way, with the first representative supplying the volume factor $W_*/\epsilon$ and its exponential saving. As $G(x)/x\le1$, both estimates follow.
\end{proof}

\subsection{Adding the estimates with the leading constant intact}

Let $W$ be the sum of the $W_*$ over the lists. By \eqref{calglobal} and H\"older, $W\lesssim_d th|E|$. Indeed, if $W_*>th|E|$, divide the first assertion of Lemma~\ref{calmiddle} by $W_*^{1/n}$ and use boundedness of $(th/\epsilon)^{1/(n-1)}$.

Call $i$ good if the condition in \eqref{callocal} holds for all lists. By \eqref{calP} and the cube maximal inequality, the enlarged cubes $(1+10\epsilon)S_i$ with bad indices have total union volume at most $W/8$. Write $E_0=E\setminus\bigcup_{i\ {\rm good}}E_i$. We thus have
\begin{equation*}\tag{3.g}\label{calV}
       |V|\le (1+10\epsilon)^d c t
                        \sum_{i\ {\rm good}} j_i |E_i|+W/8.
\end{equation*}
For $E_0$ use \eqref{calglobal}. If $|E_0|\ge |E|/h$, the factor $(W_*/(\epsilon |E_0|))^{1/n}$ is bounded by a dimensional constant. If $|E_0|< |E|/h$, replace its measure in H\"older's upper bound by $|E|/h$. Consequently $\int_{E_0}H\le C_d h|E_0|+O_d(|E|)$.

On $E_i$ for good $i$ use $n_i=\lceil(h-j_i)_+\rceil+\lceil\sqrt h\rceil+3$ if this is at most $\lceil h\rceil+3$, and $\lceil h\rceil+3$ otherwise. Then \eqref{calallocation} gives
\[
 (|D_i^{\,*}|/|E_i|)^{1/n_i}\le
        \exp\big(((h-j_i)_++\log(1/\epsilon))/n_i\big)\le C .
\]
So H\"older and \eqref{callocal} give $\int_{E_i} H\le C_d((h-j_i)_++\sqrt h)|E_i|$. This bound is uniform in the retained index. Summing over disjoint inputs and the at most three lists gives a finite dimensional constant $C_*(d)$ with
\[
 W\le C_*(d)t\left(h|E_0|+
                \sum_{i\ {\rm good}}(h-j_i)_+|E_i|\right)+O_{c,d,K}(t\sqrt h\,|E|).
\]
In particular no factor depending on the choice of the desired coefficient occurs in $C_*(d)$. The full output costs at most $|V|+W+O_{c,d,K}(t\sqrt h\,|E|)$. Take $c_0(d)=\max(1,9C_*(d)/8)$. Including the bad cubes in \eqref{calV} multiplies the estimate for $W$ by $9/8$. Since $\epsilon=h^{-1/2}$, the enlargement error is $O_{c,d}(t\sqrt h\,|E|)$. For $c\ge c_0(d)$ each good input pays at most $ct(h+1)$ per unit volume before the lower-order terms, since $j_i\le h+1$. This gives the unrestricted upper bound $ct\log t+O_{c,d,K}(t\sqrt{\log t})$. Finite exhaustion and the uniform single-diameter lower bound prove \eqref{callimit}.

The common indicator estimate implies density by approximation, and the smaller basis has the stated modular bound. The witness from Section~\ref{calbad} is in the common native class. The addition of a single orbit and the increasing exhaustion by positive bases work exactly as in Theorem~\ref{homopposite}. This concludes the proof.\hfill$\square$

\begin{remark}
Theorem~\ref{gammalower} and Theorem~\ref{caltheorem} bound the infimum of possible finite positive coefficients for invariant pairs between $1$ and $c_0(d)$. The separate construction in Section~\ref{unitsec} will identify the infimum. The estimate here gives an additional quantitative error bound for large coefficients. The unit lower bound concerns the unrestricted halo. For the examples just constructed the stronger finite-height lower estimate in Theorem~\ref{gammalower} holds on every nondegenerate diameter interval, since the dense private cells in the common family give widths bounded below in every direction while the volumes go to zero. The exact leading equivalent for singleton diameters follows separately from \eqref{callimit}.
\end{remark}

\section{Prescribing every positive coefficient above the boundary}\label{highercoeff}

\begin{theorem}\label{fullabove}
Assume \eqref{homgauge}, put $L(t)=A(t)/t$ for $t\ge1$, and suppose
\begin{equation*}\tag{4.a}\label{aregular}
 \frac{L(t)}{\log t}\longrightarrow\infty,\qquad
 \lim_{\eta\downarrow0}\limsup_{t\to\infty}
                 \frac{L((1+\eta)t)}{L(t)}=1 .
\end{equation*}
For every $c>0$ the invariant pair and triple in Theorem~\ref{homopposite} can be chosen so that
\[
           \Phi_I(t)\sim c A(t)
\]
uniformly over all nonempty $I\subseteq(0,\infty)$. In particular the coefficient can be prescribed for powers $p>1$ and for logarithmic powers $\beta>1$.
\end{theorem}
\begin{proof}
We separate the family responsible for divergence from the family providing the leading term.

\smallskip\noindent\emph{Divergence with a smaller halo.}
For $x\ge1$ let $F(x)=L(b^{x-1})$. Then $F(x)/x\to\infty$. We construct a smaller gauge to which Section~\ref{homsec} applies verbatim. Choose integers $m_1=1<m_2<\cdots$, put $D(x)=q$ on $[m_q,m_{q+1})$, and define
\[
 \widetilde F(x)=\sup_{1\le y\le x} F(y)/D(y),\qquad
 \widetilde A(t)=t\widetilde F(1+\log_b t)\quad(t\ge1).
\]
Use $\widetilde A(t)=t$ below one. The quotient $\widetilde F/F$ tends to zero by first excluding a fixed initial segment and then increasing that segment. The monotone $\widetilde F$ has bounded unit-step growth, since $D$ is nondecreasing and $F$ has this growth. In the supremum at $x+1$ only $y>x$ need comparison. For $x\ge2$ use $F(y)/D(y)\le C F(y-1)/D(y-1)\le C\widetilde F(x)$, and on $1\le x\le2$ use boundedness of $F$ on $[1,3]$ and $\widetilde F(1)=1$. These facts give doubling of the new gauge.

Here are the simultaneous choices. At step $q$ take a power of two $N_q$ so large that $\sum_q q^3/\log N_q<\infty$, increasing the $N_q$ strictly. In that stage choose the $x_j$ successively beyond $m_q$ with $F(x_j)/q$ exceeding all previous plateaus, and
\[
             F(x_j)/x_j=\min_{m\in\N,\ m\ge x_j} F(m)/m .
\]
One obtains these integers by minimizing on successively later tails. Impose all the spacings of Section~\ref{homsec} with $\widetilde F(x_j)=F(x_j)/q$, including doubling of the input heights below. There are finitely many choices in a stage and the column lengths and caps are fixed as one goes. Take $m_{q+1}$ beyond the last selected parameter and sufficiently large that on $y\ge m_{q+1}$,
\[
 \frac{F(y)}{(q+1)y}\ge
 \max\left(1,\max_{\text{columns through stage }q}
                   \frac{\widetilde F(x_j)}{x_j}\right).
\]
Within the stage interval the minimum property supplies \eqref{homtail} for the new gauge. In all later intervals the displayed condition supplies it. To check the lower bound for a selected column at $x_j$, use $F(m)/m\ge F(x_j)/x_j$ for every integer $m\ge x_j$ still in its stage interval and $\widetilde F(m)\ge F(m)/q$ there. The later intervals use their respective cutoffs. The estimates give $\widetilde F(x)\gtrsim x$ first at integers and then everywhere by monotonicity. Between consecutive stages impose any outstanding lower bounds on the first new column. Thus Section~\ref{homsec} gives bases with halo $O(\widetilde A(t))=o(A(t))$ and positive estimate \eqref{homweak} for the smaller gauge.

The divergent stage sum now has heights $(N_q\widetilde F(x_j)|E_j|)^{-1}\asymp b^{x_j}$. Each term costs $O(q/N_q)$ in the \emph{original} gauge by doubling, while the average still gains the harmonic sum. After scaling and repeating as in Section~\ref{homsec}, the total cost is bounded by a constant times $\sum_q q^2(q+1)/\log N_q$. Use the original gauge also for the open neighborhoods of the exceptional set. Thus the larger basis fails on a compactly supported input with finite $A$-integral.

\smallskip\noindent\emph{The leading term.}
Use the common family of Section~\ref{centralcommon}. Take $s_j=\exp(\sqrt j)$ and $P_j=cL(s_j)$. The proof of the modular estimate there gives \eqref{homweak}. By monotonicity and \eqref{aregular}, $L(v)/L(t)\to1$ whenever $v/t\to1$ and $t\to\infty$. For $v\ge t$ squeeze between $1$ and $L((1+\eta)t)/L(t)$, and for $v<t$ exchange $v,t$ and take reciprocals. In each case first take the upper limit at fixed $\eta>0$. The largest $j$ with $s_j+1<t$ has $s_j/t\to1$. The central-cube lower bound gives $\Phi_{\{r\}}(t)\ge(1-o(1))tP_j$ simultaneously for all $r>0$.

For the upper bound fix $0<\eta<1/2$. All copies satisfying \eqref{ordinaryonly} with $u=t/\eta$ cost $O_{\eta,d}(t(1+\log t)|E|)=o(A(t)|E|)$. Every other active copy has
\[
          |TD_j\cap E|>(1-\eta)L_T^d/(tP_j),
          \qquad s_j<t/(1-\eta).
\]
Omit a fixed finite prefix for $O(t|E|)$ by cube comparison. In a finite list from the tail choose disjoint central cubes in decreasing order of $L_T$. If $\delta_*=\sup\delta_j$ on this tail, each rejected output lies in $(1+2\delta_*)TO$ for the earlier selected map whose central cube it met. The union thus costs at most
\[
 (1+2\delta_*)^d\,\frac{ct}{1-\eta}\,L(t/(1-\eta))\,|E|.
\]
First pass to the upper limit, then send the initial index to infinity and $\eta\downarrow0$. This proves the common equivalent. The previously proved test identities, the modular estimate and the divergence witness give both signs and the intermediate basis as before.
\end{proof}

\begin{proposition}[An obstruction for irregular gauges]\label{jumpcoefficient}
For some gauges satisfying \eqref{homgauge}, no halo has a finite strictly positive asymptotic coefficient relative to the given gauge, even without a restriction on invariance.
\end{proposition}
\begin{proof}
For $t>1$ strict superlevels imply $\Phi_I(t)=\sup_{1<u<t}\Phi_I(u)$, by monotone convergence for each indicator and interchange of two suprema. Take $A(t)=t\,2^{\lfloor\log_2(1+\log t)\rfloor}$ for $t\ge1$, and $A(t)=t$ below one. This is an admissible doubling gauge. At $t_m=\exp(2^m-1)$ the right value is twice the left limit. Left continuity of the halo therefore gives
\[
       \limsup_{t\to\infty}\Phi_I(t)/A(t)
                    \ \ge\ 2\liminf_{t\to\infty}\Phi_I(t)/A(t).
\]
Indeed approach each $t_m$ from below before increasing $m$. The gauge $t\,2^{\lfloor\log_2 t\rfloor}$ gives the same obstruction strictly above the boundary. Thus order equivalence alone cannot settle a question about a prescribed coefficient.
\end{proof}

\section{The unit coefficient for homothety-invariant bases}\label{unitsec}

We now use much smaller changes of density at successive grids. This permits a comparison with the independent trees of Proposition~\ref{treeoptimal} with loss tending to one. We use new families throughout the section.

\begin{theorem}[Optimal invariant coefficient]\label{unitmain}
For each $d,K\ge1$ there are bases as in Theorem~\ref{homopposite} with $A(t)=t(1+\log^+t)$, for which
\[
             \Phi_I(t)\sim t\log t
       \qquad\text{uniformly for }\varnothing\ne I\subset(0,\infty).
\]
Thus one is the smallest possible positive finite leading coefficient at this order for the unrestricted halo of an invariant negative basis.
\end{theorem}

We give details of the comparison. Two different trees will be used for upper bounds. In estimating the volume of a union one allows the maps to split just before the current grid decision. In estimating a product one keeps them together for one decision longer. The total extra cost in a product of $n$ factors is at most $p^{-n}$ if $p$ is the retention fraction. No error proportional to the number of generations occurs in that comparison.

\subsection{Parameters and grids}

Use the first family of Section~\ref{calbad} with the following changes. Each row uses genuine $d$-dimensional grids of cubes as in Lemma~\ref{localshell}. All private masks at a given depth of a stage use the same mesh, with independent choices for different rows. We suppress the stage index. Keep $b=3/2$, $D=\lceil\log_b N\rceil$, $G(x)=x/R_N$, $R_N=\sqrt{1+\log N}$, and the integer lengths $\ell_j=x_j+\lceil\log_b G(x_j)\rceil$, ranks $a_{ij}$, $M$ and $B=b^M$ of Section~\ref{calbad}. Require $N\le x^{1/4}$, $a_{ij}\ge D+2$, and increase all lower bounds on successive $x$ as needed there. Take a new common initial mask $Z$ of density $(1+o(1))b^{-3D}$, for instance an open union of dyadic cubes on a fixed sufficiently fine stage grid. This precedes every other mask of this stage and can be balanced with arbitrarily small relative error. Put
\[
 E_j=Z\cap S\cap Y_j,\qquad
 R_i=X_{i,>0}\cup\bigcup_j(E_j\cap X_{i,>a_{ij}}).
\]
Here $S$ consists of $D$ common steps. Each step of $S$, each column step and each private step is now subdivided into $q$ steps, with retention $p=b^{-1/q}$. We refer to these as individual steps. The integer $q$ is chosen after $N,M$ and all column lengths, and can be arbitrarily large. Write
\[
       m=qM,\qquad d_0=qD,\qquad A_i=q a_{ij}
\]
with the last notation used for one specified column. Private indices $v$ below run from 1 to $m$, so $X_{i,>a}$ requires steps $v>qa$. Before each of the first $d_0$ private steps put one common step of $S$. Between private steps $d_0$ and $d_0+1$ put all column steps in order. At each grid pair adjacent cells along the first coordinate, taking the patterns $11,10,01$ with weights $2p-1,1-p,1-p$. Choices for different pairs are independent. At this higher retention we need balance and the separated product tests. The union comparison below uses the one-grid union bound in place of the stopped integral, whose covariance constant was specific to $b=3/2$. Use the global grid order and the product tolerances of Lemma~\ref{localshell} with orders up to $\lceil100B^4\rceil$. Intersect the raw box tests also with any additional axis-parallel box. At a simultaneous step compare active maps separately for separation within each row. Choices in distinct rows are independent. The normalized multipliers in the raw tests are $p^{-1}X$ for a pass indicator $X$, of mean one on the unit cube. We specify the separations and further requirements below. Choose the margin $\theta_N$ of Section~\ref{unitweight} immediately after $q$ and before choosing any individual grid. Keep the mesh gaps from Section~\ref{calbad}, now at the individual steps. In particular each first private and first column mesh is below $1/128$. Impose the cell balances on every earlier parent. At $d_0+1$ the private mesh follows all column grids, so $\alpha_{d_0}$ is available for column separation and $\alpha_{d_0+1}$ can be chosen after the last column faces are known. Impose the additional two-row balances and translation tests described at the end of the proof in the same order.

Require the product of all relative balance factors of a stage to lie in $1\pm o(1)$ for every subsequence, for example by allowing errors with sum at most $1/N^2$. The first grid of a stage can be taken arbitrarily fine. In particular all these choices give
\begin{equation*}\tag{5.a}\label{unitmass}
 B|R_i|=1+o(1),\qquad
 |E_j|\asymp b^{-4D-\ell_j},\qquad
 B|E_j\cap X_{i,>a_{ij}}|\asymp b^{a_{ij}}|E_j| .
\end{equation*}
All stage errors here and below tend to zero uniformly in the row. The additional $Z$ makes the cost of the auxiliary portions of the \emph{output} negligible in the tree comparison. Its cost for the divergence input will be only an additive $O(\log N)$ in the logarithm of the height.

\subsection{An upper estimate for the volume of a block}\label{unitvol}

Use dyadic scale blocks $L_0\le L_T<2L_0$, allowing a common shift of the dyadic logarithmic scale grid, and normalized translation blocks as in Lemma~\ref{localshell}. At depth 0 subdivide the normalized $(u,L)$ parameters into half-open boxes of a common dyadic side $\alpha_0$. At every private depth $v$ refine these boxes to a dyadic side $\alpha_v$. These subdivisions are common to all rows and may be shifted together. Write $\mathcal P_v$ for the partition, including the scale and translation blocks in the labels. The parameter labels of $\mathcal P_v$ do not include the row. An occupied cell in a specified row gives a node of that row's tree. A root is a depth-zero cell in a specified row. Take $\alpha_0\le 1/N$ sufficiently small after the grid for $Z$. Take $\alpha_v$ sufficiently small after the $v$th private grid, before any following grid is chosen. In particular require $\alpha_v\le \rho_v/1000$ for that private mesh $\rho_v$. Here and below the faces at all depths are those of a single translated nested dyadic grid, clipped at the normalized block boundaries.

For a finite nonempty list in a root, give every occupied node at each depth $1\le v\le m$ its own independent bit with probability $p$ of passing. A map succeeds if every bit on its path passes. Denote the union probability by $u$. It is at least $B^{-1}$. Repeated terminal nodes are permitted. Write $L_g$ for the upper scale endpoint of the geometric parameter box in root $g$, clipped to its original scale block. This endpoint is common to all its rows and independent of their occupied maps. Thus $L_T/L_g=1+O(\alpha_0)$.

\begin{lemma}[Uniform comparison of unions]\label{unitunion}
The grids and parameter precisions can be chosen so that in every root $g$, for every finite list in its row,
\[
                    \left|\bigcup_{T\in g} TR_i\right|
                    \le(1+o(1))L_g^d u .
\]
The choices do not require any upper bound on the length of the list.
\end{lemma}
\begin{proof}
We work in normalized coordinates. For each occupied node at private step $v$ use one representative map, enlarging the images of its winning cells by $C_d\alpha_v$ in each direction. This contains the corresponding decisions of every map in the node. The same precision works for the preceding common step if present. For a column considered as one event use the precision $\alpha_{d_0+1}$, and for $Z$ use $\alpha_0$. The enlarged root cube has volume at most $(1+C_d\alpha_0)(L_g/L_0)^d$. We may clip enlarged sets to $[0,3]^d$ since the original images stay inside that box. We estimate a union by integrating the last decisions first.

Here is the uniform estimate for one grid with retention $p$. On any box $J$ in the normalized block and any list of $k$ copies, the expected volume in $J$ of their union is at most
\[
                 |J|\{1-(1-p)^k+(1-p)^2\}.
\]
At a point with at least two tests, each on a winning cell or a zero outside the cube, the bound by one suffices. For one test use its mean. In particular this bound does not require any separation. For a fixed finite cutoff on $k$ impose the same bound with arbitrarily small additive error on the actual grid, simultaneously for all maps and boxes. The sensitivity, rounding and polynomial count in Lemma~\ref{localshell} apply to unions as well. Enlargement costs at most $C_d k\alpha_v/\rho_v$ in normalized volume, where $\rho_v$ is the mesh (use the corresponding larger mesh for a preceding common step). Make this smaller than the prescribed error. For lists longer than the cutoff the trivial bound by $|J|$ suffices with additional error $(1-p)^k |J|$. Empty lists have zero error.

The same estimate applies to a whole column as one decision of retention $p^{q\ell_j}=b^{-\ell_j}$, with error $q\ell_j(1-p)^2|J|$ plus arbitrarily small additive error. To verify this, fix in advance a cutoff $k_0$ with $(1-b^{-\ell_j})^{k_0}$ arbitrarily small. For at most $k_0$ maps run the preceding one-grid estimate backwards through the column, on the boxes cut out by the earlier decisions of these maps. At each step represent a continuation of success probability $z$ by independently keeping the corresponding test with probability $z$. Averaging $1-(1-p)^k$ over the retained sublist gives exactly $1-\prod(1-pz)$. Earlier faces give a finite bound on the number of boxes before each new grid is chosen. The term proportional to $|J|$ adds only once per step since the boxes partition $J$. This proves the column assertion by induction. Enlarge the representative column sets only at the end using $\alpha_{d_0+1}$, sufficiently small for the finite cutoff and all column faces. Larger lists use the trivial estimate. Thus there is no dependence of an earlier mesh choice on the number of descendants of a future node.

Apply this integration rule to the ordinary union, with the root cube as the starting domain. At each depth, the earlier node tests are constant on boxes whose number has a finite bound fixed before the new grid. Indeed each earlier node count is bounded by its already fixed parameter partition, and each representative has a fixed finite grid. Within each such box keep the nodes with surviving ancestors and independently thin by their ideal continuation probabilities. Replacing their union by the preceding bound gives exactly the tree recursion. Equivalently, on that box the quantity before replacement is $1-\prod_v(1-z_v\ind_{\{\text{pass at node }v\}})$, the product running over eligible nodes at the current depth. The independent thinning gives its integral bound. This argument replaces one depth at a time in a spatial integral. Explicitly, for $k$ eligible nodes let $J'$ be a sublist retaining node $i$ with probability $z_i$ independently. Then
\[
             \E_{J'}[1-(1-p)^{\# J'}]=1-\prod_{i=1}^k(1-pz_i).
\]
The realized union averaged over $J'$ gives the integral with pass indicators. A uniform additive error on the box is averaged with weights summing to one. Thus no factor counting sublists appears. The box count for the next discrepancy budget involves only already fixed partitions and earlier faces. It needs no conditional distribution of a realized mask at individual points.

For one additional piece $E_j\cap X_{i,>a_{ij}}$, use the same nodes through $d_0$ with the $S$ decisions. At depth $d_0+1$ use a single decision for the whole column. Below each such node skip the private tests through $A_i$ and use the original private subtree after that. In the ideal experiment for this node let $v'$ be the union probability of these suffixes alone. The original private continuation from the node, including the node bit, has probability at least $p^{A_i-d_0}v'$. Indeed, conditional on the suffix outcomes choose one successful path if any, and test its missing bits independently. Since $b^{-\ell_j}\le p^{A_i-d_0}$, the replacement costs no more than the original node probability. Different nodes have disjoint descendant variables. Thus before the common factor $Z$ the ideal probability is at most $u$. Here $A_i-d_0=q(a_{ij}-D)$, and $\ell_j\ge a_{ij}-D$ follows from $a_{ij}\le\log_b(NG(x_j))$ and $D\ge\log_b N$. The comparison may therefore be made separately at each occupied node and propagated through the monotone union recursion. Integrate on the enlarged image of $Z$ at the root, of normalized volume at most $2b^{-3D}(L_g/L_0)^d$, using its finite box decomposition.

For precision, first choose $q$ so large that the total of all proportional errors for these $N+1$ computations is below $B^{-3}$, using $q((N+1)M+ND+\sum_j\ell_j)$ as an upper bound on their total number of steps and $1-p\le(\log b)/q$. Allocate a further total error below $B^{-3}$ to cutoffs and absolute discrepancies, dividing each absolute tolerance by the known bound on earlier pieces. All are feasible with the mesh order stated above. Adding the estimates gives a relative error $O_d(\alpha_0+Nb^{-3D}+B^{-2})$, since $u\ge B^{-1}$. This proves the lemma.
\end{proof}

\subsection{Weights from the early tree}\label{unitweight}

Fix a finite list of full parents with union $U$. Distribute $U$ measurably to a first covering map. Remove boundary maps so that distinct cells at each depth of the same stage are separated on the retained list. More precisely, choose a uniform shift of the dyadic scale grid in logarithmic coordinates, uniform normalized origins for the translation blocks, and a uniform shift modulo $\alpha_0$ for the nested subdivisions. For the subdivisions use the faces of the uncut periodic grid, as well as the separate faces of the enclosing block. Remove maps within relative margin $\theta_N$ of a face of any of these partitions through level $m$, in their respective coordinates. The mean lost assigned volume at this stage is at most $C_d(m+2)\theta_N$ times the stage assignment. Choose $\theta_N$ so that this factor is at most $1/N$ and take a shift with at most this loss. Use the same partitions across rows of a stage. Two remaining maps in distinct depth-$v$ cells have relative distance at least $c_d\theta_N\alpha_v$. This includes adjacent dyadic scales by the logarithmic margin. The separations required for the raw product tests are $c_d\theta_N\alpha_{v-1}$ at private step $v$, and $c_d\theta_N\alpha_{d_0}$ at column steps, with $c_d>0$ decreased if necessary. In the same normalized block two different cells separate by at least $\theta_N\alpha_v$ up to the scale normalization. Across translation blocks one uses the margin at their common boundary, and across dyadic scales the relative difference is at least $1-2^{-2\theta_N}$. All separations are known at the time of choosing the respective meshes.

For a root $g$ on the remaining list let $W_g$ be the total assignment of its maps. Thus $\sum W_g\le |U|$ and, on tails of stages, $\sum W_g\ge(1-o(1))|U|$. Use the ideal tree of Lemma~\ref{unitunion}. There are leaf weights $w_T\ge0$ with sum $u_g$ such that for each node $P$ at depth $v$, including the root at zero,
\begin{equation*}\tag{5.b}\label{unitmgf}
 m_P=p^{-v}\sum_{T\in P} w_T\le1,\quad
 \log\E\exp\left(\lambda\sum_{T\in P} B w_T
             \ind_{\{\text{path after }v\text{ succeeds}\}}\right)
             \le \frac{m_P}{1-\lambda}\quad(0<\lambda<1).
\end{equation*}
Use the coefficients $c_T$ of Proposition~\ref{treeoptimal}, splitting the parallel choices in a fixed binary order. Set $w_T=c_T/B$. Each full path has probability $B^{-1}$, so $\sum_T w_T=u_g$. Conditional on success through a node at depth $v$, the sum in the exponent without $\lambda$ has mean $m_P$. Its coefficients are those of the subtree multiplied by the product of the preceding parallel scaling factors, each at most one. In particular $m_P\le1$. For this sum $Y$, \eqref{treeexcess} and integration give
\[
 \E(e^{\lambda Y}-1)=\lambda\E Y+\lambda^2\int_0^\infty
     e^{\lambda r}\E(Y-r)_+\,dr\le\lambda m_P/(1-\lambda).
\]
Use $\log(1+y)\le y$. Repeated leaves in a terminal node can allocate all weight to one representative.

Set $\omega_T=w_T\min(1,W_g/(L_g^d u_g))$ in this root. We can use $\omega$ in place of $w$ on both sides of \eqref{unitmgf}, by the same mean calculation. Thus
\[
 \sum_{T\in g}\omega_T L_T^d\le W_g,\qquad
 \sum_T\omega_T L_T^d\ge(1-o(1))|U|
\]
on tails by Lemma~\ref{unitunion}. The cube $J_T$ of side $32L_T$ about the center of $TO$ contains the root assignment. Hence the local pruning argument of \eqref{pruning} holds with loss measured in $\omega_T L_T^d$.

For a specified column in one stage, group the maps across rows in each depth-$d_0$ cell. Each row has weight at most $p^{d_0}=b^{-D}\le1/N$ there. For total cell weight $w$ remove entries with $d_{ij}<\xi Nw$, with $0<\xi<1$. This costs at most $2^d\xi|U|$ in weighted volume. Indeed a cell loses at most $\xi Nw$ rows of weight at most $1/N$ each. Multiplying by the largest side to the power $d$ within that cell and summing gives the assertion. On a cell with $w>0$ the remaining ranks give $p^{-A_i}=b^{a_{ij}}\le G(x)/(\xi w)$. Keep $w$ at its pre-deletion value even if further maps are pruned. With $x=x_j$ the remaining weights in each such cell satisfy
\begin{equation*}\tag{5.c}\label{unitrank}
               \sum_T \omega_T p^{-A_i}\le G(x)/\xi .
\end{equation*}

\begin{lemma}[Restriction of the exponential bound]\label{unitrestrict}
In \eqref{unitmgf}, for any sublist of leaves use $\omega_T$ and sum only over this sublist on both sides.
\end{lemma}
\begin{proof}
At a fixed node apply \eqref{treeexcess} with the retained leaves. Its right hand side uses precisely the retained mean. The incoming factors from higher parallel choices and the final reduction of the root weights are constants in $[0,1]$, so the scaling assertion there still applies. The preceding integral calculation gives \eqref{unitmgf} with the restricted sum on each side, including zero mean.

\end{proof}

\subsection{The moment comparison}\label{unitcompare}

We specify the comparison for two types of functions. On one list use the same integer $0\le a<M$ in every stage, put $a_0=qa$ in each stage, and take
\[
              f_T^0=B\ind_{TX_{i,>a}}.
\]
In at most one stage allow one specified column in addition. In this stage put $x=x_j$, $\ell=\ell_j$, and take
\[
 f_T^1=B\ind_{T(Y_j\cap X_{i,>a_{ij}})},\qquad
                        f_T=\max(f_T^0,f_T^1).
\]
On other stages take $f_T=f_T^0$. We may set $f_T^1=0$ on rows with $A_i\le a_0$. Apply \eqref{unitrank} if a column is present. Write $H=\sum\omega_T f_T$ with the retained weights. Define the following auxiliary sums with the original weights before rank or local pruning,
\[
 P_0=\sum_T\omega_T f_T^0,\qquad
 P_1=b^{\ell-x/2}\sum_{\rm column\ stage}\omega_T f_T^1,\qquad
 P_2=\sum_{\rm column\ stage}\omega_T\ind_{TO}.
\]
Absent terms are zero. Their integrals are bounded respectively by
$C_d b^a|U|$, $C_d NG(x)b^{-x/2}|U|$ and $|U|$ by balance. Suppose that on every retained map the three averages on $J_T$ are at most $L\ge b^a$. We may always use larger original sums for this test.

\begin{lemma}[Moments with asymptotically unit loss]\label{unitmoment}
Fix $0<\lambda<1$ and $\gamma>0$. Let $p_*>0$ be a lower bound for the individual retention fractions $p$ of the participating stages. For $3\le n\le\min_T\lceil100B_T^4\rceil$,
\begin{equation*}\tag{5.d}\label{unitestimate}
 \int H^n\le n!\left(\frac{1+\gamma}{\lambda p_*}\right)^n
                  C_{d,\lambda,\gamma}\exp(C_{d,\lambda,\gamma} L)\,|U| .
\end{equation*}
If a column is present it suffices that $x$ and $R_N\xi$ exceed constants depending only on $d,\lambda,\gamma$. No restriction on $n$ relative to $x$ is needed.
\end{lemma}
\begin{proof}
Expand with ordered slots, dividing by $n!$. Choose a root $g$ of least upper scale $r=L_g$ in each tuple, resolving ties in a fixed order. We bound the sum for this root, allowing all tuples containing at least one of its slots and no smaller root. Fix one retained map of $g$ for its cube $J$. All intersections lie inside a cube of side $2r$ about that root. Every participating map has side at least $r/2$. Within any other root $g'$ use one common crossing index $k$, the first private step with mesh times $L_{g'}$ below $r/128$, or $m$ if none. On the ordinary part replace all private requirements through $v=\max(k,a_0)$ by the scalar one, keeping a slot only if its ordinary part meets the central cube of side $2r$. Its weight in the ideal expectation of the remaining normalized test is $\omega_T p^{-v}$. We have
\begin{equation*}\tag{5.e}\label{unitprefix}
 p^{-v}\lesssim_d\av_J f_T^0
\end{equation*}
for every such slot. If $k>a_0$ use the prefix proof of Lemma~\ref{calmiddle}, with preceding cell side at least $r/256$. If $k\le a_0$ the first required mesh is already fine and complete pairs and subsequent balance give the assertion. All the intervals in that proof are now boxes. The factor comparing $L_{g'}$ with the map's side is bounded by two. When a crossing at the final index is absent the final surviving cell suffices. The same reasoning applies to a column followed by the private suffix, with the initial scalar $b^{a_{ij}-\ell}$ and the corresponding crossing in that subsequence.

\smallskip\noindent\emph{Comparison after omitting initial steps.}
First consider any fixed choice of private cutoffs $v_T\ge k$ with only private suffixes to integrate. At a private step $w$ keep just one of the still required multipliers in each occupied depth-$(w-1)$ node of that row, using $\ind_X\le1$ for the other copies. The kept maps satisfy the separation test. Reverse deletion on the global grid order costs at most $C_d r^d$ for the residual integral, since every kept map is strictly past its crossing. For unnormalized pass indicators one pays a factor $p$ per kept decision. At each depth the independent tree would pay $p$ for each distinct required depth-$w$ node. In a stage, the sum of the differences of these node counts is at most the number of its slots. Indeed the active slots start at their individual cutoffs plus one and then persist. At a step their count of occupied preceding nodes dominates the previous step's count of occupied current nodes. Telescope, row by row. Thus the actual product integral with its scalars is bounded by $C_dr^d p_*^{-n}$ times the corresponding ideal product expectation. Explicitly, write $h_w$ and $c_w$ for the occupied current and preceding node counts of the then active slots, with $h_0=0$. We have $c_w\ge h_{w-1}$ and $\sum_w(h_w-c_w)\le h_m$. For the private suffixes, including all their fixed scalars, the comparison factor multiplying the ideal expectation is bounded by
\[
  \left((2r)^d+(r/128)^d\right)
       \prod_{\rm rows}p_{\rm row}^{-\sum_w(h_w-c_w)}
       \le C_d r^d p_*^{-n}.
\]
Each row uses its own indices and retention. The final occupied counts sum to at most $n$. Keep the enclosing indicators $\ind_{TO}$ and the restricting cube of side $2r$ during reverse deletion, even when no other test remains. After extracting all scalar factors the residual bound is $(2r)^d+(r/128)^d$. The first term bounds the bare integral. The second bounds all the errors since every deleted grid has an earlier crossing and the global error fractions sum to at most one. The same comparison permits retained column multipliers if their maps satisfy the column separation. Those multipliers then contribute their own pass probabilities. The comparison uses a single dimensional constant for the residual integral. No independence between different geometric copies is assumed in this comparison.

After a common cutoff on a root, the remaining ideal sum splits into independent subtrees, one below each node of the cutoff partition. By Lemma~\ref{unitrestrict}, for any set of retained leaves with total conditional mean $z=\sum\omega_T p^{-v_T}$, its exponential moment at $\lambda$ is at most $\exp(C_\lambda z)$, provided the cut subtrees are disjoint or obtained by the following operation. One may force a later cutoff on all leaves in some entire descendant nodes, with the later cutoff at or below those nodes in the tree. The forced suffixes use only bits strictly below their new cutoffs. They are independent of the ordinary sum on the other leaves. Use the restriction lemma on the ordinary leaves and separately on the forced subtrees. If the original cutoff already lies deeper, leave it unchanged on those leaves. Here depth increases downwards. To see the independence, each forced suffix uses only nodes strictly below its forced depth. An unforced path in the same row cannot visit any of these nodes because the entire descendant class at the split was removed from the unforced list. Ancestor bits shared before the split are no longer tested by a forced path.

With only ordinary slots, \eqref{unitprefix} gives $z\le C_d L$ summed over all eligible roots. Within $g$ alone the mean is at most $C b^a\sum_{T\in g}\omega_T$, since $k=1$. For nonnegative $Y$ write $e^{\lambda Y}-1$ for the series with at least one slot. Its expectation is at most $C_\lambda z\exp(C_\lambda z)$ under the preceding bound. Using it for the distinguished root and the full series for all others gives the needed factor $\sum_{T\in g}\omega_T$ at a cost $C_{d,\lambda}\exp(C_{d,\lambda}L)$, provided $b^a\lesssim L$. We may and do include $b^a$ in $L$.

\smallskip\noindent\emph{Columns whose crossing is late.}
In the specified stage let $k_Y$ in each root be the first crossing in the $q\ell$ column steps alone, using the full length if absent. First take roots with $k_Y\ge qx/2$. Only rows with $A_i>a_0$ need attention. If $k>A_i$, drop all requirements through private step $k$ on both parts. The mean price $p^{-k}$ for a slot meeting just the column part is bounded by $C_d\av_J f_T^1$ by the column prefix bound. A slot meeting the ordinary part uses \eqref{unitprefix}. There is just one remaining suffix. The extracted column price is $p^{q\ell-A_i}p^{-(q\ell+k-A_i)}=p^{-k}$.

If $k\le A_i$, mark every depth-$A_i$ node having a map whose column part meets the central cube of side $2r$. For all its slots drop requirements through $A_i$, including the column. For all other slots use the ordinary rule. For every marked slot,
\[
                 p^{-A_i}\lesssim_d b^{\ell-x/2}\av_J f_T^1 .
\]
For the witnessing map this is the column prefix estimate since at least $qx/2$ column steps are extracted. The same estimate holds for every map of its node.

To see the transfer without using any future grids, $A_i<m$ and $k\le A_i$ give $L_{g'}\rho_{A_i}<r/128$. For the witness, the fraction of the cube of side $12r$ about the distinguished center lying in the transformed $Y_j$ is at least $c_d b^{-\ell+x/2}$ by the column prefix argument applied to $Y_j$ alone. Its portion there is contained in a union of transformed depth-$A_i$ grid cells inside the cube of side $14r$, each lying in the transformed $Y_j$ up to faces. Use the very same source cells for the other map. Their images still lie in $J$ because $\alpha_{A_i}\ll \rho_{A_i}$. Balance on later private grids inside these cells proves the claim. Hence the total cost in conditional means is at most $C_d L$ by the first two local tests. A distinguished root in this stage has $k_Y=1$ by the first column mesh, so no such extra cost is needed for that root.

\smallskip\noindent\emph{Columns whose crossing is early.}
In the other roots of the specified stage, $k_Y<qx/2$. Group the slots in depth-$d_0$ parameter cells across the rows, considering only rows with $A_i>a_0$. Denote such a group by $P$. If all slots in the group pass the ordinary test, use the ordinary term. Otherwise at least one must pass the column test. This covers the intersection without expanding a sum of two indicators in each slot. In the latter case choose one such occurrence, drop all other column requirements and drop private requirements through $A_i$ on all slots of $P$. This dominates the original intersection. The private crossing is at most $d_0+1$ since a column step has crossed. The chosen occurrence retains the column multipliers after $k_Y$. Distinct groups satisfy the requisite parameter separation. Thus reverse deletion gives a factor at most $\nu=b^{-x/2}$ for every group so used. If $m_P'$ slots occur in that group there are at most $m_P'$ choices. Since $m_P'\le C_\gamma(1+\gamma)^{m_P'}$, all choices together cost at most $(1+\gamma)^n$ times a factor $C_\gamma$ per used group.

For clarity we give the summation over groups. Allow only maps whose enclosing cubes meet the central cube of side $2r$. The conditional mean of all available forced suffixes in $P$ is
\[
       z_P=\sum_{T\in P}\omega_T p^{-A_i}
       \le G(x)/\xi,\qquad
       \sum_P z_P\lesssim_d NG(x)L .
\]
The second estimate uses $\av_J\ind_{TO}\gtrsim_d1$ and the third local test. For the second estimate sum only over the eligible maps just specified. Each meets the central cube and has side at least $r/2$, so its enclosing indicator has average bounded below on $J$. Ordinary slots require the actual ordinary intersection as before. For any specified set of forced groups, the exponential sum of the other slots costs at most $\exp(C_{d,\lambda}L)$ by the ordinary and late-crossing bounds. The forced groups have independent ideal suffixes, disjoint also from unforced paths below the cutoff. They consist of whole descendant classes within each affected row. If the ordinary cutoff $v$ is at most $d_0$, a forced cell lies within one cutoff node and its suffix uses bits disjoint from those of the other continuations after the forced depth. Apply Lemma~\ref{unitrestrict} to the unforced leaves of the old cutoff node. If $v>d_0$, the forced cell is a union of old cutoff nodes and the separation already holds at that cutoff. In either case the bits used by forced suffixes strictly below $A_i$ are disjoint from the bits on all unforced paths. In the series of each such group require at least one slot. Thus after taking out the common factor $(1+\gamma)^n$, summing over all sets of forced groups costs at most
\[
 \prod_P\big(1+C_{\lambda,\gamma}\nu z_P\exp(C_\lambda z_P)\big)
 \le \exp\big(C_{d,\lambda,\gamma} b^{-x/2}
                  e^{C_\lambda x/(R_N\xi)} N G(x)L\big)
 \le \exp(C_{d,\lambda,\gamma} L).
\]
The last inequality uses the assumptions in the lemma and $N\le x^{1/4}$. This estimate uses the number of slots in the individual group before extracting $(1+\gamma)^n$, so the bound applies even for $n$ much larger than $b^x$.

The condition of an occurrence in the distinguished root is retained as follows. If ordinary, use the series without constant term in that root as before, restricting to its unforced leaves. If forced, designate one of the forced groups of that root. For that group use $C_{\lambda,\gamma}\nu z_{P,g} e^{C_\lambda z_P}$, where $z_{P,g}$ includes just the terms of $z_P$ from the distinguished root. Summing over choices costs at most
\[
 C_{\lambda,\gamma}\nu e^{C_\lambda G(x)/\xi}
                   NG(x)\sum_{T\in g}\omega_T
   \ \lesssim_{\lambda,\gamma}\ \sum_{T\in g}\omega_T .
\]
The grouping here is inside a parameter root but across rows. The distinguished root specifies one row. Accordingly, for the designated group require an occurrence in that row by taking the series without constant term for that row and full series for the others. The factor $z_P$ outside the exponential is then just the mean of this row in $P$, as used in the displayed estimate.

In all cases the comparison of the order-$n$ terms uses the nonnegative series at $\lambda$, dividing by $\lambda^n$. Multinomial coefficients are exactly those from dividing the ordered expansion by $n!$. Enlarging the sum to the full ideal series is made only after bounding the actual terms of order $n$. Finally sum $r^d\sum_{T\in g}\omega_T$ over distinguished roots, at cost at most $2^d|U|$. This proves \eqref{unitestimate}.
\end{proof}

\subsection{The upper coefficient and differentiation}

For the large basis include all ordinary cubes and the full homothety orbits of all rows and variants constructed here. For the small basis omit just the full rows. In \eqref{homvar} require the size to be greater than $(1-\eta_N)|R_i|$ where $\eta_N=N^{-1/2}$. In the recovery proof retain fraction $1-\eta_N/2$ of each positive level. Decrease the tail bound in \eqref{homcaps} to $\eta_N c_j|R_i|/(16K)$ and require the ordinary fraction to exceed $1-\eta_N/8$. These conditions are feasible since the normalized column bound $C b^{-x_j}$ is independent of later choices, by \eqref{unitmass}, $N b^{-4D}\le1$ and $b^{a_{ij}-\ell_j}\le N b^{-x_j}$. The gaps permit this. The lost fraction of any positive level is then below $\eta_N/8$, and the zero-level shortfall costs at most $\eta_N|R_i|/8$. All cap and diameter arguments are unchanged. This proves \eqref{homidentity}.

For the upper bound take $h=\log t$ large, $a=\lfloor\log_b(h)/4\rfloor$, and exhaust by finite active lists, using full parents also for variants. Ordinary cubes and stages with $B<\sqrt h$ cost $O_d(t\sqrt h\,|E|)$. All remaining stages tend to infinity with $h$, hence $p_*\to1$ and the normalized input mass in each active full parent is at least $(1-o(1))/t$. Columns with $x>\log_b t+2\log_b h$ together cost $o(1/t)$ by \eqref{unitmass} and the spacing. As in Section~\ref{caldivision}, at most one remaining column has $NG(x)>b^a$. All other surviving contributions are contained in the private part through the common cutoff, meaning $X_{i,>a}$. Drop $S$ and $Z$ in the specified column. Thus each remaining map satisfies
\[
                         \int_E f_T\ge (1-o(1))L_T^d/t .
\]
Take $\xi=R_N^{-1/2}$ in the specified stage, if any. Its $N$ tends to infinity since $NG(x)>b^a$. Use $L=\sqrt h$ for the three local tests, at loss $o(|U|)$ by the stated integral bounds. Together with the boundary and rank deletions this gives
\[
               (1-o(1))|U|/t\le\int_E H .
\]
Apply Lemma~\ref{unitmoment} with $n=\lceil h\rceil+3$ and fixed $\lambda,\gamma$. By H\"older and $(n!)^{1/n}\sim n/e$,
\[
 \frac{|U|}{|E|}\le
 \left[(1+o(1))\,t\,\frac{1+\gamma}{\lambda p_*}\frac{n}{e}\right]^{n/(n-1)} .
\]
The extra power of $t$ tends to $e$. Letting $\lambda\uparrow1$ and $\gamma\downarrow0$ proves the unrestricted upper coefficient one.

For the smaller basis repeat the modular proof of Section~\ref{homsec}. We detail how to get its two simultaneous bounds, since the sharp indicator selection alone would not give differentiation. Use lists from a sufficiently remote tail; the finitely many earlier rows and their variants are controlled by enclosing cubes. In the private case perform the single test on $H_*$ of Lemma~\ref{homweights} with the present weights and disjoint root assignments. It gives the required local test for every $a=a(l)$ with $L=C b^{2a}$ at loss at most $|U|/8$. In \eqref{unitestimate} take fixed $\lambda=1/2$, $\gamma=1$, $n=l+2$ and only the maps with $B\ge l$. Their weights and node trees may be inherited from the full list by Lemma~\ref{unitrestrict}. The original local tests still dominate the restricted sums. Since $L=O(l)$, taking roots gives $C l |U|^{1/n}$. In a list with a fixed column use $a=0$, a fixed sufficiently small $\xi$ and all three local tests at a sufficiently large constant $L$. The loss including the boundary deletion is less than half the weight in both cases, on taking the tail sufficiently far out. Here $R_N\xi$ tends to infinity. The majorant $f_T$ dominates the column alone. Again \eqref{unitestimate} gives $Cl|U|^{1/n}$ simultaneously for the contributing orders. Thus Lemma~\ref{homlevels} and the disjoint windows of Section~\ref{calbad} give \eqref{homweak}. This also gives density for both bases by the indicator identity.

For divergence the stage input is
\[
       \sum_{j=1}^N (N x_j |E_j|)^{-1}\ind_{E_j^+}.
\]
Here $E_j^+$ enlarges by the mesh after all columns in maximum norm and $|E_j^+|\le3^d|E_j|$. The heights are comparable to $b^{3D+x_j}/R_N$ and have logarithms $O(x_j)$, so the stage cost is bounded. The union of the parts surviving the first $d_0$ private steps has measure bounded below. For the pair intersections required by the second moment argument of \eqref{rowmass}, impose balance also for every two rows simultaneously on each parent, at relative errors summable within the stage as before. Every point in these parts can be reached by a translation of the corresponding full row smaller than the final column mesh in maximum norm. Formula \eqref{unitmass} gives the lower average $\gtrsim(\log N)/R_N$. The translations, tiling and exceptional open sets of Section~\ref{homsec} now apply in all $d$ coordinates, using $[-1,1]^d$ for the averaging of shifts and $m_q^d$ tiles at side $1/m_q$. Specifically, at tiling level $q$ (independent of the subdivision count) take amplitude $C q R_{N(q)}/\log N(q)\le 1$ and require
$\sum_q q(q+1)R_{N(q)}/\log N(q)<\infty$ as in Section~\ref{calbad}. This factor $R_{N(q)}$ compensates for the reduced stage gain. Each of the $m_q^d$ tiles scales the integral by $m_q^{-d}$. This gives the claimed witness.

\subsection{The lower bound at one diameter}

In fact we can place the binary experiment in Proposition~\ref{treeoptimal} at any prescribed diameter. Fix its depth $k$ before sending $N$ to infinity. Let $l_q=\lfloor q\log_b2\rfloor$, so that $p^{l_q}\to1/2$. Use the last $k l_q$ steps, which are available for large $N$.

For clarity impose the following further mesh requirements at construction time. For each stage and each depth $1\le k\le N$ with $kl_q<m$, designate a binary list of translations along the first axis. At the start of each group add either zero or a positive offset to the parent translation. Choose the offset after the preceding grid and before the first new grid. Take it smaller than $B^{-4}2^{-3N}$ times the preceding mesh and less than one tenth of the preceding offset if present. Require the next mesh sufficiently small for the product tests on distinct partial translations, which are separated by at least half the latest offset. All these requirements are finite, and separations can be decreased in advance of each fresh grid. Use product orders also up to $2^N$, and total absolute deletion errors $o(B^{-1})$ for these products, by decreasing the raw tolerances, for instance assigning $2^{-v}B^{-4}$ at global grid $v$ after accounting for all earlier pieces and product heights.

Through the common prefix replace all translations by zero. In each subsequent group use the partial translation through its first step for all leaves below that child. The union of the resulting errors is $o(B^{-1})$ for each fixed $k$. Indeed a shift of size $z$ changes membership on volume at most $C_d z/\rho$ for a grid of mesh $\rho$, and the sum of inverse meshes through any one group is at most twice the last inverse mesh. This estimate includes the moved unit cube faces. In the resulting nested experiment the measure of the intersection for any nonempty subset of leaves is
\[
 (1+o(1))\,p^{m-kl_q}(p^{l_q})^{s},
\]
where $s$ is the number of occupied child edges of that subset. Keep a single factor per common decision. Integrate the last decisions first, using the separated tests on distinct partial translations. The earlier factors on a path now have earlier partial translations. To allow these, require the raw box discrepancy on every box cut out by arbitrary earlier grid images, with the error divided by the finite bound on their number of pieces and product heights, exactly as in \eqref{newdisc}. Any translated unit cube indicators left at this point remove at most $O_d(2^k\max|\text{offset}|)=o(B^{-1})$ near the faces. The remaining common prefix has the stated mass by balance. Since $k$ is fixed the error is relative $o(1)$. Replacing ordinary parts by the full rows costs $o(B^{-1})$ by \eqref{unitmass} and the small relative column masses.

Consequently all nonempty incidence atoms divided by $p^{m-kl_q}$ converge to their probabilities in the binary experiment. For a fixed $t>1$ and $0<a<a_t$ choose the count event of Proposition~\ref{treeoptimal} at sufficiently large depth $k$. Each conditional probability is strictly greater than $1/t$, so the actual translates are all active for sufficiently large $N$. They have one common diameter. By a joint dilation of the input and copies it can be prescribed arbitrarily. Pass first to the stage limit, then to the depth limit and finally to $a\uparrow a_t$. This proves $\Phi_{\{r\}}(t)\ge e^{a_t}$ for every $r>0$. By inclusion and the upper estimate we obtain the stated uniform equivalent. The triple follows as before. Theorem~\ref{gammalower} proves optimality, completing the proof of Theorem~\ref{unitmain}.\hfill$\square$

\subsection{All larger coefficients by taking large subsets}

\begin{corollary}[The exact range]\label{fullrange}
For every $d,K\ge1$ the range of finite positive coefficients in $\Phi(t)\sim c t\log t$ for the invariant pairs of opposite signs with the tests \eqref{homidentity} is exactly $[1,\infty)$. Every value is attained uniformly over nonempty diameter restrictions.
\end{corollary}
\begin{proof}
Only the construction for $c>1$ remains. For each basis in the unit pair take, for every member $R$, all finite unions of open boxes $V\subseteq R$ with $\diam V=\diam R$ and $|V|>|R|/c$. This includes $R$ itself. The new families are nested and invariant. Their indicator maximal operators are obtained from the respective old ones by the pointwise operation
\[
                        u\longmapsto\min(1,cu)
\]
at every common diameter restriction. The upper bound follows by inclusion. For the reverse bound at one member take a measurable part of relative size slightly above $1/c$, filling first from the indicator set. Approximate in measure by finite open box unions inside the member and restore the observer and two diameter endpoints as in Lemma~\ref{homrecover}. Then let the size decrease to $1/c$. In particular the new halo at $t>1$ is the old halo at $ct$.

We check the stronger finite-level claim separately. For every full row $R$ and observer, the recovery proof of this section gives, for the prescribed nonnegative $h$, smaller-basis members $V$ through that observer with the same diameter and
\[
       \frac{|V\cap\{h=v\}|}{|V|}
       \ge \frac{|R\cap\{h=v\}|}{|R|}-\delta
                       \quad\text{for every positive value }v
\]
for any $\delta>0$. In fact the intermediate measurable set holds the same fraction of every positive level and at most that fraction of the whole mass. For a fixed relative size $\theta\in(1/c,1]$ the largest average obtainable by a measurable subset of this size is continuous and nondecreasing in the individual positive level fractions on their simplex. Indeed for $0=v_0<v_1<\cdots<v_k$ it equals
\[
      \theta^{-1}\sum_{i=1}^k (v_i-v_{i-1})
                 \min\left(\theta,\sum_{j=i}^k z_j\right)
\]
where $z_j$ are those fractions. Fill the highest levels first. Approximation and restoration in $V$ preserve every strict lower bound on this average at the allowed sizes. Letting $\delta\downarrow0$ proves the equality of the new maximal functions on all the stated tests.

On arbitrary inputs the new smaller maximal operator is bounded by $c$ times the old one, so doubling preserves the modular estimate. The old divergence witness is still admissible and all old rows remain. Density follows from the indicator bound. For an intermediate basis, the added subsets of each fixed row and all their homotheties together are controlled by one fixed multiple of the cube maximal operator. There are countably many rows. The same countable-union argument on the witness supplies a strict intermediate positive basis. This proves the corollary.
\end{proof}

The coefficient in Corollary~\ref{fullrange} is relative to natural logarithms. It concerns the invariant order $t\log t$. The constant $2^d$ of \cite{papertwo} pertains to the smaller order $t\log t/\log\log t$ under translations alone. A leading coefficient gives no equality of unrestricted and single-diameter halos at finite heights. We return to this distinction in Proposition~\ref{invsep}.

\section{One invariant halo at every height and diameter}\label{invexact}

\begin{theorem}[Exact invariant coincidence]\label{invsame}
For each $d,K\ge1$ there is a finite $c_1(d,K)$ such that for every $c\ge c_1(d,K)$ the nested bases in Theorem~\ref{homopposite}, with $A(t)=t(1+\log^+t)$, can be chosen to satisfy
\begin{equation*}\tag{6.a}\label{invidentity}
 \Phi_{\B_{\rm g},I}(t)=\Phi_{\B_{\rm b},I}(t)
       =\Phi_{\B_{\rm b}}(t)=ct(4+\log t)
 \quad(t>1,\quad\varnothing\ne I\subset(0,\infty)).
\end{equation*}
The intermediate basis can be included in this equality. Both growth comparison and modular constants in this assertion may depend on $c$. The operators agree as in \eqref{homidentity}. The two extreme bases have opposite differentiation behavior in the common native class.
\end{theorem}

We give the proof in several steps. Even a small fixed loss on the entire output would spoil \eqref{invidentity}. We use groups of independent private masks with one much finer common set. When two comparable active copies share nearly all their common input, their affine parameters will agree to a precision at which each private mask is essentially unchanged. Large groups then have small average private multiplicity. For smaller groups the volume left uncovered pays for the exceptional multiplicities.

\subsection{Construction and lower estimate}

For $s\ge1$ put
\[
 x_s=4+\log s,\qquad L_s=cx_s,\qquad q_s=L_s^{-1},\qquad p_s=q_s/s .
\]
Here $L_s$ with a numerical height subscript denotes a profile value. Write $u$ for the side of a copy of $O=(0,1)^d$. Use maximum-norm distances between centers. Put
\[
 a=8^{-d}/100,\qquad \beta=a/4,\qquad
 \delta=100^{-d}\beta/100,\qquad \tau=\delta/100 .
\]
Take $0<A_0<10^{-3}$ so small that $(1+8A_0)^d\le1+\tau$. Fix a sufficiently large dimensional $J_0$ as specified below, and then take $c$ sufficiently large. Constants in the proof of the exact upper estimate may depend on $d,K,A_0,J_0,\delta$ but are independent of $c$ and the height. All families include every translation and positive dilation.

Start with the first family of Section~\ref{calbad} and ordinary cubes, keeping the original line masks times $(0,1)^{d-1}$ and the respective membership rules for both bases. Require the stronger spacing
\begin{equation*}\tag{6.b}\label{exactspacing}
                 \log x_{\rm next}>(Nx)^8
\end{equation*}
between successive column parameters, including between stages. This is an allowed increase of the lower bounds there.

For every rational $s>1$ and a sequence $\epsilon\downarrow0$ with $0<\epsilon<\tau^2$ take separate occurrences in a countable list, common to both bases. For one occurrence write $Z$ for the concentric open cube of volume $J_0q_s$ in $O$. Its side is less than $A_0/100$ by increasing $c$. Take a finite number $m$ of private labels. On label $j$ use a separate mask $X_j$ of the type in Section~\ref{centralcommon}, without final contraction, with $M$ steps and
\[
 b=3/2,\qquad B=b^M,\qquad 4q_s\le B^{-1}<6q_s .
\]
Use separate successive dyadic grids and parameter blocks for each label. The small radius $A_0$ here has no connection with the initial weight used in the stopped integral. On $O$ and on its exterior half by volume (remove the concentric cube of volume $1/2$), require the relative volume of every incidence atom of the labels to be between one half and twice its value for independent events of probability $1/B$. On $O\setminus\overline Z$ impose absolute errors below $q_s/4$ on single label masses relative to the ideal value $(1-J_0 q_s)/B$. Thus $|X_j\setminus\overline Z|>3q_s$. These are finitely many tests. Impose pass and failure balance on boxes of earlier decisions with sufficiently small absolute errors, using the one-map box test. The ideal atom masses are positive. Choose $m$ before the grids, large enough that $2(1-1/B)^m<\epsilon$. The one-map box discrepancies used to impose the incidence conditions are separate from the product tests. They impose no restriction on $m$ relative to the product order.

After the private grids choose a precision $\theta>0$. For copies differing by at most $\theta$ in center and side in units of the reference side, their cubes fit inside the concentric $(1+4\theta)$ enlargement. For each label the union of all such perturbations differs from the reference mask by arbitrarily little volume, by the finite grid faces. Make the total error over all labels, including the enlargement of the enclosing cube, at most $\epsilon p_s e^{-2x_s}$ in units of the reference volume. Require also that changing the side by this relative amount changes volume by less than $\epsilon/10$ in relative terms.

Finally choose a common grid set $C\subset \tfrac12 Z$ with $|C|=(1\pm\epsilon)p_s$, using interiors of dyadic cells contained there, retained independently with probability $2^d/(J_0s)$ in $\tfrac12 Z$. Here and below scalar multiples of cubes are concentric. Require $\theta$ to be less than one hundredth the side of $Z$. Use every open finite box union $R$ contained in $Z\cup X_j$ for some label $j$ and satisfying
\begin{equation*}\tag{6.c}\label{exactmember}
 |R|>(1+10\epsilon)q_s,\qquad
 |(R\cap Z)\setminus C|<\epsilon q_s e^{-x_s/a}.
\end{equation*}
Require $X_j$ to have surviving grid cells at two opposite corners of $O$. Prescribe wins on the two corner pairs of each successive grid. Their discrepancy tends to zero with the mesh. Pairs are distinct on sufficiently fine grids.

For every point of $Z$ and every point of $X_j\setminus\overline Z$, take $R$ containing that point, $C$ and small parts at the two corners, with volume $(1+12\epsilon)q_s$ and diameter $\sqrt d$. First reserve the three arbitrarily small neighborhoods, and then fill from $X_j\setminus\overline Z$ by a moving coordinate cut. Test on $C$ and let $\epsilon\downarrow0$ at fixed $s<t$. The fraction of the input in each test is at least $(1-\epsilon)/((1+12\epsilon)s)>1/t$ eventually. The union misses at most $\epsilon$ of $O$, up to the null boundary of $Z$, so its ratio to the input volume is at least $(1-\epsilon)/((1+\epsilon)p_s)$. A joint dilation gives any prescribed diameter. Taking $s\uparrow t$ proves the lower bound $1/p_t$.

\subsection{The grid requirements}\label{invgrid}

For two copies with sides $u,u'\in[r/8,r]$, $r=\max(u,u')$, use different occurrences, or the same occurrence with center or side difference greater than $\theta r$. Require
\begin{equation*}\tag{6.d}\label{exactpair}
 |TC\cap T'C'|\le C_d r^d\,\frac{\max(q_s,q_{s'})}{J_0 ss'} .
\end{equation*}
For different occurrences use the later grid on the earlier translated boxes, with the earlier set's volume bound. For one occurrence normalize $r=1$. Off the set where the two preimages fall in the same cell the two pass probabilities multiply. The exceptional volume tends to zero by the separation argument of Lemma~\ref{localshell}, since $\theta$ is already fixed. The common support has volume at most $J_0 q_s$. The sensitivity and rounding estimates there impose this bound uniformly. Tests for different occurrences involve only the finitely many earlier occurrences.

Order all grids globally, interleaving whole stages of the starting pair and whole auxiliary occurrences. For the private masks and the starting pair use the original product tests with orders at least $\lceil100B^4\rceil$ for the corresponding shape parameter $B$. In addition to the mesh gaps of Section~\ref{calbad}, impose a ratio at most $b^{-100d}$ at every step. Include the common grid as one possible normalized multiplier $2^{-d}J_0s\ind_C$ with replacement $\ind_{\frac12 Z}$, with orders through $\lceil100x_s^3\rceil$. Only one common factor is needed in a product. There is no separation requirement between it and any other grid. The remaining factors in a product come from one of the starting lists, or all are auxiliary private factors.

At global position $v$ with preceding global mesh $\sigma_v$ (initially one), after subdivision by earlier faces and inclusion of all remaining earlier normalized factors, require an absolute deletion error at most
\[
                         2^{-v}(\sigma_v L_*)^d
\]
on any additional box, with $L_*$ the largest active side at this step. This is the proof of Lemma~\ref{localshell} with a smaller fixed tolerance. At a horizontal step normalize by $L_*$, apply the one-dimensional test on the first coordinate and multiply by the bounded transverse volume. At the common step use the mean on $\tfrac12 Z$ and the same box test, taking cells inside $\tfrac12 Z$ and absorbing the vanishing boundary volume. Earlier heights and face counts are bounded before choosing the new grid, even if the positions have different affine maps. The possible orders are finite. Require the mesh immediately before the common step to be below $(J_0q_s)^{1/d}/256$, allowing a factor two for changes of enclosing side. For the starting rows use the separations of Section~\ref{homsec}. Separate auxiliary private positions within each label using the preceding private mesh times the block separation constant divided by $16$, in the maximum norm on the $d+1$ normalized parameters. A difference in a single coordinate suffices. Each label has its own grid steps. Retain the enclosing indicators of all positions until the end of a deletion calculation. Prescribing corner pairs changes a normalized box integral by $O_{v,n}(\rho^d)$ at mesh $\rho$ and has the same vanishing effect on stopped integrals. We may decrease any tolerance before choosing the new mesh. This verifies feasibility by the finite-grid argument of Lemma~\ref{localshell}.

The auxiliary private estimate covers the entire output of a member of \eqref{exactmember} triggered by its private mask. Indeed the extra output in $Z$ has volume $O(J_0/B)$ and its side exceeds the first mesh, which can be taken arbitrarily small. When $v<1/2$ there are $O(Bv)$ greedy atoms, and each neighboring central cube lies in a fixed enlargement of the central cube of its atom. For $v\ge1/2$ the full block suffices. The neighbor argument of Lemma~\ref{localshell} thus adds at most $C_d J_0 v$ in a block of mass $v$. This gives the full block bound and \eqref{ball} with a fixed constant. Different private labels have separate grid indices. The smaller basis still satisfies the modular estimate with $A(t)=t(1+\log^+t)$. For the private part use Lemmas~\ref{homweights}--\ref{homlevels} with cutoff zero, discarding $l>B$ by cubes. For the central part use $h=16|f|/\lambda$. That part has volume at most $2p_s$ in unit coordinates, so $h\le s/4$ contributes at most $q_s/2$ there. On $h>s/4$ use $L_s h\lesssim_c A(h)$ and the enclosing cube. The private part on $h\le1$ costs at most $2/B<12q_s$ by incidence balance. These bounds leave a fixed margin at an active integral exceeding $16q_s$ in the same coordinates. Indeed if either the high central term or the private term on levels $l>B$ exceeds $q_s$, use the enclosing cube estimate, with $B q_s>1/6$ for the latter test. Otherwise the total outside the remaining private levels is at most $(1/2+12+2)q_s$, so those levels give a fixed positive lower bound after multiplication by $B$. A repeated private map can be used once for all its outputs covered by $Z\cup X_j$.

\subsection{Grouping the active common sets}

Fix $t>1$, an input $E$ of finite positive measure, and a finite active list for the larger basis. Write $x=x_t$, $p=p_t$. Fix one representation of each entry before making any selections. For an auxiliary entry with enclosing cube $Q=TO$ of side $u$ call the entry a candidate if
\[
 |E\cap T C|\ge (1-\tau)q_s u^d/t .
\]
When $x_s<a x$ use $TZ$ instead of $TC$ in this definition only. Every noncandidate then has
\begin{equation*}\tag{6.e}\label{exactlowact}
                |E\cap TX_j|\ge \tau q_s u^d/t ,
\end{equation*}
by \eqref{exactmember}, since $e^{-x_s/a}\le1/t$ when $x_s\ge ax$. In the latter range a candidate necessarily satisfies $s\le (1+\epsilon)t/(1-\tau)$.

Select a largest remaining candidate with cube $P_i$ of side $u_i$ and write $v_i=u_i^d$. First consider its neighbors with centers at distance at most $A_0u_i$ from its center, including itself.
\begin{enumerate}
\item If its parameter satisfies $x_s<(1-\beta)x$, or if among those neighbors of side at least $u_i/8$ there is another occurrence or a center or side difference greater than $\theta u_i$ in its own occurrence, take the entire cube $(1+8A_0)P_i$ as output $V_i$. Remove all candidates with centers at distance at most $4A_0u_i$.
\item Otherwise remove the original neighbors. Use as $V_i$ the union of $\tfrac12P_i$ and the actual members of the removed entries. Those of side less than $u_i/8$ lie in $\tfrac12P_i$. The others form a list $\mathcal L_i$ of one occurrence with parameter $s_i$ and precision $\theta_i$, containing the selected map. We have $V_i\subset(1+4\theta_i)P_i$.
\end{enumerate}
Repeat to exhaustion. In both cases $\tfrac12P_i\subset V_i$ and $|V_i|\le(1+\tau)v_i$. In case 2 reserve a buffer $D_i$ of radius $A_0u_i/4$ about the chosen center. In case 1 reserve the union $D_i$ of buffers of this radius about the chosen center and, if used, the single witnessing neighbor. All the $D_i$ are disjoint. In fact each later witness was itself a remaining candidate when the earlier group was formed. Its center was therefore outside the earlier removal radius, whereas the earlier witness centers were within $A_0u_i$ in case 1 and at the center in case 2. All the common sets in $\mathcal L_i$ lie deep inside $D_i$ by the choices of $Z$ and $\theta$.

In case 1,
\begin{equation*}\tag{6.f}\label{exactcheap}
               |E\cap D_i|\ge(1+10\delta)p v_i .
\end{equation*}
Indeed in the first alternative the chosen mass alone is at least $(1-\tau)p v_i/(1-\beta)$. Otherwise if the witness has $x_{s'}<ax$, its mass alone is at least $(1-\tau)8^{-d}p v_i/a$. In the remaining case the two contributions are at least $(1-\tau)(x/x_s)p v_i$ and $(1-\tau)8^{-d}(x/x_{s'})p v_i$. Both height parameters have $x_s,x_{s'}\le x+3\tau$, and $x_s+x_{s'}\ge(1+a-\beta)x$. In particular $t/(ss')\le e^{4-(a-\beta)x}$. Thus \eqref{exactpair} bounds their common volume by
$C_d e^4 p v_i/(aJ_0)$, which we require to be below $\tau p v_i$. This fixes a sufficient lower bound on $J_0$. The two contributions give \eqref{exactcheap}.

In case 2 put $h_i=|P_i\setminus V_i|/v_i$. Define
\[
 o_i=\frac{|P_i\cap\bigcup_{k<i}P_k|}{v_i},\qquad
 V=\bigcup_i V_i,\qquad
 e_i=\begin{cases}\tau&\text{in case 1},\\
                 \epsilon_i p_{s_i}e^{-2x_{s_i}}&\text{in case 2}.
        \end{cases}
\]
Take $h_i=0$ in case 1. Then
\begin{equation*}\tag{6.g}\label{exactdebit}
 |V|\le\sum_i v_i\{1+e_i-(h_i+o_i)/2\}.
\end{equation*}
One bound uses the sum of the actual volumes and subtracts $h_i$. The other uses the union of the $P_i$ and adds the enlargement errors, subtracting $o_i$. Average these bounds.

Call case 1 and all groups with $h_i+o_i\ge\delta$ inexpensive. For each of these the summand of \eqref{exactdebit} multiplied by $p$ is at most $(1-\delta/8)|E\cap D_i|$. For case 2 this follows from the chosen candidate's mass $(1-\tau)(x/x_{s_i})p v_i\ge(1-2\tau)p v_i$. The remaining groups will be called full groups. Their cubes have multiplicity at most $2^d$. Indeed two cubes containing one point with centers in the same orthant from it would overlap in at least $2^{-d}$ of the smaller volume. Moreover the central quarter of either cube misses the other cube, since otherwise the overlap is at least $4^{-d}$ of the smaller volume. We use only the original cubes for these two assertions.

\subsection{The cost of a full group}

Let $i$ be full, suppress its index and use the coordinates of $P_i$. Let $n$ be the number of different labels in $\mathcal L_i$, and choose one active representative per label. Take $C_i^*$ to be the transformed common set having the largest $E$-mass among the maps of $\mathcal L_i$, put $E_i=E\cap C_i^*$ and $m_i=|E_i|/v_i$. In particular
\begin{equation*}\tag{6.h}\label{exactpaid}
          (1-\tau)q_s/t\le m_i\le(1+2\epsilon)p_s .
\end{equation*}
Use the mean $F_i$ of the $n$ private indicators in the coordinates of the selected map, set to zero on its $\tfrac34 Z$. This gives a one-sided comparison. Each perturbed $Z$ contains the reference $\tfrac34 Z$, which in turn contains every perturbed common set. The $E$-mass outside a representative's $Z$ is consequently bounded by the $E$-mass on its reference private mask outside $\tfrac34 Z$ plus $\epsilon p_s e^{-2x_s}v_i$. Inside its $Z$ the bound is $|E_i|+(1+\epsilon/10)\epsilon q_s e^{-x_s/a}v_i$, using the representative's volume factor. The active lower bound is $(1+10\epsilon)(1-\epsilon/10)q_s v_i/t$.

Activity and \eqref{exactmember} give
\[
 m_i+\frac1{v_i}\int_E F_i\ge (1+7\epsilon)q_s/t.
\]
Here $x_s\ge(1-\beta)x$ guarantees $p_s e^{-2x_s}\le q_s/t$ and $e^{-x_s/a}\le 1/t$. Indeed $(1+10\epsilon)(1-\epsilon/10)-\epsilon-(1+\epsilon/10)\epsilon\ge 1+7\epsilon$ in the chosen range. The support of $F_i$ misses every $E_k$ of a full group, by the central-quarter observation for $k\ne i$.

Fix a small $\rho>0$ with $2^{d+2}\rho<\delta/32$. We claim
\[
             \frac1{v_i}\int(F_i-\rho)_+
                       \le p h_i/32+\epsilon q_s/(4t).
\]
First, $n\ge L_s/30$. Indeed outside the central half cube each label covers at most $12q_s$ up to the total perturbation error, and $h_i<\delta$. The exterior half by volume misses at least $\tfrac14(1-1/B)^n$ of the unit volume before perturbation by the incidence tests. Thus
\[
 h_i+\epsilon p_s e^{-2x_s}\ge \tfrac14 e^{-12n/L_s}.
\]
Also the fraction where $F_i>\rho$ is at most $2\cdot 2^n(6/L_s)^{\rho n}$ by summing over sets of at least $\rho n$ successes. For all sufficiently large $c$ this is at most $p e^{-12n/L_s}/128$, since $n\ge cx_s/30$, $x\le x_s/(1-\beta)$ and $\log(1/p)\le x+\log(cx)$. For example the comparison follows once
\[
 \big\{\rho\log(L_s/6)-\log 2-12/L_s\big\}L_s/30
       \ge\log 256+x+\log(cx).
\]
This holds uniformly since $L_s\ge c(1-\beta)x$ and $x\ge4$. Multiplying the bound on the missing fraction by $p/32$ absorbs the tail, with the stated allowance for perturbations. In using the missing volume we only used the exterior of $\tfrac12 P_i$, which includes the exterior half by volume.

Put $G_i=\min(F_i,\rho)$ and $l_i=(\log(t/s_i))_+$. We obtain
\begin{equation*}\tag{6.i}\label{exactfull}
 p v_i(1+e_i-(h_i+o_i)/2)
 \le (1-l_i/(2x))|E_i|+2\int_E G_i .
\end{equation*}
Indeed $m_i+v_i^{-1}\int_E G_i\ge (1+6\epsilon)q_s/t-ph_i/32$. For $s\le t$ multiply by $x_s/x=1-l_i/x$, using $e_i\le\epsilon$. For $s>t$ write $z=\log(s/t)\in(0,3\tau]$. By \eqref{exactpaid} the private term alone is at least
\[
       (1+6\epsilon-(1+2\epsilon)e^{-z})q_s/t-ph_i/32
            \ \ge\ (4\epsilon+z/x)q_s/t-ph_i/32 .
\]
Adding this to the preceding total gives \eqref{exactfull} because $p=(1+z/x)q_s/t$.

Let $E_0$ be $E$ minus the $E_i$ of all full groups. The inexpensive buffers are disjoint from them and each other. Since $\sum G_i\le2^d\rho$ on $E_0$, \eqref{exactdebit} now gives
\begin{equation*}\tag{6.j}\label{exactreserve}
 |E|-p|V|\ \ge\ (\delta/16)|E_0|
                  +\sum_{\rm full}\frac{l_i}{2x}|E_i|.
\end{equation*}
This is why a bound in terms of the actual uncovered volume is useful even though the common sets are very fine.

\subsection{Local tests on the common sets}\label{invlocaltests}

We now have to cover the remaining output. In particular it is necessary to control what the input in $E_i$ can contribute to it. Write $y=\log x$, where $x=4+\log t$. In the construction decrease all successive mesh ratios also below $c^{-4}$ times their preceding upper bounds. This is imposed before any choice of grids.

\begin{lemma}\label{mixednew}
Let $W$ be the measure of the union outside $V$ of the remaining active members. There are nonnegative functions $P,H$ with
\[
 W\le C t\int_E H,\qquad \int P\le C\sqrt y\,W,\qquad
             \|H\|_n\le C n W^{1/n}\quad(n=\lceil x\rceil+3).
\]
For every full group we have
\begin{equation*}\tag{6.k}\label{invone}
       \int_{C_i^*}H\le C y p_{s_i}\int_{D_i}P .
\end{equation*}
If $\av_{32P_i}P\le C_0\sqrt y$ then for every integer $3\le n\le\lceil x\rceil+3$ with $n\ge y/2$ we also have
\begin{equation*}\tag{6.l}\label{invmany}
       \int_{C_i^*}H^n\le (C_{C_0} n)^n p_{s_i}v_i .
\end{equation*}
The same $H$ works for all these bounds.
\end{lemma}
\begin{proof}
Discard entries having no output outside $V$. Assign the remaining output disjointly to blocks as in Section~\ref{calmoment}, using $\Delta=1$. We give the details of the changes to that argument. All the thresholds below can be decreased by fixed factors.

Use one list for auxiliary private masks, with $f_T=B\ind_{TX_j}$ as justified by \eqref{exactlowact}, and one for cubes with $f_T=\ind_{TO}$. For starting rows replace variants by full parents at threshold $1/(2t)$. For $B\le 10 y$ use $f_T=B\ind_{TO}$. On the other rows put $a'=\lfloor(\log_b y)/4\rfloor$. As in Section~\ref{caldivision} discard columns of parameter $z>\log_b t+C_1$ in the integral test, at total cost at most $1/(8t)$ in parent normalization. Among the others at most one column has $NG(z)>b^{a'}$ for all sufficiently large $x$, because \eqref{exactspacing} would give $\log z_{\rm next}>(b^{a'})^8\ge b^{-8}y^2$. All other column parts are contained in $X_{i,>a'}\times(0,1)^{d-1}$, as is the ordinary part. Use one list with the corresponding indicator times $B$ and one for that exceptional column, using the fixed-column majorant of Lemma~\ref{homweights} with $S$ dropped. For bounded $x$ one may instead use the ordinary private mask and a separate list for every column up to $\log_b t+C_1$, dropping $S$ on each. Their number is bounded independently of $c$. Choose a term of largest contribution to assign each starting entry to just one list. In all cases every entry of a list satisfies $\int_E f_T\gtrsim u_T^d/t$, writing $u_T$ for the enclosing side.

Use the weights $\omega_T=W_{\rm block}\mu(T)/u_T^d$ on each noncube block as in Lemma~\ref{calmiddle}. The actual assignment is to the original members outside $V$, even if more convenient full parents are used in the estimates. Its volume is bounded by the corresponding full block volume. On a cube take the assigned fraction. The weight sum with volume factors is $W$. Form $P$ by adding all the following sums with the original weights. Include $\sum\omega_T\ind_{TO}$ on every list. Include $\sum\omega_T f_T$ on auxiliary and starting private lists and, for a column of length $\ell$, include $b^{\ell-z/2}\sum\omega_T f_T$. For starting rows with $B\le10 y$ include just the enclosing indicators. Balance gives $\int P\lesssim\sqrt y\,W$ as in \eqref{calP}, since $b^{a'}\le y^{1/4}$.

Use a separate rank parameter $\kappa\in(0,1)$ independent of $c$. In a parameter square of total weight $w$, the row bound $C_d/N$ and the deletion of ranks $d_{ij}<\kappa Nw$ cost at most $C_d\kappa w$ before volume weighting. The sum of $\omega_T b^{a_{ij}}$ left in the square is at most $G(z)/\kappa$. The side lengths vary by a factor at most two in a square, so the volume loss is at most $2^d C_d\kappa W$. This is the rank selection in Lemma~\ref{calmiddle}. Now prune by the local average of $P$ at $C\sqrt y$ with a sufficiently large constant. This costs at most $W/4$ in total on choosing the deletion fractions sufficiently small. Also require
\[
                       \sum_{\rm kept}\omega_T\ind_{TO}\le C .
\]
For this last step process blocks in decreasing dyadic size. The total unscaled weight in one block is bounded because its assigned set lies in a fixed enlargement of the block cube. Reject a block if the sum of the original weights of earlier blocks whose enclosing block cubes meet its own exceeds a large constant. Here a block cube contains all the images of $O$ in that block and has side comparable to its scale. For a rejection, every point assigned to the block lies in a fixed enlargement of each such earlier cube. Integrating the enlarged indicator sum bounds the rejected volume by $W/4$ at a sufficiently large threshold. The last retained block at any point proves the required bound. Cube entries may each be treated as one block. Thus $H=\sum_{\rm kept}\omega_T f_T$ satisfies the asserted lower integral estimate.

For a moment of order $n\ge y/2$ the cube list, the small starting rows and all terms with $B<n$ together are bounded pointwise by $C n\sum_{\rm kept}\omega_T\ind_{TO}$. They satisfy both moment bounds directly, using the integral of this last sum globally and $|C_i^*|\le 2p_{s_i}v_i$ locally. For \eqref{invone} instead separate out $B\le10 y$ also on the auxiliary list. For such terms use the bound
\[
 \int_{C_i^*}\ind_{TO}\le C p_{s_i}\int_{D_i}\ind_{TO}.
\]
Indeed an enclosing cube meeting $C_i^*$ has side at least $u_i/8$, since otherwise it lies inside $\tfrac12P_i\subset V$. Its intersection with the buffer has volume at least a fixed multiple of $v_i$. This direct argument uses the factor $y$ allowed in \eqref{invone}.
For the remaining terms work separately on each list and combine by the triangle inequality in $L^n$. The global calculation is that of \eqref{calglobal}, with local threshold $C\sqrt y$ and with no factor $1/\epsilon$. For the local one put $r=u_i$, $w=(J_0q_{s_i})^{1/d}r$. Work on the transformed $\tfrac12 Z$ of the map defining $C_i^*$, inside the buffer. All participating enclosing sides are at least $r/8$. Use the first crossing below $w/128$ in the required subsequence of each slot. Between $w/128$ and $r/128$ there is at most one transformed mesh per slot. In fact $r/w=(cx_{s_i}/J_0)^{1/d}$, $x_{s_i}\le x+3\tau$, $B\ge n\ge y/2$ in the local moment calculation, and the gaps are at least $c^4\exp(B^4)$ as ratios of larger to smaller mesh. The assertion follows for all sufficiently large $y$ and by increasing the fixed gap for bounded $y$. For the first moment use $B>10y$.

Thus the extracted prefix at the smaller scale costs at most $b$ times the scalar at $r/128$. The latter is controlled by the average on $32P_i$ as in Lemma~\ref{calmiddle}. For the first moment use instead the comparison with the average on $D_i$, crossing first at $A_0 r/4096$. This threshold lies above $w/128$ for sufficiently large $c$. The same prefix proof applies in the buffer since the surviving point is in its central half and a subbox of side comparable to $A_0 r$ is available in the enclosing cube whenever needed. In the horizontal case include the transverse volume, which is at least a fixed fraction at this scale. For a column use its own sequence of steps followed by the private suffix with initial scalar $b^{a_{ij}-\ell}$. In particular for one slot, with no omissions for partners, the extracted scalar is bounded by $C\av_{D_i} f_T$.

Keep the normalized common multiplier once. When it precedes a retained private or column factor, all its faces and its height were included in the tolerance of that later step. When it comes later it is deleted first against the earlier factors, leaving just the support box. This includes a private mask from its own occurrence. At its deletion the preceding global mesh times its side is below $w/128$ by construction, since the map defining $C_i^*$ has side at most $2r$. At each other deletion this holds because every participating slot is past its own crossing. At most $n+1$ slots are needed, including the common factor. At a remaining private or column step $B\ge n$, and at the common step $x_{s_i}\ge(1-\beta)x$. Both order bounds suffice. The reverse product error is at most $(w/128)^d$ before restoring extracted scalars. Keep every enclosing indicator and the restricting box throughout the calculation. The bare integral is at most $w^d$. Restoring the common factor $2^d/(J_0s_i)$ gives $O_d(p_{s_i}v_i)$. This proves the one-slot assertion by summation, since a column's coefficient in $P$ is at least one. It also explains why no factor $s_i$ occurs in the local moment bound.

For clarity, ordinary private summation now gives at most $(C(\sqrt y+n))^n$ after division by the local volume factor. A slot without omissions is summed by the local average and a slot with omissions by its last partner and \eqref{rowcharge}. On the column list use the split at $z/2$ of Lemma~\ref{calmiddle}. A prefix of length at least $z/2$ with no private omission costs at most the local average of $b^{\ell-z/2}f_T$ times a fixed constant. A shorter prefix without a close column partner has scalar at most $b^{a_{ij}+z/2-\ell}\le N b^{-z/2}$. A representative costs at most $C b^{-z/3}\sqrt y$ by the enclosing term of $P$. For the exceptional column this is $O(b^{-z/4})$, since $y^{1/4}/b<NG(z)\le z^{5/4}$. The bounded-$x$ case costs a fixed constant. With $R$ representatives, the remaining slot costs from private omissions and the rank bound are at most $C(n+R G(z))$. Thus the normalized root is at most
\[
 C\max_{0\le R\le n} b^{-zR/(4n)}
                  \{\sqrt y+n+R G(z)\}\le C' n
\]
since $G(z)\le z$. Globally a smallest slot supplies the volume factor exactly as in Lemma~\ref{calmiddle}, at cost at most $C n b^{a'}W$ before taking roots, with the representative saving on a column. The order there is $n=\lceil x\rceil+3$. These estimates give all the claims.
\end{proof}

\subsection{Completion of the upper bound}

Take $C_0$ so large that the full groups with $\av_{32P_i}P>C_0\sqrt y$ satisfy $\sum v_i\le W/8$. Indeed their cubes lie inside the cube maximal level set and have multiplicity at most $2^d$. Call these groups bad and put $E_0'=E_0\cup\bigcup_{\rm bad} E_i$. Use the trivial cost $(1+\tau)p v_i$ for each bad group in \eqref{exactdebit}. The surviving private terms of full groups are still supported off all the $E_i$. Hence \eqref{exactreserve} becomes
\[
 p|V|\le |E|-(\delta/16)|E_0'|
          -\sum_{\rm good}(l_i/(2x))|E_i|+p W/4 .
\]
When $W=0$, \eqref{exactreserve} already suffices. Otherwise use Lemma~\ref{mixednew}. On $E_0'$ the global moment gives
\[
                C t\int_{E_0'}H\le W/8+C' t x |E_0'| .
\]
Indeed with $n=\lceil x\rceil+3$ the bound before absorption is $Ctn W^{1/n}|E_0'|^{1-1/n}$, and $(8Ctn)^{1/(n-1)}$ is bounded. On good indices with $l_i\le y/2$ use \eqref{invone} and disjointness of $D_i$. Since $p_{s_i}/p\le (1-\beta)^{-1}\sqrt x$, their total cost in this same estimate is at most
\[
                 C t p\sqrt x\, y^{3/2} W
                   =\frac{C y^{3/2}}{c\sqrt x} W\le W/8
\]
for large enough $c$, uniformly for $x\ge4$. For each remaining good index take $n=\lceil l_i\rceil+3$ in \eqref{invmany}. By \eqref{exactpaid},
\[
       (p_{s_i} v_i/|E_i|)^{1/n}
              \le (e^{l_i}/(1-\tau))^{1/n}\le 4 .
\]
Thus $\int_{E_i}H\lesssim l_i |E_i|$ there. It follows that
\[
 pW\le \frac{C}{c}\left(|E_0'|+\sum_{\rm good}
                                      (l_i/x)|E_i|\right).
\]
Take $c$ large enough that $C/c\le\min(\delta/20,2/5)$. Then the two savings in the estimate of $p|V|$ absorb $(5/4)pW$. This proves $p(|V|+W)\le |E|$. Finite exhaustion proves the upper bound at every $t>1$.

The common family has been added to both bases. The equality on the prescribed tests persists, and the original witness still belongs to the common native class. The modular estimate above and the indicator identity give the two density assertions. As before each individual full row orbit is dominated by a fixed multiple of the cube operator. The intermediate basis construction of Theorem~\ref{homopposite} therefore still applies. This finishes the proof of Theorem~\ref{invsame}.\hfill$\square$

\section{Uniform approximation at every height with the unit coefficient}\label{uniformapproxsec}

We return to the unit coefficient in Theorem~\ref{unitmain}. Here we also control all the bounded heights, without increasing the leading coefficient at infinity.

\begin{theorem}\label{uniformapprox}
For every $d,K\ge1$ there are pairs as in Theorem~\ref{unitmain} indexed by a real parameter $D$ ranging over a half-line. Their common halos satisfy
\[
 \Phi_{D,I}(t)=(1+o(1))t(D+\log t)
 \quad (D+\log t\longrightarrow\infty)
\]
uniformly for $t>1$ and all nonempty $I\subset(0,\infty)$. In particular each fixed pair has unit leading coefficient, and
\[
 \lim_{D\to\infty}\ 
 \sup_{t>1,\,\varnothing\ne I\subset(0,\infty)}
 \frac{\Phi_{D,(0,\infty)}(t)}{\Phi_{D,I}(t)}=1 .
\]
\end{theorem}

\begin{proof}
We combine the central allocation of Section~\ref{calibrate} with the sharp moments of Section~\ref{unitsec}. In the following proof $D$ denotes the external parameter only. Write $D_N=\lceil\log_b N\rceil$ for the original common depth parameter. Keep the numerical stage sequence, ranks, subdivision counts and target errors of Section~\ref{unitsec} independent of $D$. Interleave the new grids before choosing any meshes, imposing the additional gaps below.

\smallskip\noindent\emph{Common tests.}
For $j\ge0$ put $s_j=e^j$, $P_j=D+j$. In $O=(0,1)^d$ center an open cube $D_j$ of volume $1/(s_jP_j)$. For $j=0$ include the unions of $D_0$ with finitely many open boxes in $O$ of total volume below $e^{-D^3}/D$, requiring diameter $\sqrt d$. The boxes can approach two opposite corners and contain any specified point of $O$. For $j\ge1$ put
\[
       \beta_j=1-1/s_j,\qquad B_j=P_j/\beta_j,
       \qquad R_j=D_j\cup X_j .
\]
Here $X_j$ consists of private steps only, as for the ordinary part of Section~\ref{unitsec}, in a single row, with $m_j$ steps of retention $p_j=B_j^{-1/m_j}$. Take $m_j$ so large that $p_j>1/2$, $1-p_j=o(1)$ and $m_j(1-p_j)^2<B_j^{-5}$. Add all the $R_j$ and include all homotheties of the common tests in both bases.

Interleave these stages with the original stages in a single sequence of grids. Include products mixing original and new rows, with the tests at any one grid separated within each row as in Section~\ref{unitsec}. Use all private product, separation and balance requirements of Section~\ref{unitsec}, taking the successive mesh ratios within each stage at most $\exp(-B^4)$ for that stage's $B$. Require relative volume errors $O(B_j^{-2})$ on $X_j$ in $O$ and $D_j$, possible by the first grid test on boxes and subsequent balance. Take the first mesh $\rho_{j,1}$ below $B_j^{-3}$ times the side of $D_j$. Thus
\[
                       P_j |R_j|=\beta_j(1+O(B_j^{-2}))+s_j^{-1}-(s_j B_j)^{-1}(1+O(B_j^{-2}))=1+O(P_j^{-1}).
\]
For the private comparison of Lemma~\ref{unitunion} use $\alpha_0<B_j^{-5}$ and boundary losses below $B_j^{-2}$. The proof on any additional box $J$ gives, on each root $g$,
\begin{equation*}\tag{7.a}\label{boxapprox}
   \left|J\cap\bigcup_{T\in g} TX_j\right|
       \le u_g|J|+O_d(B_j^{-4})L_g^d .
\end{equation*}
Indeed clip to the enlarged root cube, perform exactly the same depth integrations starting on its intersection with $J$, and give all absolute errors together a budget $B_j^{-5}$. The proportional error is bounded by $m_j(1-p_j)^2$. All box endpoints are already allowed. In this one-row case the private probabilities give $u_g\ge B_j^{-1}$.

The common orbits satisfy the modular estimate \eqref{homweak} with a constant allowed to depend on $D$. At $j=0$ use cube comparison. For $j\ge1$ use the central argument after Lemma~\ref{localshell} with $P_j\lesssim_D 1+\log s_j$. More explicitly, at threshold one test a sufficiently large constant multiple of the input. The central part where this multiple is at most $s_j$ costs at most one in the normalization $P_j$. The higher central part is bounded by the cube average of a constant times the logarithmic modular. For the ordinary part use the simultaneous private estimate at $a=0$ in Section~\ref{unitsec}, with $\lceil100B_j^4\rceil$ available orders. For this purpose assign the entire parent union to roots. Its volume in one root is at most $(1+o(1))L_g^d u_g/\beta_j$ by \eqref{boxapprox} and the hull of the central cubes. The latter has volume at most $(1/(s_jP_j)+O_d(\alpha_0))L_g^d$. Thus the selected weights recover a fixed positive fraction of the parent union, since $\inf_{j\ge1}\beta_j>0$. Levels $l>B_j$ use cube comparison as before. This proves the modular estimate. The common additions preserve the test identities, and the old divergence witness is retained.

\smallskip\noindent\emph{Lower bound.}
For $1<t<e^2$, a subset of the middle cube $D_0$ of volume just above $1/(tD)$ activates tests covering $O$, by taking sufficiently small additional boxes. For $t\ge e^2$ use $j=\lfloor\log t\rfloor-1$ and a concentric open input cube of volume $(1+C/P_j)/(tP_j)$ with fixed sufficiently large $C$. Its side is bounded away from that of $D_j$ in relative terms since $s_j/t\le e^{-1}$. Every translate by a vector of maximum norm less than $4\rho_{j,1}$ contains the input in its central cube. These copies cover $O$ by pairing and subsequent balance. Each argument uses one diameter and may be rescaled. This proves the uniform lower bound.

\smallskip\noindent\emph{Allocation.}
Write $h=\log t$, $A=D+h$, $\epsilon=A^{-1/(16d)}$. All errors tend to zero as $A\to\infty$ uniformly in the parameters unless specified otherwise. Consider a finite active list on an input $E$ of finite positive measure. Use full parents for the original variants. Ordinary cubes and all stages with $B<\sqrt A$ cost $O_d(t\sqrt A\,|E|)$ by cube comparison. If $h>D^3/2$ omit also the tests of index zero at cost $O_d(t D |E|)=o(tA|E|)$. For each remaining common map $T$ at index $j$, including zero when present, put
\[
              q_T=\min(1,tP_j|E\cap TD_j|/L_T^d).
\]
At zero $q_T\ge 1-\exp(-D^3/2)$ by the bound on the boxes. For $q_T\ge\epsilon$ use a concentric cube $S_T$ of volume $q_T L_T^d$. The side of $TD_j$ divided by that of $S_T$ is $o(\epsilon)$, since $P_j\gtrsim\sqrt A$ for $j\ge1$, and $D\gtrsim A^{1/3}$ when zero is present.

Run the disjoint central selection of Section~\ref{caldivision} on all these maps, including zero. In decreasing order of side of $S_T$ retain disjoint $TD_j$ and use
\[
 V=\bigcup_i (1+10\epsilon)S_i,\quad
 |S_i|=tP_{j_i}|E_i|,\quad E_i\subset E\cap D_i^*,\qquad
 \frac{|D_i^*|}{|E_i|}=\frac{t}{s_{j_i}q_i}.
\]
Here $D_i^*$ denotes the actual selected central cube. The sets $E_i$ are disjoint. A rejected central cube meets a retained one of at least as large an associated side, so $(1+4\epsilon)S_T\subset V$ for every candidate. In particular $V$ contains all the outputs of index zero. For retained indices,
\[
                   j_i\le h+\log(1/\epsilon).
\]

Assign the remaining union outside $V$ disjointly to maps, omitting those with no output there. Write $W$ for its volume and suppose $W>0$. Apply the boundary deletion of Section~\ref{unitweight} to this assignment, at cost $o(W)$. Write $W_g$ for the remaining assignment of root $g$. In a common root $g$ let $q$ be the largest $q_T$ among the remaining maps and take $\Delta_g=1-q$ if $q\ge\epsilon$, and $\Delta_g=1$ otherwise. If $q>1-\epsilon$, the entire output of the root is in $V$ by parameter proximity. Otherwise $\Delta_g\ge\epsilon$. For $q\ge\epsilon$, all central cubes of the root lie in $V$ since the root variation $O_d(\alpha_0)L_g$ is negligible compared with the side of the maximizing $S_T$. The enlarged root cube outside this $S_T$ is a union of at most $2d$ boxes of total volume at most $(\Delta_g+O_d(\alpha_0))L_g^d$. By \eqref{boxapprox} its covered volume is at most $(1+o(1))\Delta_g u_g L_g^d$. For $q<\epsilon$ use the full root bound with $1/\beta_j$ from the modular argument. Indeed in units of $L_g^d$ its additional hull costs at most $(s_jP_j)^{-1}+O_d(\alpha_0)$. Relative to $u_g\ge1/B_j$ the main cost is at most $1/(s_j\beta_j)$ and $1+1/(s_j\beta_j)=1/\beta_j$. In both cases,
\[
 W_g\le(1+o(1))\frac{\Delta_g}{\beta_j}u_g L_g^d,\qquad
 \int_E B_j\ind_{TX_j}\ge
       (1-o(1))\frac{\Delta_g}{\beta_j}\frac{L_T^d}{t}.
\]
Indeed $tP_j|E\cap TX_j|/L_T^d\ge1-q-O(P_j^{-1})$. For $q\ge\epsilon$ divide by $\Delta_g\ge\epsilon$, using $P_j^{-1}=o(\epsilon)$. For $q<\epsilon$ the relative loss is $O(\epsilon+P_j^{-1})$. The box errors in the first estimate cost $O_d(B_j^{-3}/\epsilon)$ relatively, since $u_g\ge1/B_j$.

For original roots use $\Delta_g=\beta_j=1$ in these formulas. The first estimate follows from Lemma~\ref{unitunion}. In the second replace $B_j\ind_{TX_j}$ by the majorant $f_T$ of Lemma~\ref{unitmoment}, using $a=\lfloor(\log_b A)/4\rfloor$ in the original stages, and deleting columns with $x>\log_b t+2\log_b A$. As before at most one column requiring separate treatment survives and its $R_N$ tends to infinity when present. Use $a=0$ on the common stages.

Use the weights of Section~\ref{unitweight}, scaling the ideal weights of each root by
\[
              \min\left(1,\frac{\beta_j W_g}{\Delta_g u_g L_g^d}\right).
\]
Then $\sum_T\omega_T L_T^d\le W/\epsilon$ and the sum weighted also by $\Delta_g/\beta_j$ is at least $(1-o(1))W$. Apply the rank deletion in the original exceptional stage as in the unit proof. The rank loss is $o(W)$ since that stage has no factor $1/\epsilon$. Use the three original local tests of Lemma~\ref{unitmoment} at threshold $\sqrt A$. Their integrals are $O_d(A^{1/4}W/\epsilon)$. The sum of $(\Delta_g/\beta_j)\omega_T L_T^d$ within the root is at most $W_g$. The testing cube of any rejected map contains the entire root assignment. The cube maximal inequality thus bounds the lost weighted volume by $o(W)$. The selected sum $H=\sum\omega_T f_T$ consequently satisfies
\[
                 (1-o(1))W/t\le\int_E H .
\]
Call a selected central index $i$ good when the same three averages on $32 S_i$ do not exceed $\sqrt A$. The union of the enlarged $S_i$ at bad indices has volume $o(W)$ by the same integral bounds.

\smallskip\noindent\emph{Sharp global and local moments.}
Fix $0<\lambda<1$ and $\gamma>0$, and write $c_*=(1+\gamma)/(\lambda p_*)$ with $p_*=1-o(1)$ a lower retention bound. For $3\le n\le\lceil h+A^{3/4}\rceil+3$ we claim
\[
 \int H^n\le n!c_*^n C\exp(C\sqrt A)\,W/\epsilon,\qquad
 \av_{D_i^*} H^n\le n!c_*^n C\exp(C\sqrt A)
                  \quad(i\ \text{good}),
\]
where $C$ depends on $d,\lambda,\gamma$. All orders are available since $B\ge\sqrt A$. The original stages with this property escape every fixed initial segment as $A\to\infty$, independently of $D$. The same is true for a stage admitting an exceptional column because $NG(x)>b^{\lfloor(\log_b A)/4\rfloor}$. In the added stages $1-p_j\le B_j^{-5/2}$. Hence the individual retention deficits tend to zero uniformly in this two-parameter limit. The global proof of Lemma~\ref{unitmoment} uses $a$ separately within each root and only the bound $b^a\le\sqrt A$ for its initial price. All common stages have $a=0$ and no columns. The sum over distinguished roots uses $\sum\omega_T L_T^d\le W/\epsilon$.

For the local estimate put $r=\operatorname{side}(S_i)$ and $u=\operatorname{side}(D_i^*)$. Every map contributing on $D_i^*$ has $L_T\ge r/4$, since otherwise its output is contained in $V$. Use $D_i^*$ as the restricting box for the product integrals, $32 S_i$ for all local prefix averages, and no distinguished root. Determine the crossings using one upper scale endpoint $L_g$ per root at $u/128$ to give deletion error on volume scale $u^d$. The estimate on initial prices is needed at scale $r$. Indeed
\[
            \log(r/u)\le \tfrac1d\log(s_{j_i}P_{j_i})=O_d(A).
\]
At most one transformed grid of each root can lie in $[u/128,r/128]$ by the mesh gaps. Thus in any required grid subsequence the extracted prefix differs from that at $r/128$ by at most one step, costing at most two in conditional mean. At $r/128$ apply the box prefix proof of Lemma~\ref{calmiddle} on $32 S_i$. This applies both to the ordinary list and to the column followed by the private suffix. In the late column case with $k\le A_i$ in the notation of Lemma~\ref{unitmoment}, apply the same comparison to $Y_j$ alone, obtaining the requisite fraction $\gtrsim_d b^{-\ell+x/2}$ in $12 S_i$. The transfer to a marked depth node is valid because its private mesh is below $u/128$ in the image. In the early column case a contributing enclosing cube has average at least a dimensional constant on $32 S_i$. Thus the same bounds for conditional means and the same forced-group estimate apply with $L=\sqrt A$. The extra bounded factors enter only those means. The telescoping comparison of products is unchanged, and reverse deletion leaves an integral $O_d(u^d)$. With no distinguished root one simply takes the full exponential series on all unforced roots. This proves the local estimate.

\smallskip\noindent\emph{Conclusion.}
Take $n=\lceil h+A^{3/4}\rceil+3$ globally. H\"older and Stirling first give $W\lesssim_{d,\lambda,\gamma} t A|E|$, since $(t/\epsilon)^{1/(n-1)}$ is bounded. Put $E_0'=E\setminus\bigcup_{i\ {\rm good}}E_i$. In the global H\"older estimate replace $|E_0'|$ by $m=\max(|E_0'|,|E|/A)$. Then $(W/(\epsilon m))^{1/n}\le\exp((h+O_{d,\lambda,\gamma}(\log A))/n)\le e(1+o(1))$. For a good $i$ use $n_i=\lceil(h-j_i)_++A^{3/4}\rceil+3$ locally. Again $(|D_i^*|/|E_i|)^{1/n_i}\le e(1+o(1))$. Since $n_i\ge A^{3/4}$, all exponential error factors have roots tending uniformly to one. Hence
\[
 W\le (1+o(1))c_*t\left(h|E_0'|+
          \sum_{i\ {\rm good}}(h-j_i)_+|E_i|\right)
                  +o(tA|E|).
\]
The good enlarged central cubes add at most $(1+10\epsilon)^d t\sum_{i\ {\rm good}}(D+j_i)|E_i|$. As $j_i\le h+\log(1/\epsilon)$ and $c_*\ge1$, the total is bounded by $(c_*+o(1))t A |E|$. If $W=0$ the same bound follows directly from the disjoint allocation. Take finite exhaustion, then let $\lambda\uparrow1$ and $\gamma\downarrow0$. This proves the theorem.
\end{proof}

For any prescribed $c\ge1$, applying the operation of Corollary~\ref{fullrange} gives the same uniform approximation with leading coefficient $c$. The limiting operation in Theorem~\ref{uniformapprox} changes the bases and sends the halo at each fixed height to infinity. Thus this argument does not give a single invariant pair with exact equality across diameter restrictions.

\subsection{A gap on any prescribed compact range}

\begin{proposition}\label{invsep}
Let $1<t_0<t_1<\infty$ and $H>0$. At any prescribed finite coefficient $c\ge1$ the pairs in Corollary~\ref{fullrange} can also be chosen so that
\[
    \Phi_{(0,\infty)}(t)>H\,\Phi_{\{r\}}(t)
            \qquad(t_0\le t\le t_1,\ r>0).
\]
\end{proposition}
\begin{proof}
Adjoin to both bases all homotheties of the one set
\[
          F=(0,1)^d\cup\big(Me_1+(0,\epsilon)^d\big),
\]
where $e_1$ is the first coordinate vector, $0<\epsilon<1$ and $1+\epsilon^d<t_0$. At a fixed diameter all new tests are translates of one fixed dilate $F'$. On any such active translate, each point $x$ satisfies
\[
                \int_E\ind_{F'-F'}(x-y)\,dy>|F'|/t .
\]
The contribution to the halo is at most $t\,|F-F|/|F|\le3\cdot 2^d t$, where the numerator in the ratio denotes the measure of the difference set $F-F$. Indeed the two same-component differences lie in one central box and the two cross differences each fit in a box of side two. This estimate is independent of $M$.

For the unrestricted halo take $E=(0,3)^d$ and use dilations $1<s<2$ with translations $(0,v)$, $v\in[0,1]^{d-1}$. The main cube is inside $E$, so all these maps are active at $t_0$. Their small components cover $(M,2M)\times(0,1)^{d-1}$, with the evident one-dimensional convention. This gives at least $M/3^d$. Choose $M>3$ larger than $3^d H$ times the sum of the old unrestricted halo at $t_1$ and $3\cdot2^d t_1$.

For fixed $M$ the added orbit is bounded by a fixed multiple of the cube maximal operator. Its halo contribution is $O_M(t)$, uniformly in restrictions, so it leaves the coefficient unchanged. The old witness is retained, the smaller basis keeps the modular estimate, and the finite-level identities persist.
\end{proof}

For the original construction in Section~\ref{unitsec}, even the exact independent value $e^{a_t}$ cannot be its whole singleton profile. Fix one stage. Its ordinary portion has relative volume greater than $1-\eta_N/8$. Take an input inside this portion of relative measure just above $1-\eta_N$. Approximate it by open box unions there and restore the observer and two diameter endpoints with arbitrarily small errors. All the finitely many strict caps can be met with no free columns. Thus every observer of the row obtains averages tending to one at the same diameter. Let the input fraction decrease to $1-\eta_N$ after these approximations. Dilation gives $\Phi_{\{r\}}(t)\ge 1/(1-\eta_N)$ at all $t>1$, whereas $e^{a_t}\to1$ as $t\downarrow1$.

Proposition~\ref{invsep} excludes any automatic implication from the leading coefficient and the test identities to equality across restrictions. We next construct a different pair for which all these equalities hold at coefficient one.

\section{Exact coincidence with the optimal leading coefficient}\label{sharpinvsec}

The limit in Theorem~\ref{uniformapprox} changes the value at every fixed height. We instead choose a single increasing function of log height. It has a little more than unit slope at every finite argument, with the excess tending to zero. For a partial contribution of a central set we leave a thin part of the associated cube to the private estimate. A contribution arbitrarily close to the whole threshold requires the different argument of Section~\ref{invexact}.

\begin{theorem}[Exact coincidence at coefficient one]\label{sharpinv}
For every pair of positive integers $d,K$ there is an increasing concave function $F$ on $[4,\infty)$, with $F(x)/x\to1$, and a pair as in Theorem~\ref{homopposite} for $A(t)=t(1+\log^+t)$ such that
\begin{equation*}\tag{8.a}\label{sharpinvformula}
 \Phi_{\B_{\rm g},I}(t)=\Phi_{\B_{\rm b},I}(t)
     =\Phi_{\B_{\rm b}}(t)=tF(4+\log t)
 \quad(t>1,\quad\varnothing\ne I\subset(0,\infty)).
\end{equation*}
In particular the same pair works for all single diameters and all heights. It has the pointwise identities \eqref{homidentity} and opposite differentiation behavior in its common native class. The intermediate basis can be included. Constants in the growth comparison and modular estimate may depend on the chosen profile.
\end{theorem}

The order of the choices of the profile and of the spatial grids matters. We use the row construction and the comparisons of Section~\ref{unitsec}, the grouping of Section~\ref{invexact} and the box estimate \eqref{boxapprox}. No passage to a limiting pair in Theorem~\ref{uniformapprox} is used. The grids are chosen anew for the joint tests below. We derive estimates uniform over a preliminary class before choosing $F$. Write
\[
 x_s=4+\log s,\quad L_s=F(x_s),\quad q_s=L_s^{-1},\quad p_s=q_s/s,
 \qquad x=x_t,\quad y=\log x.
\]
Use $M_0$ for a large fixed constant and $X_0>4$ for an initially unspecified endpoint. The preliminary profiles are given by
\[
 F(z)=M_0z\ (4\le z\le X_0),\qquad
 F(z)=M_0X_0+\int_{X_0}^{z}a(v)\,dv\ (z>X_0),
\]
where $a$ is nonincreasing with $1\le a\le M_0$. In particular they are continuous at the join and locally absolutely continuous. Thus $z\le F(z)\le M_0 z$ and $F(z)/z$ is nonincreasing. In the proof for $x\le X_0$ all bounds used to choose $M_0$ will be independent of $X_0$. In the proof for $x>X_0$ all limits are uniform over this preliminary class with $M_0$ fixed.

\subsection{A common construction for the two ranges}

Use the starting pair in Section~\ref{unitsec}, without the additions of Section~\ref{uniformapproxsec}. Keep its numerical stages fixed independently of the profile. Start sufficiently far out and impose
\[
                 \log z_{\rm next}>(Nz)^{32}
\]
on consecutive column parameters $z$, including across stages. This only increases the lower bounds in that construction. We use its high retention grids for all private tests.

For the common family use the occurrences, labels, corner requirements and incidence tests of Section~\ref{invexact}, with the following changes. Set
\[
 Z\text{ concentric in }O,\quad |Z|=J q_s/x_s^2,\qquad
 B=L_s/(1+L_s^{-1/4}),\qquad 0<\epsilon<\min(\tau^2,L_s^{-3}).
\]
Here $J>16\cdot2^d$ is fixed sufficiently large depending on dimension before $M_0$, and $\tau$ is as in Section~\ref{invexact}. Since $\sup_{s\ge1}x_s^2/s=16$, the retention below is admissible. Use rational $s>1$ with $\epsilon$ tending to zero separately at each $s$. The common grid inside $\tfrac12 Z$ has retention $2^d x_s^2/(Js)<1$. Its set $C$ has volume $(1\pm\epsilon)p_s$. Use \eqref{exactmember}, decreasing the bound on $|(R\cap Z)\setminus C|$ further to
\[
                   \epsilon q_s\exp(-\exp(L_s^8)).
\]
Before choosing grids take the number $m$ of private labels large enough that $2(1-1/B)^m<\epsilon$. The incidence atom comparisons on $O$ and its exterior half by volume remain in force for each subcollection by summing over the other outcomes. Each private label is one separate ordinary row of the kind used in \eqref{boxapprox}, with density $B^{-1}$, with the number of steps chosen to give the errors there. Explicitly, for $m_*$ private steps on one label require $p=B^{-1/m_*}>1/2$, $m_*(1-p)^2<B^{-5}$ and boundary loss at most $B^{-2}$, uniformly over repetitions of the same $s$. Use the private root partition with $\alpha_0<B^{-5}$ and smaller than one hundredth of the side of $Z$. Impose absolute one-label errors at most $q_s L_s^{-1/4}/10$ on $O\setminus\overline Z$. As $L_s\ge4M_0$, this gives $|X_j\setminus\overline Z|>(1+12\epsilon)q_s$ for sufficiently large $M_0$. This lower bound replaces the earlier exterior mass requirement $3q_s$. Prescribed corner pairs and arbitrarily many finite incidence tests are allowed exactly as in Section~\ref{invgrid}. After the private grids impose the perturbation bounds of Section~\ref{invexact} for $4\theta$, taking $\theta<L_s^{-4}$, while using $\theta$ for separation. The common step comes last. The margin for private boundary deletion is fixed before the private grids, separately from $\theta$.

\smallskip\noindent\emph{Lower estimate.}
At a fixed rational $1<s<t$ use $C$ as input. As in Section~\ref{invexact}, reserve neighborhoods of the observer and two opposite corners, and fill to volume $(1+12\epsilon)q_s$ from $X_j\setminus\overline Z$. The neighborhoods can have arbitrarily small total volume, even with the new bound on the part in $Z\setminus C$. There is room since $|C|\le(1+\epsilon)q_s/s$. The corner cells realize diameter $\sqrt d$ in the closure. The input fraction is at least $(1-\epsilon)/((1+12\epsilon)s)>1/t$ eventually. The union has volume at least $1-\epsilon$ by the incidence condition, up to null faces. Rescale the input and the family together to any prescribed diameter. First letting $\epsilon\downarrow0$ and then taking rational $s\uparrow t$ gives the lower bound $tL_t$.

\smallskip\noindent\emph{The modular estimate and the witness.}
In the auxiliary family the output of a private root of probability $u_g\ge B^{-1}$ is contained in the private union and the hull of the copies of $Z$. By \eqref{boxapprox} its volume is at most
\begin{equation*}\tag{8.b}\label{sharpinvhull}
 \big(1+O_d(B^{-2}+J/x_s^2)\big)u_g L_g^d .
\end{equation*}
Here $L_g$ is the upper side of the parameter root, as in Section~\ref{unitvol}. Indeed expand its enclosing cube and the central cube in each direction by $O_d(\alpha_0)L_g$. In root volume units the box error is $O_d(B^{-4})$ and the central hull costs at most $|Z|+O_d(\alpha_0)$. Divide by $u_g$ and use $Bq_s\le1$.

Here is the full input estimate for the added family. Take $h=16|f|/\lambda$, with finite modular. In unit coordinates an active member has integral of $h$ greater than $16q_s$. Its part in $Z$ has measure at most $2p_s$, since $\exp(L_s^8)\ge\log s$. There $h\le s/4$ costs at most $q_s/2$, and above $s/4$ we have $L_s h\lesssim_{M_0} A(h)$. Off $Z$ use the entire private mask. The part with $h\le1$ costs at most $2/B\le4q_s$. With $E_l=\{b^{l-1}<h\le b^l\}$, the levels $l>B$ satisfy $B h\lesssim A(h)$. If either high contribution exceeds $q_s$, the enclosing average of $A(h)$ is bounded below, since $Bq_s\ge1/2$. These outputs are handled by the cube maximal inequality. Every remaining map satisfies, in the original coordinates,
\[
     \sum_{1\le l\le B}\int_{E_l} h B\ind_{TX_j}\gtrsim u_T^d ,
\]
where $u_T$ is the side of $TO$.

Assign a finite union $U$ of these outputs disjointly. After the boundary deletion of Section~\ref{unitweight}, multiply the weights in \eqref{unitmgf} by $\min(1,W_g/(u_g L_g^d))$ for assignment $W_g$ in root $g$. By \eqref{sharpinvhull} the weighted volumes recover a fixed fraction of $|U|$. The private sum $P_0$ of Section~\ref{unitcompare} at cutoff zero has integral $O(|U|)$. Prune just once at a sufficiently large fixed bound on its averages on $J_T$. The rejected roots have their assignments inside the corresponding cube maximal level set, so at least half the recovered fraction remains. At each $l$ restrict this one selection to $B\ge l$, and let $H_l$ be the retained weighted sum of $B\ind_{TX_j}$. Lemmas~\ref{unitrestrict} and \ref{unitmoment}, with no column, cutoff zero, $\lambda$ in the moment comparison set to $1/2$ and $\gamma=1$, give
\[
       \|H_l\|_{l+2}\lesssim l |U|^{1/(l+2)}.
\]
The original local tests dominate the restricted sums. The assigned volume bound replaces $|U|$ in the distinguished-root summation up to a fixed factor. The joint grids below permit these orders. Lemma~\ref{homlevels} with a sufficiently small absorption constant now gives $|U|\lesssim\int A(h)$. Exhaustion, doubling and the original modular bound prove \eqref{homweak} for the enlarged smaller basis.

All additions are common, so \eqref{homidentity} persists. For the full rows use the stage gain $\gtrsim(\log N)/R_N$ of Section~\ref{unitsec}. In the tiling argument of Section~\ref{homsec} choose stages as in Section~\ref{calbad}, with
\[
   \sum_{q\ge1}q(q+1)\frac{R_{N(q)}}{\log N(q)}<\infty,\qquad
   Cq\frac{R_{N(q)}}{\log N(q)}\le1 .
\]
This is possible since $R_N/\log N\to0$. The second expression is the amplitude for level $q$, with $C$ large enough for the indicated gain. Thus the original divergence witness survives.

For use with two witnesses impose, for different occurrences or separated copies of a single occurrence as in \eqref{exactpair},
\begin{equation*}\tag{8.c}\label{sharpinvpair}
 |TC\cap T'C'|
 \le C_d\,\max(u,u')^d\,\frac{\max(x_s,x_{s'})^2\max(q_s,q_{s'})}{Jss'} .
\end{equation*}
Allow side ratios in either direction up to $16\min(x_s,x_{s'})^2$. For different occurrences integrate the later grid against the earlier boxes. For the same occurrence use the separated two-copy test. Its exceptional volume can be made arbitrarily small at the fixed $\theta$ and the indicated finite ratio. Indeed the later retention times the earlier volume gives the stated bound for different occurrences, up to an arbitrarily small discrepancy. For one occurrence the product of the retentions times the volume of a support half-cube is at most $2^d x_s^2q_s\max(u,u')^d/(Js^2)$. The additional errors fit by decreasing the mesh. These tests are uniform in the indicated affine parameters.

Interleave whole original stages and whole auxiliary occurrences in a single order of successively finer nested dyadic meshes. Take each first private and first column mesh below $1/128$. Impose the parent-cell balances of Section~\ref{unitsec} also on the auxiliary private sequences, on every earlier parent and for subsequences. Require relative factors whose products stay in $[1/2,2]$, keeping all more stringent errors already prescribed. This follows by taking summably small relative errors on the finitely many earlier cells at each step. Here we enlarge the product tests of Section~\ref{invgrid}. Allow arbitrary mixtures of the original private and column tests and the auxiliary private tests, with at most one common multiplier. At a private step separate active positions within each row as in Section~\ref{unitweight}, and at a column step use the separation between the participating column groups there. Different rows at a simultaneous step are independent. Subdivide by faces of earlier factors of every type, counting their normalized heights in setting the discrepancy tolerance. After a later step is deleted it leaves only box restrictions. Keep all enclosing indicators. This joint requirement is essential for using one exponential series.

Increase every stage's available product orders also to $\lceil100\exp(B^8)\rceil$, using $B=L_s$ for the common step. Impose mesh gaps of ratio at least $M_0^4\exp(B^8)$ within each private or original stage and the global deletion tolerances of Section~\ref{invgrid}, including one possible common multiplier $Js/(2^d x_s^2)$ times $\ind_C$. Require the mesh immediately before it to be less than $|Z|^{1/d}/1024$. These choices are finite at each step. Earlier faces and normalized heights in a product of the required order are bounded at the time of choosing the mesh. A common factor, if still present, is included with its own earlier faces and height. For example, at global step $v$ let $\sigma_v$ be the preceding mesh (initially one). For the required number of map slots let $K_v,H_v\ge1$ bound the number of boxes after earlier cuts and the height of the product of the earlier normalized factors. Count repeated slots. After normalization by the largest active side use raw discrepancy at most
\[
                    2^{-v}\sigma_v^d/(K_v H_v)
\]
or any smaller required tolerance. Later deleted factors leave only box restrictions, whose intersection is one box. A prescribed corner pair changes the current integral by $O_{v,n}(\rho^d)$ at mesh $\rho$, for each required order $n$. The incidence tests use separate one-map estimates on earlier boxes, so the number of labels need not be bounded by the product order. These requirements leave the original tests and lower estimates valid.

\subsection{The residual estimate}\label{sharpinvres}

We give the analytic estimates before describing the selection in the two ranges. All lists below are finite. Fix one representation for each member, active on an input $E$ with $0<|E|<\infty$. Write $Y=\max(16,y)$ and call stages or labels with $B<Y^{1/4}$ small. Treat these and ordinary cubes directly by enclosing cubes. On all other auxiliary entries define
\[
                 Q_T=t L_s |E\cap TC|/u_T^d,
\]
where $u_T$ is the side of $TO$. The extra mass permitted inside $Z$ is at most $\epsilon q_s/t$ in unit coordinates, since $L_s^8\ge Y^2$. Thus every such active entry satisfies
\begin{equation*}\tag{8.d}\label{sharpinvact}
 \int_E B\ind_{TX_j}\ge
    (1+9\epsilon-Q_T)\frac{B}{L_s}\frac{u_T^d}{t}.
\end{equation*}

Set aside a measurable set $V$. Let $W$ be the measure of the union of the actual active members outside $V$, omitting entries with no remaining output of positive measure. The symbol $T$ indexes a list entry together with its map. In the initial range assume $Q_T<1-\tau$ on the remaining nonsmall auxiliary entries. In the upper range put
\[
            \eta=y^{-1/(1000d)},\qquad b_0=\eta^3.
\]
Assume $Q_T<1-\eta$ there and, if $Q_T\ge\eta$, assume that $V$ contains the concentric cube of volume $(1-\eta^2)Q_T u_T^d$. All small entries are exempt from these assumptions.

We will also use selected common sets $C_i^*$ of nonsmall entries, of enclosing sides $u_i$, with indices $s_i$. For each there is a reference cube $P_i$ of side $r_i$, with $v_i=r_i^d$. Here the index runs over selected sets, so a reference cube can be used twice. We require
\[
 \tfrac12 P_i\subset V,\quad C_i^*\subset\tfrac18 P_i,\quad
 D_i\subset P_i,\quad
 \tfrac1{16} r_i\le u_i\le 4\eta^{-1/d}r_i .
\]
Here $D_i$ is a cube of radius $b_0r_i/4$ with $C_i^*$ in its central half. In the initial range replace $b_0$ by the constant $A_0$ of Section~\ref{invexact}, and the upper bound on $u_i$ by $2r_i$. Require $x_{s_i}\le x+\log(4/\eta)$ in the upper range and $x_{s_i}\le x+3\tau$ in the initial range. The buffers $D_i$ shall have multiplicity at most two. The following estimates are needed only on these selected sets. We use the upper range only for $x$ above a sufficiently large threshold depending on $d,K,M_0$ and the fixed numerical stages. This threshold is independent of the subsequent choice of the continuation.

\begin{lemma}[Global and restricted moments]\label{sharpinvmoment}
For each such list, $E,V$ and height, there are nonnegative sums $H,P$ working simultaneously for all indicated orders and all admissible selected sets. In particular the sums are fixed before choosing any exponential moment parameters. The upper-range errors below are uniform in $X_0$, the preliminary profile and all realizations satisfying the prescribed tests.
In the initial range, with constants independent of $M_0,X_0$,
\[
 W\lesssim t\int_E H,\qquad \int P\lesssim\sqrt Y\,W,\qquad
 \|H\|_n\lesssim n W^{1/n}\quad(n=\lceil x\rceil+3).
\]
On $C_i^*$, \eqref{invone} holds with $Y$ for $y$. For $i$ satisfying $\av_{32P_i}P\le C_0\sqrt Y$, \eqref{invmany} holds with $p_{s_i}u_i^d$ for $p_{s_i}v_i$, for $\max(3,y/2)\le n\le\lceil x\rceil+3$.

In the upper range, as $x\to\infty$ with $M_0$ fixed,
\begin{align*}
 (1-o(1)) W/t&\le\int_E H,\qquad \int P\lesssim Y^{1/8} W/\eta,\\
 \|H\|_n&\le(1+o(1))(n/e) W^{1/n},\\
 \left(\frac{1}{p_{s_i}u_i^d}\int_{C_i^*}H^n\right)^{1/n}
      &\le (1+o(1)) n/e \quad\text{if }\av_{32P_i}P\le\sqrt Y .
\end{align*}
Both moment bounds here are uniform over integers $\max(3,y/2)\le n\le\lceil x\rceil+3$. The uniformity is for the indicated numerical stages and fixed $M_0$, without any bound on the length of an active list. Without the local condition we have
\begin{equation*}\tag{8.e}\label{sharpinvone}
       \int_{C_i^*}H\lesssim Y^{1/4}p_{s_i}(u_i/r_i)^d b_0^{-d}
                                              \int_{D_i}P .
\end{equation*}
\end{lemma}

\begin{proof}
Assign $W$ disjointly, using the actual members. A small entry, or an ordinary cube, takes weight its assigned volume divided by $u_T^d$ and test $f_T=C_d B\ind_{TO}$, with $B=1$ for cubes. Increase the fixed factor so the integral on $E$ is at least $u_T^d/t$, using \eqref{unitmass} and the lower size of variants. For the rest do the boundary deletion in Section~\ref{unitweight}. It costs a small fixed fraction of $W$ in the initial range and $o(W)$ in the upper range, since the original stages with $B\ge Y^{1/4}$ then tend to infinity and the auxiliary losses are at most $B^{-2}$.

In an auxiliary root $g$ use $f_T=B\ind_{TX_j}$. In the upper range let $Q$ be the largest $Q_T$ among its remaining entries. Put $\Delta_g=1$ if $Q<\eta$, and $\Delta_g=1-Q$ otherwise. In the latter case the root cube enlarged for parameter variation, outside the contracted cube of the maximizing entry, is a union of at most $2d$ boxes up to null sets. Their total volume is at most
\[
           (1-Q+\eta^2 Q+O_d(\alpha_0))L_g^d .
\]
The hull of all central boxes lies inside that contracted cube, by $B\ge Y^{1/4}$, $|Z|\le J/L_s$ and $\alpha_0<B^{-5}$. The absolute box error from \eqref{boxapprox} is $O_d(B^{-4})L_g^d$. Since $\Delta_g\ge\eta$ and $u_g\ge1/B$, we obtain
\[
 W_g\le\left[1+O_d\left(\eta+\frac{\alpha_0+B^{-3}}{\eta}\right)\right]
                       \Delta_g u_g L_g^d .
\] If $Q<\eta$ the same conclusion follows from \eqref{sharpinvhull}, as $x_s\ge B/M_0\to\infty$. By \eqref{sharpinvact} the input integral is at least $(1-o(1))\Delta_g u_T^d/t$ in both cases. Here the input loss is $O(\eta+B^{-1/4})$ since $B/L_s=(1+L_s^{-1/4})^{-1}$. In the initial range take $\Delta_g=1$ and use \eqref{sharpinvhull} and \eqref{sharpinvact} with fixed comparison constants depending on $J,\tau$.

On the nonsmall original stages use $\Delta_g=1$ and the tests of Lemma~\ref{unitmoment} with
\[
                 a'=\lfloor(\log_b Y)/8\rfloor .
\]
In particular $b^{a'}\le Y^{1/8}< B$. Discard columns $z>\log_b t+2\log_b x+C_1$ in the activation test. By \eqref{unitmass}, $b^{a_{ij}}\le NG(z)$, $b^{-\ell_j}\le b^{-z}/G(z)$ and $Nb^{-4D}\le1$, the normalized sum discarded, bounded by a constant times the geometric tail of $b^{-z}$, is $O(b^{-C_1}/(tx^2))$. At most one remaining column has $NG(z)>b^{a'}$. Indeed its successor would have log parameter greater than $b^{-32}Y^4$, whereas all surviving log parameters are at most $y+O(1)$ for large $y$. Start the first column far enough out to cover the bounded range. The remaining parts with $NG(z)\le b^{a'}$ are contained in the indicated private suffix. Thus \eqref{unitmass} and the size of the variants give the preceding input estimate, with a fixed lower factor in the initial range. For the root volume use Lemma~\ref{unitunion}. The small fixed errors required here may be secured by starting at a sufficiently large $N$. All active nonsmall cases now have both the volume and input comparisons.

Multiply the ideal weights of \eqref{unitmgf} by
\[
                  \min(1,W_g/(\Delta_g u_g L_g^d)).
\]
Use $\omega_T$ for all resulting weights. Writing $K_g=\Delta_g u_g L_g^d$, the identity $\sum_{T\in g}w_T=u_g$ gives
\[
 \min_{T\in g}(u_T/L_g)^d\min(K_g,W_g)
 \le\sum_{T\in g}\Delta_g\omega_T u_T^d
 \le\min(K_g,W_g).
\]
The first factor tends uniformly to one in the upper range, and $W_g\le(1+o(1))K_g$. In the initial range a fixed fraction suffices. On small entries set $\Delta_g=1$. The total without $\Delta_g$ is at most $W/\eta$ in the upper range and $W$ in the initial range.

For $P$ take the enclosing indicators with these weights and add $P_0,P_1$ of Section~\ref{unitcompare} on the nonsmall lists, using cutoff zero on auxiliary labels. This includes the required $P_2$. Balance gives
$\int P\lesssim Y^{1/8}\sum\omega_T u_T^d$. On the exceptional original stage impose \eqref{unitrank} with a fixed small $\xi$ in the initial range and with $\xi=R_N^{-1/2}$ in the upper range. Its loss is at most $2^d\xi W$ since $\Delta_g=1$ there. In the upper range $NG(z)>b^{a'}$ forces $N\to\infty$, as each fixed finite set of stages has fixed numerical parameters. In the initial range choose the first $N$ sufficiently large for the fixed $\xi$ and the moment parameters $1/2,1$.

Remove maps whose $P$ average over their test cubes $J_T$ exceeds $\sqrt Y$ in the upper range or a sufficiently large constant times $\sqrt Y$ in the initial range. Even one rejected map puts the entire root assignment in the corresponding cube maximal level set, since $J_T$ contains that assignment. Charge the lost adjusted weight at most once per root, using its upper bound $W_g$. The lost sum with $\Delta_g$ is therefore $O(Y^{-3/8}W/\eta)=o(W)$ in the upper range and can be made a small fixed fraction in the initial range. For small entries also prune enclosing overlap as in Lemma~\ref{mixednew}, rejecting in decreasing side order at threshold $Y^{1/8}$ in the upper range and a large constant in the initial range. Every rejected cube lies in the triple enlargement of every earlier intersecting cube of at least its side. The integral of the weighted sum of all such enlargements is at most $3^dW$. Thus this costs $O(Y^{-1/8}W)$ or an arbitrarily small fixed fraction, respectively. With $H=\sum_{\rm kept}\omega_T f_T$ the claimed lower integral follows. The small part is bounded by $O(Y^{3/8})$ pointwise and has integral $O(Y^{1/4}W)$. Its global moment root divided by $W^{1/n}$ is $O(Y^{3/8-1/(8n)})$ by interpolation. Its local root divided by $(p_{s_i}u_i^d)^{1/n}$ is $O(Y^{3/8})$ by the common volume bound. Both are $o(n)$ in the upper range. For $W=0$ take $H=P=0$ throughout. The initial range costs $O(n)$ at the stated orders.

For the remaining global moment apply the expansion of Lemma~\ref{unitmoment} to the combined lists. Each root uses its own cutoff, either $a'$ or zero. The proof uses only $b^{a'}\le\sqrt Y$ in summing initial means. The original exceptional column is present in at most one stage. All nonsmall rows occur in the same expansion, using the mixed products specified above. Applying separate global estimates to the two private families and then adding their norms would in general change the leading coefficient. The sublist estimate in Proposition~\ref{treeoptimal} enters via Lemma~\ref{unitrestrict} at each cut node of this one expansion. The order limit in Lemma~\ref{unitmoment} comes from the grid tests. With the increased limits even $n+1$ factors fit because $\lceil x\rceil+4<100\exp(Y^2)$. The distinguished-root volume sum is at most $2^d W/\eta$ in the upper range and $2^d W$ initially. For $0<\lambda<1,\gamma>0$ fixed the upper-range estimate for the nonsmall sum $H'$ is consequently
\[
  \int (H')^n\le n!\left(\frac{1+\gamma}{\lambda p_*}\right)^n
                         C\exp(C\sqrt Y) W/\eta .
\]
Here $p_*$ is the minimum retention of the individual private and original column decisions on the participating nonsmall rows, taken as one for an empty list. Neither the initial original mask $Z$ nor the selected common multiplier is included. For auxiliary decisions $1-p\le B^{-5/2}$, and for original decisions use the uniform numerical stage bounds. Thus $p_*\to1$ uniformly. In the initial range use $\lambda=1/2,\gamma=1$, $p_*\ge1/2$, omitting $1/\eta$. Every order through $\lceil x\rceil+3$ is available since $B^8\ge Y^2$.

For the local integral use $r=r_i$ and $w=u_i|Z_{s_i}|^{1/d}$, writing $Z_{s_i}$ for the support cube of the selected occurrence. Before extending any sum to its ideal series, retain only geometric slots with enclosing cube meeting $C_i^*$ and actual output outside $V$. Any contributing enclosing cube has side at least $r/8$, as a smaller cube meeting $C_i^*$ would lie inside $\tfrac12P_i$. We have $r/w\lesssim_d(M_0 x^3)^{1/d}$ for large $x$, with the analogous bound at bounded $x$. Indeed $r/w\le16(L_{s_i}x_{s_i}^2/J)^{1/d}$ and $x_{s_i}\le 2x$ on both ranges for which the estimate is used. Since $B^8\ge Y^2$ and $x=e^y$, the ratio is smaller than $M_0^4\exp(B^8)$, increasing $M_0$ once if necessary. In the upper range $w/r\lesssim_{d,J}(\eta Y^{1/4})^{-1/d}=o(b_0)$. In the initial range take $M_0$ sufficiently large so $w/r\ll A_0$. Use the root endpoint for each crossing as in Section~\ref{uniformapproxsec}. There is at most one transformed mesh in $[w/128,r/128]$ in each relevant subsequence, by the imposed gaps. Price the prefix on $32P_i$ at $r/128$, and cross instead at $w/128$ in the integral. This costs at most one further inverse retention in the conditional means. The factor is bounded by two.

The original proof of \eqref{unitprefix} applies also to these sides. At the crossing at $r/128$, the preceding cell has side at least $r/256$ using the root endpoint, or one starts with the enclosing cube. If the cell is smaller than $r$, its whole volume gives the required comparison by balance. When the first required step has already crossed, the enclosing cube plays the role of this preceding cell. Otherwise use a subbox of side $r/2$ inside $32P_i$ and the cell, with the intersection point in its closure. Complete pairs at the crossing suffice. With no crossing use the last surviving cell.

We detail the mixed comparison, to locate every factor that is raised to the power $n$. Use the private and column indices $k,k_Y$ of Lemma~\ref{unitmoment} at the finer threshold, with full length if there is no crossing. Use a common upper side for a parameter root across its rows. Thus all maps in a given depth-$d_0$ cell have the same column crossing index, even when the occupancy of the rows differs. For an ordinary slot the cutoff is $v=\max(k,a_0)$, where $a_0=qa'$ on original rows and zero on auxiliary rows. The conditional mean of its ideal continuation is $\omega_T p^{-v}$. Require actual intersection of the pertinent part with $C_i^*$ before dropping a prefix. In a node or group forced by a witness retain only the maps whose enclosing cubes meet $C_i^*$. The witness must also meet $C_i^*$ on its column part. These conditions hold for every contributing tuple before the cutoffs are imposed. By \eqref{unitprefix} the ordinary means sum to $O_d(\av_{32P_i}P)$. The possible extra inverse retention between thresholds is included in this estimate of the sum.

For the one possible original column write $z$ for its parameter, $\ell$ for its length and $A_j$ for the private depth on row $j$ (the row index is local here). Ignore rows with $A_j\le a_0$. There are two cases.
\begin{itemize}
\item Suppose $k_Y\ge qz/2$. If $k>A_j$, the column followed by its suffix gives the scalar
$p^{q\ell-A_j}p^{-(q\ell+k-A_j)}=p^{-k}$, already controlled by the prefix estimate for the part that meets the selected set. If $k\le A_j$, mark whole depth-$A_j$ nodes witnessed by the column part and force that cutoff there. At the coarser threshold at least $qz/2-1$ column steps are extracted. The witness's column occupies a fraction $\gtrsim_d b^{-\ell+z/2}$ of $12P_i$. Since $A_j<m$ in the private sequence, the depth-$A_j$ mesh times the root side is below $w/128$. The source cells of this depth covering that part map inside $14P_i$ and lie in the source column up to faces. They still map inside $32P_i$ throughout the marked node, by the parameter precision at this depth. Balance on the private suffix gives
\[
                 p^{-A_j}\lesssim_d b^{\ell-z/2}\av_{32P_i} f_T^1 .
\]
Thus $P_1$ controls these means.
\item If $k_Y<qz/2$, then $k\le d_0+1\le A_j$. In each occupied depth-$d_0$ group across rows, either all slots pass their ordinary tests or a column witnesses the group. In the latter case keep one such column after $k_Y$ and force the private cutoffs $A_j$ on the entire group. Its column contributes at most $\nu=b^{-z/2}$. Distinct forced groups meet the column separation test. With $m_D$ occurrences in a group $D$ the choice of witness costs at most $m_D\le C_\gamma(1+\gamma)^{m_D}$. This gives a single factor $(1+\gamma)^n$ and $C_\gamma$ per forced group. For $z_D=\sum_{T\in D}\omega_T p^{-A_j}$, \eqref{unitrank} and the enclosing average give
\[
         z_D\le G(z)/\xi,\qquad \sum_D z_D\lesssim_d NG(z)\av_{32P_i}P .
\]
The sum defining $z_D$ is over the eligible maps of this group. The rank estimate uses the cell weight before pruning, and the second inequality follows since each eligible enclosing cube has side at least $r/8$ and meets $\tfrac18 P_i$. No crossing factor is added to $z_D$.
\end{itemize}

For each pattern of cutoffs keep one private pass per occupied preceding node at each step. With $h_v,c_v$ the occupied current and preceding node counts on the active slots at step $v$, respectively, $c_v\ge h_{v-1}$ with $h_0=0$, since slots start once and persist. Thus $\sum_v(h_v-c_v)\le h_m$ on each row. Relative to the ideal product this costs at most $p_*^{-n}$ in all, including repeated slots.

Keep exactly one normalized common multiplier
$\pi_i^{-1}\ind_{C_i^*}$, where $\pi_i=2^d x_{s_i}^2/(Js_i)$, on its support half-cube. At its step $\sigma_v u_i<w/1024$. Every retained ordinary or column decision is strictly past its crossing, so $\sigma_v$ times its largest active side is at most $w/128$. After extracting scalars, reverse deletion with the support box retained throughout gives, on restoring $\pi_i$,
\[
 \pi_i\left((w/2)^d+\sum_{v\ge1}2^{-v}(w/128)^d\right)
      =(1+64^{-d})p_{s_i}u_i^d .
\]
This is a bound for the entire residual integral of the tuple. The common factor has no independent decision in the ideal tree.

By Lemma~\ref{unitrestrict} a restricted ideal sum of conditional mean $z'$ on a cutoff node has exponential series at $\lambda$ bounded by $\exp(C_\lambda z')$. With the constant term removed the bound is $C_\lambda z'\exp(C_\lambda z')$. Root scaling only decreases the coefficients. Apply the restriction estimate on the unforced leaves of the old nodes. Forced suffixes use decisions strictly below whole descendant classes, disjoint from the unforced continuations. If an old cutoff is deeper than the class, the class is already a union of cutoff nodes. This is the decomposition of Lemma~\ref{unitmoment}. The ordinary and marked terms therefore cost $\exp(O_{d,\lambda}(\sqrt Y))$ under the local hypothesis. With at least one occurrence required for each forced early group the additional cost is at most
\[
 \prod_D(1+C_{\lambda,\gamma}\nu z_D e^{C_\lambda z_D})
 \le \exp\!\left(C_{d,\lambda,\gamma} b^{-z/2}
             e^{C_\lambda G(z)/\xi} NG(z)\sqrt Y\right)
 \le \exp(C'_{d,\lambda,\gamma}\sqrt Y).
\]
Here $G(z)=z/R_N$, $N\le z^{1/4}$ and $R_N\xi$ tends to infinity in the upper range. Initially the fixed moment parameters allow a sufficiently remote starting stage. Constants initially may also depend on $C_0$. Division by $n!$ gives exactly the multinomial weights. Only after comparing terms of order $n$ do we enlarge to the nonnegative ideal series and divide by $\lambda^n$.

This proves the displayed global bound locally with $p_{s_i}u_i^d$ in place of $W/\eta$. In the global comparison the least upper side $L_g$ replaces $r$, with one threshold and restricting cube of side $2L_g$. The required occurrence in the distinguished row costs at most $C b^{a'}\sum_{T\in g}\omega_T$ outside the exponential by the nonconstant series in that row. For a forced occurrence sum the distinguished row means with factor $C_{\lambda,\gamma}\nu e^{C_\lambda G(z)/\xi}$, using $p^{-A_j}\le NG(z)$ as in Lemma~\ref{unitmoment}. The first meshes exclude a late crossing for the distinguished root. Absorb $b^{a'}\le\sqrt Y$ in the exponential and sum $L_g^d\sum_{T\in g}\omega_T$ as above. This verifies the global comparison also for the two different ordinary cutoffs.

Taking roots and using Stirling's formula proves the moment claims by Minkowski's inequality. Indeed $\sqrt Y/n$ is bounded initially and tends uniformly to zero in the upper range. There one first fixes $\lambda,\gamma$ and then lets $\lambda\uparrow1,\gamma\downarrow0$.

Finally put $a=b_0r$ (initially $A_0r$). For one slot take the actual ordinary sequence or the column followed by its private suffix, with initial scalar $c=b^{a'}$ or $1$ in the ordinary case and $c=p^{q\ell-A_j}$ for the column. Suppose this part $f$ meets $C_i^*$. At its crossing $j'$ at $a/4096$ the preceding surviving cell has side at least $a/8192$, using the upper endpoint, with the enclosing cube used at the first step. The point lies in the middle half of $D_i$. A cell of side below $a/16$ lies entirely in $D_i$. Otherwise use a subbox of side $a/32$ in the cell and $D_i$, with the point in its closure. Complete crossing pairs occupy a fixed fraction and each has a win. Subsequent balance gives $c p^{-j'}\lesssim_d\av_{D_i} f$, since $p\ge1/2$. Without a crossing use the last surviving cell and the same size split. In the upper range $w/r=o(b_0)$, and initially we can require $w/r<A_0/32$. Thus the threshold $w/128$ costs at most one extra step. The preceding common-factor calculation yields
\[
          \int_{C_i^*} f\lesssim_d p_{s_i}u_i^d\av_{D_i} f .
\]
Sum with the original weights, using $b^{\ell-z/2}\ge1$ for the column. For a small term the enclosing cube overlaps $D_i$ on volume $\gtrsim_d a^d$ whenever it meets $C_i^*$, and its scalar is $O(Y^{1/4})$. This proves \eqref{sharpinvone} and, with the fixed initial buffer and side comparison, \eqref{invone} with $Y$ in place of $y$.

\end{proof}

\subsection{The initial range}

For $x\le X_0$ repeat the grouping of Section~\ref{invexact} on nonsmall entries with $Q_T\ge1-\tau$. There is no switch to $TZ$. Write $a,\beta,\delta,\tau,A_0$ as there. All candidates have $x_s\le x+3\tau$. For $x_s\le x$ the prices are exactly $L_s=M_0 x_s$, and for $x_s>x$ we have $1\le L_s/L_t\le x_s/x$. Apply \eqref{sharpinvpair} on the comparable witnesses. The first two lower estimates for \eqref{exactcheap} are therefore unchanged. When the two witnesses have $x_s\ge(1-\beta)x$, $x_{s'}\ge ax$, their intersection, divided by $p_t v_i$, is at most
\[
           \frac{C_d}{Ja}(x+3\tau)^2 e^{4-(a-\beta)x}.
\]
Choose $J$ to make this less than $\tau$ uniformly. This proves \eqref{exactcheap} here. The arguments through \eqref{exactreserve} use $1/B\le6q_s$ and $L_s\ge(1-\beta)M_0 x$ on the full groups. The same tail proof thus applies for large $M_0$. For $s>t$ use $p_t\le(1+\log(s/t)/x)q_s/t$ in \eqref{exactfull}. All required buffers have the fixed radius factor $A_0/4$.

Lemma~\ref{sharpinvmoment} now supplies the estimates in the completion of Section~\ref{invexact}. Indeed only full groups need these estimates and $u_i/r_i=1+O(\epsilon_i)$ there. Call a full group bad when $\av_{32P_i}P>C_0\sqrt Y$, and put $E_0'=E\setminus\bigcup_{\rm good} E_i$, where good here means full and not bad. The bad groups cost at most $p_tW/4$ after increasing $C_0$, and the first moment on $\ell_i=(\log(t/s_i))_+\le y/2$ costs at most
$C Y^{3/2}W/(M_0\sqrt x)$. This multiple of $W$ can be made small uniformly since $Y^{3/2}/\sqrt x$ is bounded on $[4,\infty)$. The other local orders are $\lceil\ell_i\rceil+3$, and the global order is $\lceil x\rceil+3$. Thus
\[
 p_t W\le \frac{C}{M_0}\left(|E_0'|+
           \sum_{\rm good}(\ell_i/x)|E_i|\right).
\]
All constants here are independent of $M_0,X_0$. In \eqref{exactreserve} the change to $E_0'$ costs at most $p_t W/4$, as in Section~\ref{invexact}. Take $C/M_0\le\min(\delta/20,2/5)$ to absorb $(5/4)p_tW$, increasing $M_0$ also for the preceding construction requirements. This proves the upper bound throughout the initial range for every extension of the preliminary profile.

\subsection{Selection in the upper range}

We now work for sufficiently large $x$, with $M_0$ fixed. Put $p=p_t$ and $L=L_t$. Consider only nonsmall auxiliary entries with $Q_T\ge\eta$. For each use a concentric cube $S_T$ of volume
\[
 |S_T|=
 \begin{cases}
 (1-\eta^2)Q_T u_T^d,&\eta\le Q_T<1-\eta,\\
 u_T^d,&Q_T\ge1-\eta .
 \end{cases}
\]
Call the first entries partial and the second large. The bound on $|C|$ gives $x_s\le x+\log(2/\eta)$ and for large entries $x_s\le x+3\eta$. In particular $L_s/L\le1+O(\log(2/\eta)/x)$ when $s>t$. In both cases
\[
       |TZ|/|S_T|\le 2J/(\eta Y^{1/4})=o(b_0^d).
\]
Distances between centers are in the maximum norm. Fix $a_1>0$ sufficiently small that $M_0 a_1<8^{-d}/100$, and put $\beta_1=a_1/4$.

Select a largest remaining $S_T=P_i$ of side $r_i$ and volume $v_i$. Use the following rules. Removal refers only to this selection. We still test every entry having output outside $V=\bigcup_i V_i$.
\begin{enumerate}
\item If the selected entry is partial, or is large with $x_s<(1-\beta_1)x$, set $V_i=(1+8b_0)P_i$. Remove all entries with centers at distance at most $4b_0r_i$.
\item Otherwise inspect entries with centers within $b_0r_i$ and $S$ side at least $r_i/8$. If one has another occurrence or has affine parameters separated from the selected ones as in \eqref{sharpinvpair}, keep one such witness and use the same enlargement and removal as in rule 1.
\item In the remaining case remove all entries with centers within $b_0r_i$. Take $V_i$ to be $\tfrac12 P_i$ together with the actual members of all removed entries having $S$ side at least $r_i/8$. These form the list $\mathcal L_i$, including its selected entry. They are copies of one occurrence. Separation was measured relative to the larger enclosing side, so their parameters differ from those of the selected map by at most $2\theta r_i$. At construction time impose the perturbation requirements of Section~\ref{invexact} for $4\theta$ while using $\theta$ in the separation test.
\end{enumerate}
For the comparison in rules 2 and 3 the two enclosing sides have ratio at most $\max(8,2\eta^{-1/d})$, since the selected entry is large and each inspected $S$ has side in $[r_i/8,r_i]$. Also both $x_s$ and $x_{s'}$ are at least $Y^{1/4}/M_0$ by the nonsmall condition. Hence the admissible ratio in \eqref{sharpinvpair} covers all these comparisons for sufficiently large $x$.

Every removed large member is entirely covered, and for every partial member either its actual output or its contracted cube is covered. In rules 1 and 2 the half-side after enlargement is exactly $r_i/2+4b_0r_i$. In rule 3 the omitted smaller $S$ cubes lie in the central half since $b_0+1/16<1/4$. Hence the residual hypotheses of Lemma~\ref{sharpinvmoment} hold.

Reserve a buffer of radius $b_0 r_i/4$ at the chosen center and also at the witness center in rule 2. Buffers from different groups are disjoint, since every later witness was available at the earlier removal. In fact the center separation from a later buffer exceeds $3b_0r_i$ in rules 1 and 2 and $b_0r_i$ in rule 3, whereas the sum of the radii is at most $b_0r_i/2$. Within one group there are at most two. For the list in rule 3 the common set of every map lies inside the middle half of the chosen buffer by decreasing $\theta$ if necessary, for example taking $\theta<L_s^{-4}$ as well. Here $x_s\ge(1-\beta_1)x$. Every selected set thus satisfies the reference-cube requirements of the lemma. In rule 3, failure of separation gives $|u'-r_i|\le\theta\max(u',r_i)$, hence $\max(u',r_i)\le r_i/(1-\theta)$. This justifies the factor two used for perturbations. The residual root maxima are recomputed after omitting members wholly covered by $V$.

For rule 3 put $h_i=|P_i\setminus V_i|/v_i$ and $e_i=\epsilon_i p_{s_i}e^{-2x_{s_i}}$. For rules 1 and 2 put $h_i=0$ and $e_i=(1+8b_0)^d-1$. Set $o_i=|P_i\cap\bigcup_{k<i}P_k|/v_i$. As in \eqref{exactdebit},
\begin{equation*}\tag{8.f}\label{sharpinvdebit}
        |V|\le\sum_i U_i,\qquad U_i=v_i(1+e_i-(h_i+o_i)/2).
\end{equation*}
Indeed sum the individual volumes to subtract the holes, then separately bound by the union of the $P_i$ plus all enlargement errors to subtract the overlaps. Average these bounds. Call a group full if it is in rule 3 and $h_i+o_i<\delta$, where $\delta$ is the small constant of Section~\ref{invexact}. The full reference cubes have multiplicity at most $2^d$ and the central quarter of each misses every other full cube, since either a same-orthant pair through one point or an intersection with the central quarter would force overlap at least $4^{-d}$ of the later volume.

\subsection{Charging the selected output}

We use indices $k$ for one or two disjoint input portions $E_k$ of a group $i$. Each is a subset of $E\cap C_k^*$ for the indicated map. Put
\[
       m_k=\min(L_{s_k},L),\qquad \ell_k=(x-x_{s_k})_+ .
\]
In every case below
\begin{equation*}\tag{8.g}\label{sharpinvmass}
  |E_k|\ge c_d\eta\, u_k^d/(tL_{s_k}),\qquad
  p_{s_k}u_k^d/|E_k|\le C_d e^{\ell_k}/\eta ,
\end{equation*}
where $u_k$ is the enclosing side, not the possibly contracted side. When invoking Lemma~\ref{sharpinvmoment} use the portion index $k$ for a selected common set, with $P_i,r_i$ from its group. Portions of different groups are disjoint by their buffers.

For a partial selection take the actual common input of the selected map. Since $e_i=O_d(\eta^3)$ and $\log(2/\eta)/x=o(\eta^2)$,
\[
                U_i\le t(1-\eta^2/2)m_k |E_k|.
\]
For a large selection in rule 1 take a portion of size $(1-\eta)v_i/(tL_s)$. This gives
\[
                U_i\le t(1+C_d\eta)m_k |E_k|,
                \qquad \ell_k\ge\beta_1 x .
\]
In rule 3 outside the full groups the same choice gives
$U_i\le t(1-\delta/4)m_k|E_k|$ for large $x$ by \eqref{sharpinvdebit}.

For rule 2 take a first portion of size $(1-\eta)v_i/(tL_s)$ from the selected map. The witness has common input of measure at least $(1-\eta)8^{-d}v_i/(tL_{s'})$, by the definition of its contracted or full cube $S$. If $x_{s'}<a_1x$, the first portion is less than a quarter of this lower bound by the choice of $a_1$, since $L_s\ge(1-\beta_1)x$. Otherwise use \eqref{sharpinvpair}. Its ratio condition holds since the witness has side between $r_i/8$ and $2\eta^{-1/d}r_i$ and both log parameters are at least $a_1x$. The intersection divided by $v_i/(tL_{s'})$ is at most
\[
       C_{d,M_0,a_1,J}\eta^{-1}(x+\log(2/\eta))^2
                                    e^{4-(a_1-\beta_1)x}=o(1).
\]
Take the second portion disjoint from the first with size $8^{-d}v_i/(2tL_{s'})$. For either portion the reference cube is the selected $P_i$ and its own buffer is used. The witness has $u_k^d\le 2v_i/\eta$. These choices satisfy \eqref{sharpinvmass} with $c_d=8^{-d}/4$ and give, for $\kappa_d=8^{-d}/8$,
\[
             U_i\le t(1-\kappa_d)\sum_{k\text{ in }i}m_k |E_k|.
\]
Indeed the weighted sum times $t$ is at least $(1-o(1))(1-\eta+8^{-d}/2)v_i$.

For a full group take the entire common input of a map of $\mathcal L_i$ maximizing it. Write $s=s_k$. The chosen large entry gives $|E_k|\ge(1-\eta)q_s v_i/t$. Choose one active representative per distinct label for comparison. Form $F_i$ from the mean of those labels' \emph{reference} private indicators in the selected map's coordinates, set it to zero on the reference $\tfrac34 Z$ and put $G_i=\min(F_i,\rho)$, $\rho=\eta^4$. In particular $G_i$ is supported in $P_i$. Every representative's central cube contains the removed cube, which contains all the perturbed common sets. We claim
\begin{equation*}\tag{8.h}\label{sharpinvfull}
                  U_i\le t m_k |E_k|+2tL\int_E G_i .
\end{equation*}
To check the small truncation, $n$ different labels cover all but $h_i$ outside the central half of $P_i$ up to the perturbation error. Each label covers at most $12/L_s$ in reference volume units, so $12n/L_s\ge 1/2-\delta-e_i$ and $n\ge L_s/30$. On the exterior half by volume the incidence test gives
\[
           h_i+e_i\ge\tfrac14(1-1/B)^n\ge\tfrac14 e^{-12n/L_s}.
\]
Indeed this exterior lies outside the central half cube and misses the central contributions. All changes of private masks cost at most $e_i$ in total. The discarded integral divided by $v_i$ is bounded by
\[
 2\cdot 2^n(6/L_s)^{\rho n}
 \le (p/128)e^{-12n/L_s}\le p(h_i+e_i)/32.
\]
Indeed $\rho\log L_s\to\infty$, $L_s\ge(1-\beta_1)x$ and $\log(1/p)\le x+\log(M_0 x)$. The perturbation error is at most $\epsilon p_s e^{-2x_s}\le\epsilon q_s/t$. The outside mass for each representative is bounded by the corresponding reference integral plus $e_i v_i$. Inside, the excess over $|E_k|$ is at most $(1+\epsilon/10)\epsilon q_s v_i/t$. Comparing with the active mass $(1+10\epsilon)(1-\epsilon/10)q_s v_i/t$ gives
\[
       (|E_k|+\textstyle\int_E F_i)/v_i\ge(1+7\epsilon)q_s/t .
\]
Subtract the tail, using $pe_i/32\le\epsilon q_s/(32t)$, to obtain
\[
        (|E_k|+\textstyle\int_E G_i)/v_i
                 \ge (1+6\epsilon)q_s/t-ph_i/32 .
\]
For $s\le t$ multiply by $tL_s$. The result dominates $1+e_i-h_i/2$ since $tL_s p\le1$ and $e_i\le\epsilon$. For $s>t$ write $z=\log(s/t)\le3\eta$. The upper bound $|E_k|\le(1+2\epsilon)p_s v_i$ gives a second contribution from the private integral of at least
$((4\epsilon+z/x)q_s/t-ph_i/32)v_i$, since $1-e^{-z}\ge z/2$. Now $L_s/L\le1+z/x$. Adding the second contribution and multiplying by $tL$ gives the lower bound
\[
 (1+10\epsilon+z/x)L/L_s-h_i/16
       \ge 1+10\epsilon/(1+z/x)-h_i/16\ge U_i/v_i .
\]
This proves \eqref{sharpinvfull}. All $G_i$ vanish on every full portion, by the central-quarter property and the removal of $\tfrac34 Z$ in their definition. At any point their sum is at most $2^d\eta^4$.

\subsection{Combining the estimates and choosing the profile}

Call a group bad if $\av_{32P_i}P>\sqrt Y$, with $P$ from Lemma~\ref{sharpinvmoment}. Its primary buffer has volume comparable to $b_0^d v_i$ and is contained in the corresponding cube maximal level set. Disjointness of the primary buffers yields
\[
 \sum_{\rm bad} U_i\lesssim b_0^{-d}Y^{-3/8} W/\eta=o(W).
\]
Here and below a zero residual volume allows $P=H=0$ and no bad groups. Return the input of all bad groups to the unassigned set
$E_0=E\setminus\bigcup_{k\ {\rm good}} E_k$.
For a good index with $\ell_k\le y/2$ we have $t p_{s_k}\lesssim x^{-1/2}$. Thus \eqref{sharpinvone} and buffer multiplicity give
\[
 t\sum_{\substack{k\ {\rm good}\\ \ell_k\le y/2}}\int_{E_k}H
     \lesssim x^{-1/2}Y^{3/8}b_0^{-d}\eta^{-2}W=o(W).
\]
For other good indices take $n=\lceil\ell_k\rceil+3$. By \eqref{sharpinvmass},
$(p_{s_k}u_k^d/|E_k|)^{1/n}\le e(1+o(1))$ uniformly. Hence
\[
           \int_{E_k}H\le(1+o(1))\ell_k |E_k|.
\]
Globally take $n=\lceil x\rceil+3$. For $A=(1+o(1))tn/e$, Young's inequality gives
\[
 t\int_{E_0}H\le A W^{1/n}|E_0|^{1-1/n}
       \le W/Y+A(AY)^{1/(n-1)} |E_0|
       \le W/Y+(1+o(1))tx |E_0| .
\]
Indeed $(AY)^{1/(n-1)}\to e$, since $\log t=x-4$ and $\log(nY)=o(x)$.

\smallskip\noindent\emph{Uniform choice of the error.}
Fix the constants of the grouping in Section~\ref{invexact} and then $J$. Take the initial rank and boundary losses small relative to the recovered fraction, and the starting stage sufficiently remote. Fix all original numerical stages, including lengths, ranks, subdivisions and target errors. Then fix the initial pruning constants and $M_0$. The endpoint $X_0$, the continuation and the spatial grids remain free.

To make the quantifiers precise, take suprema of the original stage errors in mass, boundary deletion, union comparison and individual retention deficits $1-p$ over $B\ge Y^{1/4}$. For rank loss and its moment condition take the suprema of $\xi$ and $1/(R_N\xi)$ over stages admitting a column with $NG(z)>b^{a'}$, where $\xi=R_N^{-1/2}$. Empty suprema here are zero. These numerical tails vanish, since either threshold eventually excludes each fixed finite initial segment. The remaining auxiliary errors use only the prescribed bounds, in particular
\[
 B\ge Y^{1/4},\qquad x_s\ge B/M_0,\qquad
 \alpha_0<B^{-5},\qquad\epsilon<L_s^{-3}.
\]
Incidence and perturbation bounds hold for whole subcollections, and deletion fractions are summable. There is no error proportional to the number of labels, maps or groups. The geometric comparisons use only the fixed constants and $x$.

For fixed $0<\lambda<1$ and $\gamma>0$, the factor in the nonsmall moment roots divided by $n/e$ is bounded by
\[
 \frac{(n!)^{1/n}}{n/e}\,
 \frac{1+\gamma}{\lambda p_*}
       \left(\frac{C\exp(C\sqrt Y)}{\eta}\right)^{1/n}.
\]
Here $C$ is independent of the preliminary profile. For $n\ge y/2$ the logarithm of the last factor is $O_{d,\lambda,\gamma}((\sqrt Y+\log Y)/y)$. Thus the limiting upper bound is $(1+\gamma)/\lambda$. The same limit applies to the long-gap estimate, since $n/\ell_k=1+O(1/y)$ there and $\log(C_d/\eta)=O_d(\log y)$. In Young's estimate the moment factor occurs to power $n/(n-1)$, which gives the same limit.

For each integer $j\ge 4$ choose $\lambda,\gamma$ with $(1+\gamma)/\lambda<1+1/(10j)$. Then choose a threshold $X_j'$ so large that, for $x\ge X_j'$, all five bounds below hold with $\alpha=1/j$. These thresholds can be chosen strictly increasing to infinity, simultaneously for every preliminary $F,X_0$, every admissible grid realization, height with that $x$, input and finite list. Use $\alpha(x)=1/j$ on $[X_j',X_{j+1}')$. With $\alpha=\alpha(x)$ the bounds are
\begin{align*}
 (1-\alpha)W &\le t\int_E H,
 &\sum_{\rm bad}U_i &\le\alpha W,\\
 t\sum_{\substack{k\ {\rm good}\\ \ell_k\le y/2}}\int_{E_k}H
   &\le\alpha W,
 &t\int_{E_0}H &\le\alpha W+(1+\alpha)t x|E_0|,\\
 \int_{E_k}H &\le(1+\alpha)\ell_k|E_k|
 &&(k\ {\rm good},\ \ell_k>y/2).
\end{align*}
Here $1/Y\le\alpha$ by enlarging the thresholds. In particular no local price is needed on a short gap. For
\[
             D=x|E_0|+\sum_{k\ {\rm good}}\ell_k|E_k|
\]
we obtain $(1-3\alpha)W\le(1+\alpha)tD$ and hence
\[
        \frac{W+\sum_{\rm bad}U_i}{t}
                    \le\frac{(1+\alpha)^2}{1-3\alpha}\,D .
\]
Neither step divides by $D$ or $W$.

\smallskip\noindent\emph{The coefficient of the selected mass.}
The good full groups have no private charge on any full portion. Elsewhere \eqref{sharpinvfull} costs at most $2^{d+1}\eta^4 L$ per unit of input after division by $t$. In the partial, two-witness and nonfull rule 3 bounds with $m_k\ge L/2$, the available saving is at least $\eta^2 L/4$ per unit for large $x$. If $m_k<L/2$, then $M_0\ell_k\ge L-m_k>L/2$. For large selections in rule 1 we have $\ell_k\ge\beta_1 x$ and $L\le M_0x$, which also pay for their $O_d(\eta)$ loss. On $E_0$ the private cost is at most $2^{d+1}M_0\eta^4x$ per unit. Consequently, for a fixed sufficiently large $C_*=C_*(d,M_0,\beta_1)$,
\[
 \frac{1}{t}\sum_{\rm good}U_i
 \le\sum_{k\ {\rm good}}m_k |E_k|+C_*(\eta+\eta^4)D .
\]
The multiplier of $m_k$ is exactly one, including when $\ell_k=0$. Define on the resulting half-line
\[
         e(x)=\frac{(1+\alpha(x))^2}{1-3\alpha(x)}-1+C_*(\eta+\eta^4).
\]
This nonnegative function tends to zero independently of the choices still open. By \eqref{sharpinvdebit},
\begin{equation*}\tag{8.i}\label{sharpinvfinal}
 \frac{|V|+W}{t}\le
 (1+e(x))x|E_0|+
  \sum_{k\ {\rm good}}\big(m_k+(1+e(x))\ell_k\big)|E_k|.
\end{equation*}
The estimate includes $W=0$ and $D=0$.

\smallskip\noindent\emph{Continuation of the profile.}

Choose $X_0$ in that half-line so large that the nonincreasing function
$\sigma(z)=\sup_{x\ge z}(e(x)+1/\sqrt{x})$ is below $M_0-1$ for $z\ge X_0$. Continue the initial linear profile by
\[
           F(z)=M_0X_0+\int_{X_0}^z(1+\sigma(v))\,dv
                       \quad(z>X_0).
\]
The slope is nonincreasing across the join and converges to one, so this is an increasing concave preliminary profile with $F(z)/z\to1$ by averaging. For fixed $x>X_0$ its derivative is at least $1+e(x)$ almost everywhere on $[4,x]$. Integrating and using $F(4)=4M_0$ gives $L\ge(1+e(x))x$ and
$L-m_k\ge(1+e(x))\ell_k$, including $s_k>t$ when both sides of the latter inequality vanish. Fix this profile and choose the grids once. By disjointness, \eqref{sharpinvfinal} gives $|V|+W\le tL|E|$. Together with the initial range this proves the upper bound for every finite active list. The strict level set is a union of open members and admits a countable subcover. Continuity from below gives the unrestricted estimate. For any nonempty $I$ choose $r\in I$ and use inclusion between the singleton, restricted and unrestricted level sets. No measurability of $I$ is needed. The single-diameter lower bound proves \eqref{sharpinvformula} for every nonempty restriction. The modular estimate, indicator identity and original divergence witness give the density and differentiation statements. The intermediate-basis argument of Theorem~\ref{homopposite} applies since each full row orbit is still controlled by a fixed multiple of the cube operator. Finally $F(x)/x\to1$ gives the leading coefficient one, and Theorem~\ref{gammalower} excludes a smaller coefficient for an invariant negative basis. Indeed a bounded diameter-to-volume ratio $(\diam R)^d/|R|$ would imply cube domination, while any finite leading coefficient implies the required $O(t\log t)$ growth. This proves Theorem~\ref{sharpinv}.\hfill$\square$

\begin{corollary}\label{sharpexactrange}
Every finite $c\ge1$ is the leading coefficient of an exact common profile of the form $\Phi_I(t)=ctF(4+\log(ct))$ for all $t>1$ and all nonempty $I$, for pairs with these same test and differentiation properties. The modular constant may depend on $c$.
\end{corollary}
\begin{proof}
For $c=1$ use Theorem~\ref{sharpinv} directly. For $c>1$ use the same-diameter subset operation of Corollary~\ref{fullrange}, with $|V|>|R|/c$. The indicator transformation $u\mapsto\min(1,cu)$ gives the substitution $t\mapsto ct$ for every $I$. The separate finite-level recovery argument of that corollary preserves the remaining tests, and the new smaller maximal operator is bounded by $c$ times the old one. All original rows remain. Apply \eqref{sharpinvformula}.
\end{proof}

\section{Conclusions and possible extensions}\label{lastdirections}

Three comparisons have different quantifiers. At a fixed diameter restriction, equality of the two indicator operators gives the same halo for the two bases. Invariance identifies all the singleton halos with one another. Equality of a singleton halo with the unrestricted halo requires a further argument, even at the optimal leading coefficient, as Proposition~\ref{invsep} shows. Theorem~\ref{sharpinv} achieves all three comparisons for a single pair, while differentiation still separates the bases.

\subsection{Freedom in the common profile}

\begin{proposition}[Freedom of the sharp profile]\label{profilechoice}
For fixed $d,K$ in Theorem~\ref{sharpinv} there are continuum many
distinct exact common profiles with the same right limit at one and
with leading coefficient one.
\end{proposition}
\begin{proof}
Keep $M_0$, the error bound and a single sufficiently large $X_0$ fixed. For any nonnegative nonincreasing function $b_1(z)\to0$ on $[X_0,\infty)$ with $\sigma(X_0)+b_1(X_0)<M_0-1$, replace $\sigma$ in the continuation by $\sigma+b_1$ and choose the grids for that profile. Inequality \eqref{sharpinvfinal} still applies. Taking $b_1(z)=a/\sqrt z$ over a small interval of positive $a$ gives continuum many distinct common profiles, all with the same right limit $4M_0$ at one and the same unit leading coefficient. For two parameters $a,a'$ their exact difference above the initial range is
\[
           2(a-a')t\big(\sqrt{4+\log t}-\sqrt{X_0}\big).
\]
Each pair has its own grids.
\end{proof}

\subsection{The next term and the endpoint at one}

Theorem~\ref{gammalower} applies to the negative bases in Theorem~\ref{sharpinv}. Bounded ratios of diameter to the $d$th root of volume would give domination by the cube maximal operator and differentiation of integrable functions. The growth hypothesis follows from \eqref{sharpinvformula}. Apply the lower bound to the unrestricted halo and use that equality to transfer it to every nonempty restriction. With $h=\log t$ and $a_t$ the unique \emph{positive} solution, we have
\[
       \frac{\Phi(t)}t\ge 1+a_t\ge 1+h+\log(1+h),\qquad a_t=h+\log(1+a_t).
\]
In particular the profile $t(D+\log t)$ with fixed finite $D$ is impossible at coefficient one. A quantitative question for exact common profiles is whether the lower bound
\[
       \liminf_{t\to\infty}
          \frac{\Phi(t)/t-\log t}{\log\log t}\ge1
\]
can be attained as a limit by a pair of opposite signs. The stronger target is $\Phi(t)/t=\log t+\log\log t+O(1)$. In our construction $\sigma(v)\ge v^{-1/2}$, so for $x=4+\log t>X_0$,
\[
     F(x)-\log t\ge (M_0-1)X_0+4+2(\sqrt{x}-\sqrt{X_0}).
\]
Reaching the proposed remainder by this method would require changing this slope allowance and quantifying the pruning and geometric errors as well as the exponential moment constants when $\lambda$ tends to one.

At the other endpoint the profile in \eqref{sharpinvformula} is continuous for $t>1$ and has a jump at $1$ under the convention $\Phi(1)=1$. Can one have the same conclusions with $\lim_{t\downarrow1}\Phi(t)=1$? The fixed size reduction in the variants of Section~\ref{unitsec} already creates a jump, as shown at the end of Section~\ref{uniformapproxsec}. An approach to this question must address both the recovery of the prescribed levels and the choice of the common sets. An even more restrictive candidate is the independent-tree value $e^{a_t}$ at every height.

\subsection{Which tests determine differentiation?}

The number $K$ is fixed before constructing the pair. For an integer $m\ge1$ and nonempty $I$, let $C_m(I)$ be the least constant in
\[
                M_{\B_{\rm b},I}h\le C_m(I) M_{\B_{\rm g},I}h
\]
almost everywhere for each nonnegative simple function $h$ with at most $m$ distinct positive values. The null set may depend on $h,I$.

\begin{proposition}[Comparison on finitely many levels]\label{levelcomparison}
For the pair in Theorem~\ref{sharpinv}, every nonempty $I\subseteq(0,\infty)$
and every $r>0$,
\[
 1\le C_m((0,\infty))\le C_m(I)\le C_m(\{r\})\le\max(1,m/K).
\]
Moreover $C_m(I)\to\infty$ as $m\to\infty$ uniformly over all such $I$.
\end{proposition}
\begin{proof}
A countable sequence of admissible constants approaching the infimum suffices for attainment whenever the infimum is finite. An indicator of an allowed common cube gives the lower bound. For at most $K$ positive values use \eqref{homidentity}. If there are $j>K$ such values, average over the functions obtained by keeping all $K$-element subsets of these values in turn, replacing the rest by zero. Their mean is $(K/j)h$. On each restricted function the maximal operators agree, and the smaller operator is bounded there by its value on $h$. Subadditivity proves the upper bound.

Dilation gives $C_m(aI)=C_m(I)$ for every $a>0$. For a fixed bounded simple function a countable dense subset of $I$ gives the same maximal supremum. Indeed dilate each member about the observer to approximate its diameter from that subset. Its indicator converges in $L^1$ by the null box boundaries, and its average converges. Taking the countable supremum proves $C_m(I)\le C_m(\{r\})$. For the unrestricted comparison, apply the bound on each $aI$ for positive rational $a$. Their union is dense in $(0,\infty)$, so the same continuity argument gives the unrestricted bound. This uses only a countable union of exceptional sets for the fixed function.

Finally a uniform bound in $m$ would pass by increasing simple approximation to the divergence witness. The averages and then their suprema converge by monotonicity. By \eqref{homweak} the smaller maximal function is finite almost everywhere on the witness, since $A(f/u)\le A(f)/u$ for $u\ge1$. The larger one is infinite throughout the unit cube. This contradiction and monotonicity in $m$ prove the limit, hence divergence uniformly over nonempty restrictions.
\end{proof}

How slowly can the singleton constants grow under \eqref{sharpinvformula}? Can their growth be separated from that of the unrestricted constants? These questions concern what is detectable on functions with increasing numbers of levels even after every indicator test and every numerical halo has been fixed.

\clearpage
\appendix
\linespread{0.965}\selectfont
\section{Paired masks and two uniform grid tests}\label{random}

We include the grid arguments of \cite{paperone} so that the choice of parameters, the allowed lists and the direction of deletion in a product are explicit. In the basic one-dimensional model write $b=3/2$, put $w_a=4^{-a}$ for $a\ge0$ and use dyadic bands
\[
  I_{m,a}=(w_{a+1},w_a)\quad(0\le a<m),\qquad I_{m,m}=(0,w_m).
\]
For $T(y)=u_T+L_Ty$ with $L_T>0$ put $h^T=h\circ T^{-1}$. Fix an integer moment order $n\ge3$. At each $m\ge1$ choose finite unions $G_m$ of open intervals and put $f_{m,a}=b^{m-a}\ind_{G_m\cap I_{m,a}}$. A stopped integral handles copies whose parameters may be arbitrarily close. A product estimate controls the change from removing one grid when the active maps are separated. The bands are used only in this model. We apply the estimates with new lists of steps and new tolerances for the rows.
\subsection{Paired retention}
For each $m$ fix a dyadic grid of mesh $\rho_{m,0}<w_m/1000$ containing all band endpoints. When starting a new coordinate, refine the final grid of the preceding coordinate as well. These meshes are fixed without using the bit outcomes. At steps $(m,j)$ in lexicographic order, $1\le j\le m$, refine to a much smaller dyadic mesh $\rho_{m,j}$ with an even number of children in each parent. Pair consecutive children within every parent. Choose their two bits uniformly from
\[
 (1,1),\quad(1,0),\quad(0,1)
\]
independently across pairs and steps, even in previously deleted cells. Denote the resulting bit function by $X_{m,j}$ on $(0,1)$ and extend by zero. In $I_{m,a}$ retain the interiors of cells surviving the first $d_a=m-a$ steps. For $d_a=0$ retain the entire band. This defines $G_m$ and gives, almost everywhere,
\[
 f_{m,a}=\ind_{I_{m,a}}\prod_{j=1}^{d_a} bX_{m,j}.
\]
A pair always has a survivor, and the covariance matrix of its bits has least eigenvalue $1/9$. We use both properties.

At a step write $\rho=\rho_{m,j}$ and $\sigma=\rho_{m,j-1}$. We impose three requirements. Conditional on earlier decisions, the failure probability of each tends to zero as $\rho\downarrow0$ with earlier meshes fixed. We use the bounded differences estimate
$\Prob(|Y-\E Y|>u)\le2\exp(-2u^2/\sum c_i^2)$ for independent choices with sensitivities $c_i$. Indeed the successive conditional expectation increments have conditional ranges of lengths at most $c_i$. The bounded-variable exponential moment estimate for a centered variable of range length $c$ is $\exp(t^2c^2/8)$, by convexity or by bounding the second derivative of its log moment by $c^2/4$. Iterate and optimize in $t$.

\subsection{Balance}
Require the fraction of raw ones in every parent, including previously deleted parents, to lie in $b^{-1}(1\pm2^{-j-4})$. There are finitely many parents and arbitrarily many independent pairs per parent. Bounded differences gives the assertion. Multiplying the successive proportions, for any surviving cell $J$ of depth $k\le d_a$ in the band we get
\begin{equation}\label{balance}
 \int_J f_{m,a}\asymp b^k|J|,\qquad
 \int f_{m,a}\asymp w_a.
\end{equation}
The band itself is allowed at depth zero. Hence $b^m|G_m|\asymp\sum_{a\le m}b^a w_a\asymp1$. The first band contains $(3/4,1)$ and meets the surviving set there.

\subsection{The stopped integral}\label{stop}
Suppress $m$ and put
\[
 \tau=\Big(\sum_{i=0}^m b^i\Big)^{-1},\quad M=\lceil1/\tau\rceil,\quad
 0<\lambda_m\le\tau/(40Mm),\quad \kappa=1/64,\quad A_0=2000 .
\]
Take any list of at most $M$ maps with $(u,L)\in[0,1]\times[1,2]$. At each $z\in[0,3]$ a map with $T^{-1}z\in I_{m,a}$ starts with weight $A_0\tau b^a$, and all other maps are ignored. Stop permanently as soon as the total is at least one, checking also at time zero. Before each live step remove maps whose prescribed number $d_a$ of steps is complete. Group the remaining maps by the new child cell of $T^{-1}z$ before revealing its bit. All inverses in one child use the same bit. Include a zero coefficient for any unoccupied child of a pair. If the incoming total in cell $i$ is $A_i$, multiply each of its weights by
\[
 b X_{m,j}(i)(1+\kappa A_i).
\]
Let $Y$ be the new total. With $\psi(t)=t-t^2/8$, record $V_j(z)=\psi(\min(Y,1))$ and keep $\psi(1)$ on stopped paths. Define $V_0$ similarly from the initial total. Boundary values on null sets are immaterial.

On a live step, conditionally on the past, $X=\sum_i A_i<1$ and
\[
 \E Y=X+\kappa\sum_i A_i^2,\qquad
 \Var(Y)\ge\tfrac14\sum_i A_i^2,\qquad
 0\le Y\le b(1+\kappa)<2 .
\]
The pair covariance matrix is $\frac19\left(\begin{smallmatrix}2&-1\\-1&2\end{smallmatrix}\right)$. Applying it to the coefficients $b A_i(1+\kappa A_i)$ gives the bound since $b^2/9=1/4$. Indeed $\E\psi(Y)=\psi(\E Y)-\Var(Y)/8$ and $\psi(\E Y)-\psi(X)\le\E Y-X$. Since $\psi$ increases on $[0,2]$, removing completed weights can only lower the previous value, and
\[
 \E V_j\le\psi(X)+(\kappa-1/32)\sum_i A_i^2\le V_{j-1}.
\]
Our requirement, for every such list simultaneously, is
\begin{equation}\label{stopped}
 \int_0^3 V_j\le\int_0^3 V_{j-1}+\tau/m .
\end{equation}
Changing one pair affects the left integral by at most $4M\rho$, so the sum of squared sensitivities is at most $8M^2\rho$. Round each parameter to mesh $\rho^2$. All prior boundaries lie on the current grid. Except between the old and new images of at most $M(1+1/\rho)$ endpoints, all cell memberships, hence all weights and stopping decisions through this step, agree. The total rounding error is $O(M\rho)$. There are $O_M(\rho^{-4M})$ rounded lists. At tolerance $\tau/(2m)$ the tail for each is at most $2\exp(-c/\rho)$, where $c>0$ is fixed at this step. This proves the asserted uniform probability bound.

\subsection{Products at separated parameters}\label{products}
Use the relative separation
\[
 d(T,S)=\frac{\max(|u_T-u_S|,|L_T-L_S|)}{\max(L_T,L_S)}.
\]
Take at most $n$ factors, each a transformed interval indicator times any subset of earlier multipliers $bX_{m',i}$ on the same map, with one coordinate $m'$ per factor. At a nonempty subset of positions of coordinate $m$ insert $(bX_{m,j})^T$. Call these positions active. Their intervals lie in the respective $T(0,1)$ and the active maps have pairwise relative separation $d(T,S)$ at least $\lambda_m\sigma/16$. If $L_*$ is the largest active scale, the required change of the product integral in absolute value is at most
\begin{equation}\label{disc}
 L_*\,2^{-m-j}\sigma .
\end{equation}
No restriction is imposed on the scales or translations of the inactive positions.

Normalize by a largest active map. Unless the active enclosing intervals have common positive length both products vanish almost everywhere. Otherwise the active parameters satisfy $|u|\le1$, $0<L\le1$. Here the old product means the one without the current insertions. Each position uses at most $m$ old masks, since a later coordinate has no available masks at this step. On $(0,1)$ it has height at most $b^{nm}$ and at most
\[
 B=1+2n+2n\sum_{(m',i)<(m,j)}(1+\rho_{m',i}^{-1})
\]
constant pieces by counting endpoints. It is enough to impose, on every subinterval of $(0,1)$, an absolute integral bound $\delta=2^{-m-j}\sigma/(B b^{nm})$ for
\begin{equation}\label{raw}
 \prod_{\rm active}(bX_{m,j})^T-
 \prod_{\rm active}\ind_{T(0,1)} .
\end{equation}
Indeed multiply on each constant piece and rescale. This test involves only the present mask and deterministic meshes.

For two active positions normalize temporarily by the larger of their maps. The other is $y\mapsto v+sy$ with $s\le1$. Sharing a bit pair at a point $y$ of the common support requires
$|(s-1)y+v|\le2s\rho$. Thus $|v|\le1-s+2\rho$ and separation gives $1-s\ge\lambda_m\sigma/32$ once $\rho\le\lambda_m\sigma/64$. The exceptional length is at most $128\rho/(\lambda_m\sigma)$, also after returning to the largest active scale. Off the union of these exceptional sets the active multipliers have independent means one on their common support. The absolute bias of the integral of \eqref{raw} is at most $128\binom n2(b^n+1)\rho/(\lambda_m\sigma)$.

Changing one pair alters this integral by at most $2nb^n\rho$. The sum of squared sensitivities is at most $2n^2b^{2n}\rho$. Partition the active parameter and test-interval endpoint ranges into boxes of side $\rho^2$, retaining one admissible representative per occupied box. The normalizing map is fixed. Using admissible representatives avoids imposing a separation condition on rounded parameters. The $O(n/\rho)$ moved endpoints give $O_n(\rho)$ error even for very small scales. Choose $\rho$ so that both the bias and the rounding error are below $\delta/4$. There are $O_n(\rho^{-4(n+1)})$ representatives, each with deviation probability at most $2\exp(-c'/\rho)$ at tolerance $\delta/2$. A union bound proves the requirement.

\subsection{Fixing the finite sets}
Choose each refinement deterministically so that conditional failure of any requirement at that step has probability at most $2^{-m-j-2}$. The bounds are uniform over the finitely many earlier bit patterns. Define $\G_m$ by the outputs of all arrays for coordinate $m$ satisfying balance, \eqref{stopped} and the interval tests \eqref{raw} at every step. They form a nonempty finite set by summability within the coordinate. The earlier coordinates enter the tolerance in \eqref{raw} only through the mesh count $B$. Consequently we may combine any one successful array at each coordinate, with no dependence on which arrays represent the other shapes.

\section{Parameter blocks and their weights}\label{moments}

For each $m$ fix one successful array and its prototype $G_m\in\G_m$ as in the preceding appendix. Let $U$ be the union of a finite list of $TG_{m_T}$ using these choices throughout. The map index includes the chosen prototype. We control the sum of contributions from nearby parameters.
Discard repeated identical maps of the same prototype, assigning duplicates zero weight. Group the list by $m$, by dyadic $D\le L_T<2D$, and by $u_T\in D[k,k+1)$, $k\in\mathbb Z$. Only nonempty blocks are used. In a block, subtract $Dk$ and divide by $D$. The new parameter set $F$ lies in $[0,1]\times[1,2]$. Write $B(x,r)$ for closed balls in the maximum norm of the parameter plane.

\begin{lemma}[A probability on each block]\label{block}
Put $V=|\bigcup_{T\in F}TG_m|$ in normalized coordinates and $r_j=\lambda_m\rho_{m,j}$. There exists a probability $\mu$ on $F$ such that, for every center $x$,
\begin{equation}\label{ball}
 V\left(1+\sum_{j=1}^m b^j\mu(B(x,r_j/2))\right)\lesssim1 .
\end{equation}
\end{lemma}
\begin{proof}
Let $K(x,y)=1+\sum_{j=1}^m b^j\ind_{\{\|x-y\|_\infty\le r_j\}}$. Starting at zero, add $\tau\delta_x$ to a measure $\eta$ whenever $x\in F$ and $K\eta(x)<1$, where $K\eta$ denotes its potential. There are at most $M$ additions since the potential dominates total mass. An atom cannot repeat since $\tau K(x,x)=1$. Each increment of $\int K\eta\,d\eta$ is at most $2\tau+\tau^2K(x,x)=3\tau$. If $s$ is the final mass, the atoms with $K\eta\le6$ carry at least $s/2$. Restrict to them and normalize to obtain $\mu$. For arbitrary $x$ take a nearest retained atom. All retained atoms in $B(x,r_j/2)$ lie within $r_j$ of this same atom for every $j$. If $y$ is this atom, the parenthesis in \eqref{ball} is at most $K\eta(y)/\eta(\text{retained atoms})\le12/s$.

It remains to prove $V\lesssim s$. Apply \eqref{stopped} to the list of additions, using all atoms. Its final integral is at most $C A_0 s+\tau$, since $\sum_a b^a |I_{m,a}|\lesssim1$. Assume $s<1/2$, the other case following from $V\le3$. Omit points whose inverse under any listed addition, even just outside $[0,1]$, lies within $5r_j$ of a level-$j$ grid endpoint for any $j$. For one addition at step $j$ this costs at most $20r_j(1+\rho_{m,j}^{-1})\le40\lambda_m$. The total is at most $40Mm\lambda_m\le\tau\le s$.

Consider a remaining point covered by a target copy with parameter $x\in F$. Its inverse lies in band $a$ and survives $d=m-a$ steps. If $z=T(y)$ and the added map $S$ has parameters in $B(x,r_j)$, then $|S^{-1}z-y|\le(|u_T-u_S|+|L_T-L_S||y|)/L_S\le2r_j$. Off the strips the two inverses share their band and all cells through step $j$. Put $s_j=\eta(B(x,r_j))$. Termination gives $\sum_{j=1}^m b^j s_j\ge1/2$. If $d=0$, then $3b^m s_1\ge1/2$ and the initial weight already reaches one. If $d\ge1$, the tail beyond $d$ is at most $3b^m s_d$ by monotonicity. This last bound is at most $3b^a\sum_{j=1}^d b^j s_j$, since $a+d=m$. Hence
\[
 b^a\sum_{j=1}^d b^j s_j\ge1/8 .
\]
Suppose the process never stops. Let $A(j)<1$ be the incoming weight in the target cell and set $R_0=1$, $R_j=R_{j-1}(1+\kappa A(j))$. Each atom counted in $s_j$ is still active, with the same previous successful decisions. Therefore
\[
 A(j)\ge A_0 b^{a+j-1}s_j R_{j-1},\qquad
 R_{j-1}^{-1}-R_j^{-1}\ge
 \frac{\kappa A_0}{1+\kappa}b^{a+j-1}s_j .
\]
Summation gives $1-R_d^{-1}\ge\kappa A_0/(8b(1+\kappa))=100/39>1$, a contradiction. Thus the recorded value is $\psi(1)=7/8$ throughout the covered set off the strips. The integral estimate proves $V\lesssim s$.
\end{proof}

\subsection{An estimate for one product}
For two maps of the same coordinate $m$ set
\[
 C(T,S)=\sum_{h=1}^m b^h\ind_{\{d(T,S)<\lambda_m\rho_{m,h}/16\}},
\]
and put $C(T,S)=0$ for different coordinates. Fix $a$, write $w=w_a$ and $f_T=f_{m_T,a}^T$ for $m_T\ge a$. In an $n$-tuple with repetitions, put a smallest scale $L_1$ first. Write $r=wL_1$ and let $J$ be the interval of length $20r$ centered at the midpoint of $T_1 I_{m_1,a}$. We claim
\begin{equation}\label{tuple}
 \int\prod_{i=1}^n f_{T_i}
 \lesssim r\prod_{i=2}^n
 \left(\av_J f_{T_i}+\sum_{s<i} C(T_i,T_s)\right).
\end{equation}

For a positive integral take a common surviving point $y$ off the boundaries, so $J$ contains $(y-r,y+r)$. In position $i$ let $d_i=m_i-a$ and let $k_i$ be the first $1\le j\le d_i$ with $L_i\rho_{m_i,j}<r/128$, or $d_i$ if there is no such step. We have $k_1\le1$ and
\begin{equation}\label{local}
 \av_J f_{T_i}\gtrsim b^{k_i}.
\end{equation}
With no crossing, the final cell has length at least $r/128$ or the uncut band has length comparable to $wL_i$. In this case its intersection with $(y-r,y+r)$ has length $\gtrsim r$. At a crossing use the previous surviving parent containing $y$, or the band itself if $k_i=1$. In either case the length is $\gtrsim r$. A band is a union up to endpoints of complete initial parents, so pairs remain aligned. If the chosen parent has length at most $r$, apply \eqref{balance} to all of it, losing at most a factor $b$. Otherwise take a subinterval of length $r/2$ inside the parent within distance $r$ of $y$. Complete aligned pairs of children fill all but at most $4L_i\rho_{m_i,k_i}$ of it. At least one child in each pair survives. Apply \eqref{balance} to those children. This proves \eqref{local}.

Bound the first $k_i$ multipliers in each position by $b$ apiece. At each remaining step $(m,j)$ visit the participating positions in index order. Keep the multiplier unless a previously kept position at this step has separation less than $\lambda_m\rho_{m,j-1}/16$. In that case bound the multiplier by $b$ and count one omission for the later position. Remove all kept multipliers together at each step, in reverse lexicographic order, by \eqref{disc}. At that stage every later multiplier has disappeared, leaving only the band indicators and a subset of earlier multipliers on each map. Thus the tests apply even to repeated maps, since the active positions alone must be separated. Every active position is past its first crossing, so $L_*\rho_{m,j-1}<r/128$. Before restoring the extracted constants the total error is bounded by $(r/128)\sum_{m,j\ge1}2^{-m-j}$, and the bare intersection has length at most $2r$.

Position one has no omissions and costs at most $b$. Any later position with no omissions is controlled by \eqref{local}. If there are $c_i>0$ omissions, the last omitted step $j$ satisfies $j\ge k_i+c_i$ and $j-1\ge1$. Its earlier partner $s$ contributes $b^{j-1}$ to $C(T_i,T_s)$. Thus $b^{k_i+c_i}\le b C(T_i,T_s)$, proving \eqref{tuple}.

\subsection{Summation}
Assign each point of $U$ to its first covering block $B$, with assigned set $U_B$ of length $W_B$. For $T\in B$ put
\[
 \omega_T=W_B\mu_B(T)/L_T ,
\]
where $\mu_B$ is supplied by Lemma~\ref{block}. These weights satisfy $\sum_T\omega_T L_T=|U|$. For any fixed map $S$ with specified coordinate,
\begin{equation}\label{charge}
 \sum_T\omega_T C(T,S)\lesssim1 .
\end{equation}
A contribution forces $\min(L_T,L_S)>(15/16)\max(L_T,L_S)$, so $15L_S/32<D\le16L_S/15$. Also $|u_T-u_S|/D\le(2/15)r_h$ at a contributing level $h$. Only boundedly many blocks of the same coordinate can occur. A contributing term at level $h$ forces normalized distance less than $r_h/2$ from the normalized parameters of $S$, possibly outside the block. Use \eqref{ball} and $W_B/D\le V$.

This is the bound needed for the sum over partners of the last omitted multiplier. In the next model we keep the common scale and position restrictions of each block.

\section{The exact logarithmic boundary on the line}\label{logline}

Write $L_+(t)=1+\log^+t$ with $L_+(0)=1$. In this section the exponent is fixed and the basis is invariant under all translations and positive dilations.

\begin{theorem}[Logarithmic halos on the line]\label{endpoint}
For $\beta>0$ the following assertions are equivalent.
\begin{enumerate}
\item There exists an invariant density basis on the line with halo comparable to $tL_+(t)^\beta$ for $t>1$.
\item There is such a basis of finite unions of bounded open intervals for which a compactly supported $f\ge0$ satisfies
\[
 \int fL_+(f)^\beta<\infty,\qquad
 \oD_\B f(x)=\infty\quad\text{for every }x\in[0,1].
\]
\item $\beta\ge1$.
\end{enumerate}
At $\beta=0$ every basis with the stated halo bound differentiates $L^1$. For $\beta<0$ even the upper bound is impossible since $\Phi_\B(t)\ge t$.
\end{theorem}

The obstruction below uses random copies of a single thin set. The construction for $\beta\ge1$ uses several prototypes at each stage. The relative masses on the same small sets vary from row to row. A single indicator threshold requires close control of only one of these sets. A function using all the corresponding heights gains a harmonic sum.

\subsection{A necessary lower bound}
\begin{proposition}\label{poisson}
If $\sup_{G\in\B}\diam(G)/|G|=\infty$ for an invariant density basis on the line, then
\[
 \frac{\Phi_\B(t)}t\gtrsim\frac{\log t}{\log\log t}
 \qquad(t\text{ sufficiently large}).
\]
\end{proposition}
\begin{proof}
Take normalized $G\subset(0,1)$ with $\inf G=0$, $\sup G=1$ and $\delta=|G|\to0$. The normalized masses of intervals of length at most $r$ tend to zero as $r\downarrow0$, uniformly over these shapes. Otherwise some such intervals carry fraction $\eta>0$. Dilation about the midpoint by factors in $(1/2,1)$ keeps that fraction inside the interval while points near a far endpoint sweep length approaching at least $1/4$. This contradicts finiteness of $\Phi_\B(2/\eta)$.

Independently sample $m=\lfloor 16/(3\delta)\rfloor$ copies $R_i=u_i+s_iG$ with independent uniform $u_i\in[0,8]$, $s_i\in[1,2]$. On $[2,8]$ each point is hit with probability $p=3\delta/16$. Two points in $[2,8]$ at distance $d>0$ are hit together with probability
\[
 q(d)=\tfrac18\int_1^2 s\,|G\cap(G+d/s)|\,ds\le C\delta^2/d ,
\]
by substitution and the integral of the autocorrelation. For fixed $k\ge2$ put
$E=\{x\in[2,8]:\sum_i\ind_{R_i}(x)\ge k\}$ and let $a_j=\Prob\{\operatorname{Poisson}(1)\ge j\}$. Then $\E|E|\to 6a_k$.

Condition on $(u_i,s_i)$ with $2\le u_i\le6$. Then $R_i\subset[2,8]$. The mean of $Z_i=\av_{R_i}\ind_E$ is $\Prob\{\operatorname{Bin}(m-1,p)\ge k-1\}$, which tends to $a_{k-1}$ since $p\to0$ and $mp\to1$. Its conditional variance tends to zero uniformly in such copies. Indeed for $d\ge\sqrt\delta$ the total variation distance of the pair of hit bits of another copy from two independent bits is $2|q(d)-p^2|$. For $m-1$ independent copies the distance is at most the sum of these bounds, hence $O(\sqrt\delta)$. This bounds the covariance of the two threshold events. Closer pairs have vanishing normalized product measure by uniform nonconcentration. Integrating proves the assertion.

The expected sum of lengths of these interior copies with $Z_i\le a_{k-1}/2$ is therefore $o(1)$, since $m\delta=O(1)$. All copies meeting $[4,6]$ have interior translations. The expected covered length there tends to $2(1-e^{-1})$. Apply the halo inequality to $E$ in each realization and take expectations. It follows that
\[
 \Phi_\B(t_k)\gtrsim 1/a_k,\qquad t_k=2/a_{k-1}.
\]
Here the constants are independent of $k$ since the limit in $\delta$ was taken first. Now $k a_k\le a_{k-1}$, and $\log t_{k+1}\asymp k\log k$ by the Poisson series. Monotonicity of $\Phi(t)/t$ by thinning gives the assertion between consecutive $t_k$.
\end{proof}

The halo facts used here, including monotonicity by thinning, are proved at the beginning of Appendix~\ref{sharpboundary}. The proposition excludes $0<\beta<1$ because $(\log t)^\beta=o(\log t/\log\log t)$. If the ratios of diameter to length are bounded, enclosing intervals give the weak $(1,1)$ estimate. Conversely, unbounded ratios exclude a linear upper halo bound by the proposition. In the bounded-ratio case the weak $(1,1)$ interval inequality bounds the maximal operator on the line. For $f\in L^1$ and $g$ continuous of compact support the upper differentiation error is at most $M_\B(f-g)+|f-g|$. At each positive threshold the exceptional measure therefore tends to zero as $\|f-g\|_1\to0$, which proves the linear assertion. We now give the construction for $\beta\ge1$.
\subsection{Several prototypes at each stage}\label{stage}
Fix $\beta\ge1$ and keep $b=3/2$. We construct two countable families separately. In the first, let $N$ increase through powers of two starting at two, one value per stage. Use $N$ rows $1\le i\le N$ and $N$ columns $1\le j\le N$. Put $D=\lceil\log_b N\rceil$ and take large integer lengths $\ell_j$, in increasing order across all columns and stages of this family. They can be chosen successively so that
\begin{equation}\label{gaps}
 \ell_j\ge100,\qquad N\ell_j^\beta\le b^{\ell_j/12},\qquad
 \ell_{\rm next}>4N^{1/\beta}\ell_j .
\end{equation}
In the last inequality $N$ belongs to the earlier column. Increase the lengths as needed so $\ell_j^\beta\ge b^{D+2}$ and $\ell_{\rm next}\ge 2\ell_j$. The second family has $N=1$, $D=0$ at every stage and one column of length $2^k$ per stage, for all sufficiently large $k$. Only the gap condition between columns is waived in this second family.

Within a stage set
\[
 d_{ij}=1+((i-j)\bmod N),\qquad
 a_{ij}=\left\lfloor\log_b\frac{N\ell_j^\beta}{d_{ij}}\right\rfloor,\qquad
 M=1+\max_{i,j}a_{ij},\quad B=b^M .
\]
Thus $a_{ij}>D$ and each row and column of $(d_{ij})$ is a permutation of $1,\ldots,N$. Stage indices are suppressed.

Use a sequence of successively finer nested dyadic grids on $(0,1)$ and fresh paired masks as in Appendix~\ref{random}. A mask also denotes its set of ones. Use the following order, completing one stage before the next.
\begin{enumerate}
\item For $1\le h\le D$ choose a common mask $S_h$ and then the private masks $X_{i,h}$ for all rows in order.
\item For each column in order choose $\ell_j$ common masks $Y_{j,l}$, $1\le l\le\ell_j$.
\item For $D<h\le M$ choose the private masks $X_{i,h}$ for all rows in order.
\end{enumerate}
Write $S=\bigcap_{h\le D}S_h$, $Y_j=\bigcap_lY_{j,l}$, $E_j=S\cap Y_j$, $X_{i,>a}=\bigcap_{a<h\le M}X_{i,h}$, $P_i=\bigcap_{h\le D} X_{i,h}$. Empty intersections are the unit interval. Use the prototypes
\begin{equation}\label{rows}
 G_i=X_{i,>0}\ \cup\ \bigcup_{j=1}^N(E_j\cap X_{i,>a_{ij}}).
\end{equation}
Throughout, unions and intersections are taken using open cell interiors, with grid boundaries immaterial to integrals. For a lower bound we always use points in open surviving cells.

\paragraph{Mesh requirements.}
Number the mask steps globally by $p=1,2,\ldots$ within each family. Make each mesh less than $1/1000$ of the preceding mesh, starting from one. In each immediate parent require the raw fraction $b^{-1}(1\pm 2^{-p-4})$. It follows by conditioning successively on cells that any subsequence of $k$ masks occupies a fraction comparable to $b^{-k}$ in every cell of an earlier grid, with absolute constants. In particular
\begin{equation}\label{rowmass}
 |E_j|\asymp b^{-D-\ell_j},\qquad
 B|G_i|\asymp1,\qquad
 B|E_j\cap X_{i,>a_{ij}}|\asymp b^{a_{ij}} |E_j|,\qquad
 |\textstyle\bigcup_i P_i|\gtrsim1 .
\end{equation}
For the second bound use $\sum_j b^{a_{ij}}|E_j|\lesssim\sum_j\ell_j^\beta b^{-\ell_j}\lesssim1$. For the last use $|P_i|\asymp b^{-D}$ and $|P_i\cap P_{i'}|\lesssim b^{-2D}$ for $i\ne i'$, then Cauchy--Schwarz.

For row $i$ let $\rho_{i,h}$ be its private mesh at $h$, with $\rho_{i,0}=1$. Before the stage fix a sufficiently small $\lambda>0$ as specified below. Put $\rho_*=\min_i\rho_{i,D}$. At a private step $h$ impose the product test of Section~\ref{products} for active maps with separations at least $\lambda\rho_{i,h-1}/16$. At a column step impose it with separation $\lambda\rho_*/16$. The permitted order at all these steps is $n_*=\lceil 10B\rceil$. If the immediately preceding global mesh is $\sigma_p$, require a discrepancy at most
\begin{equation}\label{newdisc}
 2^{-p} L_* \sigma_p
\end{equation}
in the product integral when all kept multipliers $bX$ or $bY$ of this step are removed, with $L_*$ the largest active scale. Factors consist of a transformed unit interval indicator times any subset of earlier normalized masks on that map. This holds by exactly the raw interval test \eqref{raw} with tolerance $2^{-p}\sigma_p/(K_p b^{p n_*})$, where $K_p=1+2n_*+2n_*\sum_{q<p}(1+\rho_q^{-1})$ bounds the number of constant pieces and $\rho_q$ is the global mesh at step $q$. Both the separation and tolerance are fixed before choosing the next mesh. Indeed at step $p$ any one slot uses at most $p-1$ earlier multipliers. The earlier product is therefore bounded by $b^{p n_*}$ and has at most $K_p$ constant pieces on the normalized interval. The proof of \eqref{raw} applies for any fixed positive separation, since the exceptional length for a pair is bounded by a constant times the new mesh divided by the separation. Thus the tests allow arbitrary interleaving of rows and columns.

\subsection{One set of weights per list}\label{rowweights}
Use the blocks of Appendix~\ref{moments} separately for each stage and row, writing $D_0$ for the dyadic scale of a block to distinguish it from $D$. For each row we claim Lemma~\ref{block} for the whole set $G_i$ with radii $r_h=\lambda\rho_{i,h}$, $\tau=(\sum_{h=0}^M b^h)^{-1}$. All constants are uniform in the stage. We give the stopping details because the new pieces in \eqref{rows} skip some of the private tests.

For the same list of at most $K=\lceil1/\tau\rceil$ maps in normalized coordinates run the following separate stopped processes, using the rule of Section~\ref{stop}. The initial weight per eligible map is indicated in parentheses.
\begin{enumerate}
\item Use all private steps on $(0,1)$ ($A_0\tau$).
\item Use the first $D$ common steps $S_h$ on $(0,1)$ ($A_0\tau$), omitting this process if $D=0$.
\item For each $j$, start on $E_j$ ($A_0 b^{a_{ij}}\tau$) and use the private steps $h>a_{ij}$.
\end{enumerate}
Here $A_0=2000$. At each used step impose \eqref{stopped} with error $\tau/((N+2)M)$ for each process. These finitely many conditions are feasible jointly with balance and \eqref{newdisc}. At a fresh step, the incoming data of each process are functions only of earlier grids, and each has the same conditional drift and bounded differences as before. Use a union bound over processes, with no need for independence between them. At every step choose a refinement so the conditional probability of any failure at that step is less than $1/2$, uniformly over the finitely many earlier choices. Fix a successful array at that step and continue. The sum of the initial integrals for a list of mass $s$ is at most $C s(2+\sum_j b^{a_{ij}}|E_j|)\lesssim s$.

Use the greedy additions of Lemma~\ref{block} for the private radii. Omit strips about all grid endpoints of this stage under all added maps, using width $5\lambda$ times the corresponding mesh in inverse coordinates. For $J_0$ steps in the stage choose $\lambda\le\tau/(100K(J_0+1))$. This is known in advance and bounds the total loss by $\tau$. As before let $s<1/2$ and $s_h$ denote mass in the target parameter ball of radius $r_h$. Then $\sum_{h=1}^M b^h s_h\ge1/2$.

On the private part of \eqref{rows} the first process stops as before. On the piece of column $j$, put $a=a_{ij}$. At least one of the sums over $h\le D$, $D<h\le a$, $a<h\le M$ is at least $1/6$. In the first case the common process stops by reciprocal summation, because the mesh of $S_h$ precedes $\rho_{i,h}$ and every neighboring addition counted at $h$ shares its successful decisions through $h$. In the second case $3b^a s_{D+1}\ge1/6$. All these neighbors agree on $E_j$ since its grids precede $\rho_{i,D+1}$, so the column process stops initially. In the last case the same process stops by reciprocal summation over $h>a$. Indeed its incoming weight in the target cell at $h$ is at least $A_0 b^{h-1}s_h$ times the previous product of boosts. Summing as in Lemma~\ref{block} gives a lower bound $\kappa A_0/(6b(1+\kappa))>1$ for the reciprocal decrease in either summation case. Let $V$ be the normalized union length and write $V_{\mathrm{fin}}^{(l)}$ for the final recorded function of process $l$. Every point of this union off the strips contributes $7/8$ in at least one process. There are at most $(N+2)M$ live or stopped steps across the processes, so
\[
 \tfrac78(V-\tau)\le\sum_l\int V_{\mathrm{fin}}^{(l)}
 \le Cs+\tau .
\]
Since $s\ge\tau$ for a nonempty block, this gives $V\lesssim s$ when $s<1/2$. For $s\ge1/2$ use $V\le3$. The restriction to atoms of potential at most six in Lemma~\ref{block} now gives \eqref{ball} for the whole row.

Assign the union $U$ of a finite list to its first covering blocks. Use precisely the weights $\omega_T$ of Appendix~\ref{moments}. Thus $\sum_T\omega_T L_T=|U|$ and
\begin{equation}\label{rowcharge}
 \sum_T\omega_T C(T,T')\lesssim1,\qquad
 C(T,T')=\sum_{h=1}^{M}b^h\ind_{\{d(T,T')<\lambda\rho_{i,h}/16\}}
\end{equation}
for maps in the same row and stage, with $C(T,T')=0$ otherwise. This is \eqref{charge}, since a contributing block has boundedly many possible scale and translation indices for a fixed $T'$.

\subsection{Moment bounds after selection}\label{pruned}
All lists below are finite and taken from one family at a time. Starting with the weights of \eqref{rowcharge}, we may discard maps of total weight $\sum\omega_T L_T\le |U|/2$, without renormalizing. Write $I_T=T(0,1)$ and let $J_T$ have the same center and length $20L_T$. If $H\ge0$ and $\int H\le K_1|U|$ with $K_1>0$, we may impose
\begin{equation}\label{pruning}
 \av_{J_T} H\le C_\eps K_1
\end{equation}
at a loss of at most $\eps |U|$ in weight. Indeed $J_T$ contains the whole assigned set of its block. The union of the assigned sets of blocks with even one bad map lies in the corresponding interval maximal level set. These sets are disjoint and their lengths are the total weights of their blocks. This proves \eqref{pruning}. We use at most three such tests together. All test functions are formed with the original weights before any maps are discarded. Each resulting moment estimate persists on a smaller selection by nonnegativity.

Here is a common rule for expanding moments. Take an integer $3\le n\le n_*$ in every participating stage. In each tuple place a map of smallest scale first at cost at most $n$, set $r=L_1$, $J=J_{T_1}$, and consider only products of positive integral. In each position consider a subsequence of the paired masks, in mesh order, with normalized multipliers $bX$ or $bY$. Let $k$ be the index in this subsequence of the first mesh with transformed length $<r/128$, or its full length if there is no crossing. Bound the first $k$ multipliers by $b$ each, keeping the transformed unit interval in every slot. For the unnormalized interval times the product of all normalized multipliers, denoted by $F_T$, the proof of \eqref{local} gives
\begin{equation}\label{prefix}
 b^k\lesssim\av_J F_T .
\end{equation}
Indeed the common point has distance at least $r$ to the ends of $J$. At a crossing use the preceding surviving cell, or the whole transformed unit interval at the first step. The children are still paired within this parent even when some intervening grids were skipped, since it is a union up to endpoints of complete immediate parents. Complete pairs in a subinterval of length $r/2$ and balance on the chosen subsequent steps give the estimate when the parent has length at least $r$. A shorter parent lies in $J$ and can be used in its entirety by balance. In the absence of a crossing the last cell has length at least $r/128$. For the first map $k=1$ whenever its sequence is nonempty.

For any further multipliers retained for integration, always enforce the separation of \eqref{newdisc} within each step. All other multipliers are bounded by $b$ and extracted. Reverse deletion of the kept multipliers then costs at most $2r$ for the remaining integral. Indeed the immediately preceding global mesh times the active scale is below $r/128$, since each active slot is past a crossing. The errors in \eqref{newdisc} sum to at most $r/128$ and the bare intersection has length at most $r$. This calculation is performed before restoring extracted constants, including any scalar attached to a slot.

\begin{lemma}[Private masks]\label{private}
Take an integer $3\le n\le \min_T n_*(T)$, where $n_*(T)$ is the order in the stage of $T$. Fix a common integer $0\le a<M$ in all participating stages and put $f_T=B\ind_{T X_{i,>a}}$, with $B,i$ from the map's own stage and row. There is a selection of at least half the weight for which
\[
 \left\|\sum_{\rm selected}\omega_T f_T\right\|_n
 \lesssim (b^a+n)|U|^{1/n}.
\]
\end{lemma}
\begin{proof}
Prune by \eqref{pruning} for $H=\sum\omega_T f_T$ with $K_1=C b^a$ by balance. Apply the common rule to the masks after $a$, using scalar $b^a$. At each private step after a slot's crossing, visit positions in tuple order. Omit a multiplier when too close to a previously kept map at that step. If a slot has $c\ge1$ omissions, the last is at a private level $h\ge a+k+c$. Its earlier partner contributes $b^{h-1}$ in \eqref{rowcharge}. Thus all extracted constants in this slot cost at most $b$ times that charge. With no omissions the price is at most $C\av_J f_T$ by \eqref{prefix}. The first slot costs $b^{a+1}$. Sum in reverse slot order, using $\av_J H\lesssim b^a$ and \eqref{rowcharge}. The integral of the $n$th power is bounded by
\[
 n C^n b^a |U| (b^a+n)^{n-1},
\]
as desired.
\end{proof}

\begin{lemma}[One common column]\label{column}
Fix one stage, an integer $3\le n\le n_*$ and one column $j$. Put $\ell=\ell_j$, $a_i=a_{ij}$, and allow arbitrary rows and maps of this stage. For
\[
 f_T=B\ind_{T(Y_j\cap X_{i,>a_i})}
\]
there is a selection of at least half the weight with
\begin{equation}\label{coldisplay}
 \left\|\sum_{\rm selected}\omega_T f_T\right\|_n
 \lesssim_\beta (n+\ell^\beta+n\ell^{\beta-1}) |U|^{1/n}.
\end{equation}
The common mask $S$ can be dropped in this upper estimate.
\end{lemma}
\begin{proof}
\emph{Selecting ranks.}
For each dyadic scale and translation block, combine the rows in the same normalized parameter coordinates. Subdivide the parameter rectangle into half-open squares of side $\lambda\rho_*/4$ using a fixed grid, clipping at the boundary. Within each square the weight $\sum\omega_T$ of any one row is at most $C_0/N$. Indeed for $D>0$ the square is contained in a ball of radius $r_D/2$ for that row, so use \eqref{ball}, $W_{\rm block}/D_0\le V$ and $b^D\ge N$. For $D=0$ the assertion follows from $V\le3$. Let $m$ be the sum over all rows of the weights $\omega_T$ in the square. For $m>0$ discard only the entries in that square whose row satisfies
\[
 d_{ij}<c N m .
\]
At most $cNm$ ranks are discarded. They carry at most $C_0 cm$ of this mass, so the loss in $\sum\omega_T L_T$ is at most $2C_0 c|U|$. Choose $c$ to make this at most $|U|/8$. For each retained entry $b^{a_i}\le N\ell^\beta/d_{ij}\le\ell^\beta/(cm)$. Hence the sum of $\omega_T b^{a_i}$ in the square is at most $\ell^\beta/c$. Since the relevant scales are comparable, a neighborhood $d(T,T')<\lambda\rho_*/16$ meets only boundedly many such squares across boundedly many blocks, as in \eqref{charge}. Thus for every fixed $T'$,
\begin{equation}\label{rank}
 \sum_{\rm selected:\, d(T,T')<\lambda\rho_*/16}\omega_T b^{a_i}\lesssim \ell^\beta .
\end{equation}
This selection is made for one column only. A row discarded in one square can still occur in any other square.

Prune also by \eqref{pruning} with loss at most $|U|/8$ each for the original sums
\[
 H=\sum_T\omega_T f_T,\quad H_0=\sum_T\omega_T\ind_{I_T},\qquad
 K_1=C N\ell^\beta b^{-\ell}\ \text{and}\ 1,\ \text{respectively}.
\]
The first bound follows by balance, even without $S$. These further deletions preserve \eqref{rank}.

\emph{Estimating a tuple.}
Use the common rule with the $\ell$ column masks followed by the private masks after $a_i$. Thus $f_T=b^{a_i-\ell}F_T$. Decide the private omissions first by the rule of Lemma~\ref{private}. Classify every slot as follows.
\begin{enumerate}
\item If it has $c'\ge1$ private omissions, extract all its column multipliers as well. Its total scalar is at most
$b^{a_i+(k-\ell)_++c'}$. The last omitted private step is at level $h\ge a_i+(k-\ell)_++c'$. Since $a_i\ge1$, its partner pays the whole scalar up to a factor $b$ by \eqref{rowcharge}. Keep the previously accepted private multipliers for reverse deletion.
\item If it has no private omission and $k\ge\ell/2$, extract all column multipliers. The scalar $b^{a_i+(k-\ell)_+}$ is at most $C b^{\ell/2}\av_J f_T$ by \eqref{prefix}.
\item For the other slots, in tuple order, choose a representative unless an earlier representative has distance less than $\lambda\rho_*/16$. A representative keeps all the column multipliers after its crossing. Its scalar is $b^{a_i+k-\ell}\le b^{-\ell/3}$ by \eqref{gaps} and $k<\ell/2$. A slot close to a representative extracts all its column multipliers and costs $b^{a_i}$.
\end{enumerate}
The first slot is a representative since its first crossing is at $k=1<\ell/2$ and it has no preceding partner. Classifying slots after the private omissions is legitimate because the later extraction of column factors leaves the kept private positions unchanged. At any private step the separation test refers only to those positions. Only representatives keep column multipliers, and they are separated even across rows. All kept private multipliers satisfy their own separation conditions. Thus the reverse deletion rule applies to the entire tuple.

\emph{Summation.}
Fix the pattern of the four types (private omission, large $k$, representative, or close to a representative), with $R$ representatives. Sum from the last slot back towards the first. A private omission costs $O(n)$ after summation over all possible earlier partners. A large $k$ costs at most $C b^{\ell/2}\av_J H\lesssim1$. A representative after the first costs at most $C b^{-\ell/3}\av_J H_0$ since $|I_T|\ge r$ and $I_T$ meets $I_{T_1}$, giving $\av_J\ind_{I_T}\ge1/20$. The last type costs $O(R\ell^\beta)$ by \eqref{rank} summed over the preceding representatives. For clarity, in a slot $s>1$ with a private omission the pointwise scalar bound is $b\sum_{u<s}C(T_s,T_u)$. For a slot close to a representative it is
\[
 b^{a_{i_s}}\sum_{\substack{u<s\\u\ {\rm representative}}}
    \ind_{\{d(T_s,T_u)<\lambda\rho_*/16\}},
\]
where $i_s$ is its row. These bounds and the two local average bounds depend only on the tuple through slot $s$. Apply them on tuples with positive integral first. One can then enlarge each backwards sum to all selected maps in that slot, since the bounds are nonnegative and contain all necessary partner or local average factors. The first slot contributes $\sum\omega_T L_T b^{-\ell/3}\le |U|b^{-\ell/3}$, including the length factor from reverse deletion. There are at most $4^n$ patterns, so the moment is at most
\[
 n C^n |U|\max_{1\le R\le n}
 b^{-\ell R/3}(1+n+R\ell^\beta)^{n-R}.
\]
After taking roots, $n^{1/n}\le2$ and the only term requiring optimization satisfies
\[
 R\ell^\beta b^{-\ell R/(3n)}\le \frac{3}{e\log b}\,n\ell^{\beta-1}.
\]
This proves \eqref{coldisplay} with constants independent of $N,\ell,n$ and the finite list.
\end{proof}

\subsection{Proof of the logarithmic halo bound}
Take the union of the full orbits of the prototypes in the two families. We estimate the two maximal operators separately and add their halo bounds. Every product expansion, selection and application of reverse deletion uses a single family's global grid order. Fix $t>1$. Write $L=1+\log_b t$, $a=\lfloor\log_b L^\beta\rfloor$ and $n=\lceil L\rceil+2$. For stages with $B\le 10b(2L)^\beta$ compare directly with enclosing intervals. By \eqref{rowmass} the union of all their active copies on a given indicator $\ind_E$ has length at most $C_\beta tL^\beta|E|$, using the interval weak $(1,1)$ estimate just once. On every remaining stage $M>a$ and $n\le n_*$. The use of $\beta\ge1$ here ensures that the required orders were imposed in advance.

For a map $T$ of a remaining row, activity implies
\[
 \frac{B}{L_T}\int_{TG_i}\ind_E>c_0/t
\]
for a fixed $c_0>0$ independent of the stage. Columns with $\ell_j>2L$ together contribute at most $C\sum_{\ell_j>2L}\ell_j^\beta b^{-\ell_j}<c_0/(2t)$ by \eqref{rowmass}, increasing the first permitted length if necessary. Indeed, writing $\ell_{\min}$ for the first permitted length, each summand is at most $b^{-11\ell_j/12}\le b^{-\ell_j/2}b^{-5\ell_j/12}$ by \eqref{gaps}. Here $b^{-\ell_j/2}<b^{-L}$, and the sum of $b^{-5\ell_j/12}$ is uniformly small for large $\ell_{\min}$ since the lengths are distinct integers. All pieces with $a_{ij}\le a$, together with the private part of the row, lie in the \emph{single} set $X_{i,>a}$. In the first family there is at most one column, over all stages, with both $\ell_j\le2L$ and $\max_i a_{ij}>a$. If a later length is also at most $2L$, \eqref{gaps} gives $N\ell_j^\beta\le L^\beta$ for the earlier column. In the second family every stage with $\ell_1\le2L$ has already been covered by interval comparison.

Separate the remaining maps of the exceptional stage, if present, from those of all other stages. This split depends only on the threshold and the stage labels. For either sublist compute the weights on its \emph{original output union} $U$ of copies of $G_i$. Use the private majorant of Lemma~\ref{private} on every map. On the exceptional stage add the column majorant of Lemma~\ref{column}. Denote the resulting function by $f_T$. Every active map now satisfies
\[
 L_T^{-1}\int_E f_T>c_0/(2t).
\]
Use a single selection on each sublist. Allow $|U|/8$ loss for the private pruning. On the exceptional stage allow another $|U|/8$ for each of the rank deletion and the two column pruning tests. The intersection retains at least half the weight. Both bounds hold there by nonnegativity, and $\ell\le2L$, $\beta\ge1$ imply $n+\ell^\beta+n\ell^{\beta-1}\lesssim_\beta L^\beta$, also at $\beta=1$. For a finite active list, H\"older gives
\[
 \frac{c_0|U|}{4t}\le\int_E\sum_{\rm selected}\omega_T f_T
 \le C_\beta L^\beta |U|^{1/n}|E|^{1-1/n}.
\]
Thus $|U|\lesssim_\beta t L^\beta|E|$ because $(tL^\beta)^{1/(n-1)}$ is bounded. Finite exhaustion proves the upper bound. This implies density by approximating the indicator of a bounded set in measure by indicators of finite unions of boxes. Away from the symmetric difference and the finitely many boundaries, a differentiation error greater than $\epsilon$ forces the maximal function of the difference indicator to exceed $\epsilon$. The halo estimate makes the exceptional measure arbitrarily small. Localization removes the boundedness constraint. The selection in \eqref{rank} depends on the threshold. A single set of weights valid at every threshold would be stronger.

\subsection{The matching lower bound and divergence}
Let $\rho$ be the mesh at the end of all column steps of the stage and $E_j^+$ the open $\rho$-neighborhood of $E_j$. Then $|E_j^+|\le3|E_j|$. For every $x\in P_i$ there is $z\in X_{i,>0}$ within $\rho$ of $x$, by balance in a cell of this grid contained in $P_i$ (use its closure at an endpoint). Thus $x-z+G_i$ contains $x$ and the translated column pieces lie inside $E_j^+$ simultaneously.

In the second family $P_1=(0,1)$, $|E_1|\asymp b^{-\ell_1}$ and $b^{a_{11}}\asymp\ell_1^\beta$. Testing on $E_1^+$ with $\ell_1=2^k$ gives
\[
 \Phi(t_k)\gtrsim b^{2^k},\qquad t_k=C b^{2^k}/(2^k)^\beta
\]
for sufficiently large fixed $C$. The ratio $\Phi(t_k)/t_k$ is at least a constant times $(2^k)^\beta$. For $t_k\le t<t_{k+1}$ use monotonicity of the ratio and $\log t_{k+1}\lesssim 2^k$. This gives the full lower bound, using $\Phi(t)\ge t$ on the initial bounded range.

In the first family set
\[
 g_N=\sum_{j=1}^N h_j\ind_{E_j^+},\qquad
 h_j=(N\ell_j^\beta |E_j|)^{-1},\qquad
 A(t)=tL_+(t)^\beta .
\]
The heights at least double successively by taking the gaps sufficiently large, and $L_+(h_j)\lesssim_\beta\ell_j$ by \eqref{rowmass}. Thus $g_N$ is at most twice its largest contributing height at each point, so
\[
 \int A(g_N)\lesssim_\beta\sum_j |E_j| h_j \ell_j^\beta=1 .
\]
On the other hand, through every $x\in P_i$ the copy just chosen satisfies
\begin{equation}\label{harmonicrows}
 \av_{x-z+G_i}g_N\gtrsim
 \sum_j h_j b^{a_{ij}}|E_j|\gtrsim\sum_{j=1}^N\frac1{d_{ij}}
 =\sum_{j=1}^N\frac1j .
\end{equation}
The use of a sum in $g_N$ makes this lower estimate valid even on overlapping pieces. By \eqref{rowmass} the output $\bigcup_iP_i$ has uniformly positive length.

For each integer $q\ge1$ use $O(q+1)$ translations in $[-1,1]$ to miss length below $2^{-q}$ in the unit interval. A translate averaged over this shift interval covers each point of the unit interval with probability at least $|\bigcup_i P_i|/2$. Averaging successively over shifts reduces the uncovered measure by a fixed factor at each step. Multiply $g_N$ by $Cq/\log N\le1$ to obtain averages above $q$. Take the maximum of the translated functions. Tile the unit interval with a fine uniform partition and transport the whole pattern to every tile, keeping the portions outside each tile. The maximum on the covered portion has witnessing diameters below $1/q$ and cost $O_\beta((q+1)q/\log N)$ by $A(\theta t)\le\theta A(t)$ for $0\le\theta\le1$. Choose $N=N(q)$ sufficiently large for summability. The supremum over $q$ has bounded support and infinite upper derivative except possibly on the null set missed infinitely often. Take also the maximum with $q$ times indicators of bounded open neighborhoods of this null set inside $(-1,2)$ with costs below $2^{-q}$. Null modifications of infinite values do not affect averages. This proves Theorem~\ref{endpoint}.
\begin{corollary}[Dimensional lifting at the logarithmic endpoint]\label{loglift}
For each $\beta\ge1$ the examples in Theorem~\ref{endpoint} extend to every finite dimension $d$ with the same halo order and infinite upper derivative throughout the unit cube. Use the orbits of $G_i\times(0,1)^{d-1}$.
\end{corollary}
\begin{proof}
The lower tests on $E_1^+$ use horizontal translates at scale one, so taking the product of the input and each translated region with $(0,1)^{d-1}$ preserves the output-to-input ratio. For divergence extend the witness constantly on $(-1,2)^{d-1}$ and by zero outside that transverse box. Center the transverse cube at the observer, with side equal to the horizontal scale. The witnessing scales tend to zero by the tiling construction and by the choice of arbitrarily small copies on the exceptional set. For the upper estimate the scale is shared. The transverse scale enters the local comparisons as follows.

Group translations in $D_0(k+[0,1)^d)$, $k\in\mathbb Z^d$, using the same rows and dyadic scales. Project each block onto the first-coordinate maps and apply the block measure there, choosing one lift in the block per projected map. The assigned block volume $W$ satisfies $W/D_0^d\le 3^{d-1}V$ by the transverse enclosure, where $V$ is the normalized line union length. With weights $W\mu(T)/L_T^d$ the total weighted volume is $|U|$. Compute $d(T,T^\prime)$ using only the first-coordinate maps. In \eqref{rowcharge} and \eqref{rank} restrict the sums to maps whose transverse cubes meet that of $T'$. At comparable scales this introduces only boundedly many transverse blocks. Use the same first-coordinate parameter squares within each full translation block before separating rows. The rank deletion costs at most $2^d C_{0,d}c|U|$, so fix $c$ accordingly.

For \eqref{pruning} use cubes of side $20L_T$ centered on the enclosing cubes. Each slot function is the corresponding line function times its transverse indicator. A positive product has transverse intersection of volume at most $r^{d-1}$, which replaces the first factor $r$ by $r^d$. The transverse overlap of each slot with the enlarged first cube has volume at least $r^{d-1}$ since the side lengths are at least $r$ and the original cubes meet. Thus the local lower bounds \eqref{prefix} and $\av_J\ind_{I_T}\gtrsim_d1$ hold with dimensional constants. Retain the transverse intersection restrictions in the charges when summing backwards. Both moment estimates and the proof of the upper halo bound now apply with cube comparison.
\end{proof}

\begin{corollary}[Prescribing growth above the logarithmic boundary]\label{generalF}
Let $A(t)=t$ up to one and suppose $A(t)/t$ is nondecreasing for $t>0$, $A(2t)\le C A(t)$ and $A(t)\gtrsim t(1+\log t)$ for $t\ge1$. In every positive finite dimension there is an invariant density basis of finite unions of open boxes with $\Phi(t)\asymp A(t)$ and a compactly supported $f\ge0$ of finite native integral with infinite upper derivative throughout the unit cube. In particular, for every $0<\gamma<1$ this gives the two-sided comparison
\[
 \Phi(t)\asymp t\exp((\log t)^\gamma),\qquad t>1 .
\]
\end{corollary}
\begin{proof}
The following conditions on $x$ replace \eqref{gaps} and the additional spacing conditions on the lengths, including the separate choice $\ell=2^k$ in the second family. Write
$F(x)=A(b^{x-1})/b^{x-1}$ for $x\ge1$. Then $F$ is nondecreasing, $F(x)\gtrsim x$ and $F(x+1)\lesssim F(x)$. For a column choose a large integer $x$, set
\[
 \ell=x+\lceil\log_b F(x)\rceil,\qquad
 a_i=\left\lfloor\log_b(NF(x)/d_{ij})\right\rfloor .
\]
In the first family take $x$ successively so large that $N\le b^{x/12}$, $F(x)\ge b^{D+2}$ and $F(x_{\rm next})>N F(x)$, with $N$ from the earlier column in the last condition. Require also
\[
 \frac{F(x)}x\le 2\inf_{\substack{m\ge x\\m\in\N}}\frac{F(m)}m .
\]
Indeed on any sufficiently remote integer tail choose a term within twice its positive infimum. Discarding the preceding part of the tail can only increase the infimum. The gaps in $x$ may thus be arbitrarily large. In the second family take one column per stage with $x$ running through all sufficiently large integers, without the infimum requirement. The lengths in this family need not double. Here $b^{-D}\asymp 1/N$ and $b^\ell\asymp b^x F(x)$, so $b^{a_i}|E_j|\lesssim b^{-x}/d_{ij}$. The sum in a fixed row is bounded by a geometric series over distinct integers $x$. This gives the same stopping and mass bounds without a bound on $\ell/x$ in the stopping argument.

For the common column use $F(x)$ in place of $\ell^\beta$ in \eqref{rank} and split the slots at $k=x/2$ in place of $\ell/2$. Prune the sum $H$ with $K_1=C N F(x)b^{-\ell}$ by balance. The large-$k$ factor is bounded by $C b^{\ell-x/2}\av_J f_T$. After pruning this costs at most $C N F(x)b^{-x/2}\lesssim F(x)$. For $k<x/2$ the representative scalar $b^{a_i+k-\ell}$ is at most $N b^{-x/2}\le b^{-x/3}$. The preceding moment proof therefore gives a bound
\[
 C\big(n+F(x)+n F(x)/x\big)|U|^{1/n}
\]
by maximizing $b^{-xR/(3n)}(n+(1+R)F(x))$.

For $L=1+\log_b t$ discard columns with $x>L+C_0$, using their summable relative mass bound $C b^{-x}$ and a sufficiently large fixed $C_0$. Take $a=\lfloor\log_b F(L+C_0)\rfloor$. Stages with $B\le C_2 F(L+C_0)$ are controlled by interval comparison, with $C_2\ge b$ large enough to ensure the remaining stages admit order $n=\lceil L\rceil+2$. At most one column of the first family still requires the column estimate by the gap condition, and none of the second family does. For this column $F(x)\le F(L+C_0)\lesssim F(L)$. If $n\ge x$, the infimum condition gives $nF(x)/x\le2F(n)\lesssim F(L)$ because $n\le L+3$. If $n<x$, use $nF(x)/x\le F(x)$. Thus both moment bounds suffice. The factor $(tF(L))^{1/(n-1)}$ is bounded by iterating the unit-step bound on $F$.

The second family gives $\Phi(C_3 b^x)\gtrsim b^\ell\asymp b^x F(x)$. The unit-step bound and monotonicity give comparison at every sufficiently large argument. In the first family use heights $(N F(x)|E_j|)^{-1}\asymp b^x$. They may be taken successively at least twice as large. Each costs $O(1/N)$ by doubling, and \eqref{harmonicrows} holds unchanged. The scaling and maximum argument works for discontinuous $A$ as well. Indeed $A(\theta t)\le\theta A(t)$ for $0\le\theta\le1$. If $u_q$ denotes the maximum used at stage $q$, summability of $\int A(u_q)$ and $A(t)\ge t$ imply $u_q\to0$ almost everywhere. Thus every positive supremum there is an attained maximum and $A(\sup_q u_q)\le\sum_q A(u_q)$ almost everywhere. For dimensional lifting apply the proof of Corollary~\ref{loglift} with the same changes to the column estimate. For the displayed example the three hypotheses follow from monotonicity, subadditivity of $u^\gamma$ on $u\ge0$ and $\exp(u^\gamma)/(1+u)\to\infty$.
\end{proof}

\section{A sharp logarithmic lower bound on the line}\label{sharpboundary}
We remove the loss of $\log\log t$ in Proposition~\ref{poisson}. The argument supplies the estimates on short lists of scales and the conditional concentration argument used in Section~\ref{gammasec}. Here and in the next appendix, invariance includes all translations and positive dilations.

\smallskip\noindent\emph{Two facts about the halo.}
In any dimension $n$, an invariant density basis has finite halo $\Phi$ at every finite argument. To see this, suppose $\Phi(t)=\infty$ for some $t>1$ and put $Q=(0,1)^n$. For each integer $j\ge1$, exhaust the open superlevel set by finite unions of active members to obtain a finite list with union $U$ and input $E\subset U$ satisfying
\[
 \av_R\ind_E>1/t\quad\text{on every listed }R,\qquad
 |E|/|U|<\frac{2^{-j-2}}{2^n j+1}.
\]
The restriction of the input to $U$ preserves all the averages. Use a common homothety and translation to put $U$ in $Q$ with diameter below $1/j$. For any measurable $S\subset Q$, integration over $z\in[-1,1]^n$ gives
\[
  2^{-n}\int_{[-1,1]^n}|S\cap(z+U)|\,dz=2^{-n}|S||U|.
\]
Starting with $S=Q$, choose a translate covering at least this fraction $2^{-n}|U|$ of the current remainder at each step. After $\lceil 2^n j/|U|\rceil$ steps the missed set has measure at most $e^{-j}$, while the union $E_j$ of the corresponding translates of $E$ has measure below $2^{-j-2}$. Almost every point of $Q$ is reached for all sufficiently large $j$ by summability of the missed measures. The set $\bigcup_j E_j$ has measure less than $1/2$ and upper derivative of its indicator at least $1/t$ almost everywhere on $Q$. This contradicts density.

Also $\Phi(t)\ge t$ by testing subsets of a single region of relative measure decreasing to $1/t$. The quotient $\Phi(t)/t$ is nondecreasing on $(1,\infty)$. In fact, given $1<s<t$ and a finite list active for $E$ at $1/s$, take a fraction $s/t$ of $E$ on each atom of the partition of the union by membership in the listed regions. Nonatomicity permits these choices. Every region remains strictly active at $1/t$, and the new input costs at most $(s/t)|E|$. Taking suprema over finite lists and inputs proves the assertion, since every open superlevel set has a countable subcover.

\smallskip\noindent\emph{Concentration on a list of radii.}
We use only the finiteness of the halo at fixed arguments to control local concentration at many radii simultaneously.

\begin{theorem}[The logarithmic alternative]
Let\label{treebound} $\B$ be an invariant density basis on the line. If $\sup_{G\in\B}\diam(G)/|G|=\infty$, then for an absolute constant $c>0$,
\[
 \Phi_\B(t)\ge c\,\frac{t\log t}{\log(2+\Phi_\B(64))}\qquad(t\ge2).
\]
In particular an invariant density basis on the line has either a linear halo up to equivalence or this lower bound. No upper growth assumption is required.
\end{theorem}
\begin{proof}
Write $\Phi=\Phi_\B$. For bounded ratios of diameter to measure, comparison with intervals gives the linear alternative.

We use two applications of a family of random affine maps. First, an estimate for the number of covering copies rules out excessive concentration on too many scales at once. Second, we count pairs of distinct children at each generation to double the gain in the average on a chosen terminal copy. Put
\[
 K=\lceil 10^6\Phi(64)\rceil,\qquad \mu=(2K)^{-1}.
\]
Unsubscripted constants in this proof are absolute. The smallness required of the length of a normalized region may depend on the basis and on the depth.

\smallskip\noindent\emph{Scales.}
Fix an integer $d\ge1$. Normalize a region $G\subset(0,1)$ to have diameter one and take $\delta=|G|\to0$ for this fixed $d$. Write $D_r=D+[-r,r]$ for a parallel set. Number the levels starting at the leaves. Put
\[
 w_i=\delta^{1-i/d}\quad(0\le i\le d),\qquad v=\delta^{1/d},\qquad
 r_0=0,\quad r_d=1/16,\quad |G_{r_i}|=w_i\quad(0<i<d).
\]
These radii exist for small $\delta$. All sufficiently small translates of $G$ have average of $\ind_G$ above $1/2$ and together cover $\overline G$, so $|\overline G|\le\Phi(2)\delta$. The parallel length is continuous for positive radii and tends to $|\overline G|$ at zero. Indeed if $g$ runs through the lengths of the complementary gaps of $\overline G$ in its convex hull, the length for $r>0$ is $|\overline G|+2r+\sum_g\min(g,2r)$. In particular $|G_r|/r$ is nonincreasing. At the root, the two endpoints of the hull give $|G_{r_d}|\ge 4r_d=1/4$. Thus $r_{i-1}/r_i\le4v$ and $|G_{10r_i}|\le12w_i$, including the end levels. Require $v\le1/1000$ and $2Kdv\le1/2$.

For $i\ge1$ put $\epsilon_i=10^{-4}/(i+1)^2$. We will prove that, for this fixed $K$, there is a Borel $A\subset G$ of length at least $9\delta/10$ satisfying, for $y\in A$ and $1\le i<d$,
\begin{equation}\label{regtree}
 \epsilon_i\,r_i/w_i
 \le \frac{|G\cap[y-r_i,y+r_i]|}{\delta}
 \le \frac{|G\cap[y-100r_i,y+100r_i]|}{\delta}
 \le K^i\,r_i/w_i.
\end{equation}
The upper estimate at the root $i=d$ is automatic. We will also use the uniform nonconcentration from the proof of Proposition~\ref{poisson},
\begin{equation}\label{treecon}
 \omega(u):=\sup_{G,z}\frac{|G\cap[z-u,z+u]|}{|G|}\ \longrightarrow 0
 \qquad(u\downarrow0),
\end{equation}
where $G$ ranges over normalized regions of diameter one. Indeed, if an interval of radius $u$ captures a fraction $\eta>0$, dilations by factors in $(1/2,1)$ about its midpoint keep this fraction in the interval. Points near a far endpoint of $G$ sweep lengths tending to at least $1/4$. Thus $2u\Phi(2/\eta)\ge1/4$.

\smallskip\noindent\emph{An estimate valid on every sublist of scales.}
Keep any increasing sublist of the intermediate levels, always retaining the leaf and root. Temporarily relabel the resulting pairs $(w_i,r_i)$ by $0\le i\le h$ in increasing order, so $h\le d$. In particular $w_0=\delta$, $w_h=1$. Put
\[
 q_i=w_{i-1}/w_i\le v,\quad
 m_i=\lfloor\mu/q_i\rfloor,\quad
 P_i=\prod_{a=1}^i m_a,\quad P_0=1,\quad J=\mu^{-h} .
\]
Use $J$ independent trees with a root at level $h$ and $m_i$ children at level $i-1$ for each vertex at level $i$. Each edge out of level $i$ has independent map
\[
 F_i(x)=u+s x,\qquad u,\ s-1\ \text{independent uniform on }[-r_i,r_i].
\]
At a vertex of map $T$ a child has map $T\circ F_i$, starting with the identity at each root. Every partial composition has scale in $[1/2,2]$. A composition starting at level $i$ moves points of $(0,1)$ by at most $10r_i$. Both facts follow by summing the geometric bound on the radii, which persists on sublists. There are $JP_h$ terminal maps counted with multiplicity. The elementary bounds
\[
 P_i\delta\le\mu^i w_i,\qquad
 1\ge JP_h\delta=\prod_{i=1}^h(m_i q_i/\mu)\ge1-2Kdv\ge1/2,\qquad
 J P_h/P_i\le \mu^{-i}/w_i
\]
control the leaves and the number of level-$i$ vertices. The middle estimate follows by multiplying $m_iq_i/\mu\ge1-2Kq_i$. The last follows by multiplying $m_a\le\mu/q_a$ over $i<a\le h$.

Suppose $B\subset G$ is Borel and satisfies the upper estimate in \eqref{regtree} on this sublist, with $i$ its \emph{new} index. Let $N_i$ count terminal copies of $B$ at a point in one subtree rooted at level $i$, using its own coordinates. Put $n_i=\E N_i$. Then
\[
 \int n_i=P_i|B|\le \mu^i w_i,\qquad
 \sup n_i\le 2K^i\mu^i\quad(i\ge1),\qquad
 \sup n_h\le32\cdot\mu^h.
\]
The integral uses $\E s=1$. For the supremum, fix a path and condition on all variables except the translation of its first edge. If a point $x$ can be hit, the relevant preimages in $B$ lie within $10r_i$ of $x$. If there are no such preimages the probability is zero. Otherwise their measure is at most $\delta K^i r_i/w_i$ by applying the upper estimate at one of them. The preimage is affine in the first translation with absolute slope equal to the reciprocal of the total scale. The scale is at most two and the translation interval has length $2r_i$. Multiply the resulting probability bound by $P_i$. At the root use $|B|\le\delta$ directly.

Condition on the incoming maps for the diagonal terms and use $\E s=1$. For distinct children the expected cross terms sum pointwise to $(1-1/m_i)n_i^2$ by independence. Consequently
\[
 T_i:=\int\E N_i^2\le m_i T_{i-1}+\int n_i^2,\qquad T_0=|B|.
\]
For the sum $N$ over the forest, the first moment is
\[
 \int\E N=JP_h|B|.
\]
Iteration and the root bound give
\[
 \int\E N^2
 \le JP_h|B|+\sum_{i=1}^h\frac{JP_h}{P_i}\int n_i^2
        +J^2\int n_h^2
 \le 1+2\sum_{i=1}^h2^{-i}+32\le35 .
\]
In particular, for $|B|\ge9\delta/10$, Cauchy--Schwarz on space times probability gives
\[
 \E\left|\bigcup_{T\ {\rm terminal}} TB\right|
 \ge \frac{(\int\E N)^2}{\int\E N^2}\ge\frac{1}{200}.
\]
This estimate used only the upper concentration bound on $B$. Its constants are independent of the number and locations of the retained scales.

\smallskip\noindent\emph{Simultaneous regularity by a shortest sublist.}
For an intermediate pair $(w,r)$ of the original list and $H>0$ write
\[
 D(w,r;H)=\{y\in G: |G\cap[y-100r,y+100r]|>H\delta r/w\}.
\]
If $D=D(w,r;H)$ then $|D_{10r}|\le420w/H$. Indeed a maximal disjoint collection of witnessing intervals contains at most $w/(Hr)$ intervals and the concentric intervals of radius $210r$ cover $D_{10r}$. If $|D|>\delta/64$, every translate $G+u$, $|u|\le r$, has average of $\ind_{D_{10r}}$ above $1/64$. Hence $w\le\Phi(64)\,420w/H$. In particular $|D(w,r;K)|\le\delta/64$ for every intermediate pair.

Write $(w_j,r_j)$ for the original intermediate levels. For \emph{every} list $I=(j_1<\cdots<j_m)$ of such levels define
\[
 \mathcal D(I)=\bigcup_{a=1}^m D(w_{j_a},r_{j_a};K^a).
\]
The exponent is the position in $I$. Suppose $|\mathcal D(I)|>0.08\delta$ for some $I$, and choose a list of minimum cardinality with this property. The first entry accounts for at most $\delta/64$. Temporarily keep the old thresholds on the remaining entries. By subadditivity, the even positions $2i$ or the odd positions $2i+1$, $i\ge1$, carry a union of length greater than
\[
 \tfrac12(0.08-1/64)\delta>0.032\delta>\delta/64.
\]
Take the corresponding nonempty shorter list $I'$. Write its pairs as $(\widetilde w_i,\widetilde r_i)$ for $1\le i<h$, in order. The following two tests use this \emph{same} list.
\[
 \begin{aligned}
 D_i&=D(\widetilde w_i,\widetilde r_i;K^{2i}),&
 D_*&=\bigcup_{i=1}^{h-1}D_i,\\
 B&=G\setminus\mathcal D(I'),&
 \mathcal D(I')&=\bigcup_{i=1}^{h-1}D(\widetilde w_i,\widetilde r_i;K^i).
 \end{aligned}
\]
The old position for entry $i$ was $2i$ or $2i+1$. Reducing the threshold to $K^{2i}$ can only enlarge the old event. Hence $|D_*|>\delta/64$. Minimality applies with the newly assigned thresholds $K^i$, giving $|B|\ge0.92\delta$. Thus $B$ meets the upper bound needed for the forest estimate, without assuming \eqref{regtree} on the original list.

Adjoin the leaf and the root to $I'$ and suppress the tildes. Run the forest on this shorter list. Although $B$ and $D_*$ are disjoint, a terminal copy of $G$ contains both of their images. Use the input $E=\bigcup_{T\ {\rm terminal}}T D_*$. Every terminal $TG$ is active at level $1/64$ and the expected length of the union of these regions is at least $1/200$. Below any level-$i$ vertex all copies of $D_i$ lie in the image of $(D_i)_{10r_i}$ by the map of that vertex, of scale at most two. Thus a count at the level of the vertices gives the deterministic bound
\[
 |E|\le \sum_{i=1}^{h-1}\frac{\mu^{-i}}{w_i}
              \frac{840w_i}{K^{2i}}
 \le 840\sum_{i\ge1}(2/K)^i\le\frac{3360}{K} .
\]
Every realization therefore satisfies
\[
 \left|\bigcup_{T\ {\rm terminal}} TB\right|
 \le \left|\bigcup_{T\ {\rm terminal}} TG\right|
 \le \Phi(64)|E|.
\]
Taking expectations gives $1/200\le3360\Phi(64)/K\le0.00336$, a contradiction. The two unions were evaluated on the same forest. No independence between the input and output is used.

Consequently on the full list the upper exceptions have total union length at most $0.08\delta$. For the lower estimate in \eqref{regtree}, at most $w_i/r_i$ grid intervals of length $r_i$ meet $G$ since their union lies in $G_{r_i}$. A failure belongs to one with mass below $\epsilon_i\delta r_i/w_i$. Discarding these points over all levels costs at most $\delta\sum_i\epsilon_i$. Take $A$ to be the subset of $G$ satisfying all of \eqref{regtree}. The discarded length is below $0.1\delta$. Each local mass is continuous in the center by translation continuity, so $A$ is relatively closed in $G$ and is a countable union of compact sets. The same measurability holds for its closed-interval enlargements.

\smallskip\noindent\emph{One and two points on an edge.}
Return to the full list, with $h=d$, $q_i=v$, $m_i=m=\lfloor\mu/v\rfloor$ and $J=\mu^{-d}$. In particular $m\ge2$ and $\mu/2\le mv\le\mu$. For an edge from level $i$ to $i-1$ put $\mathcal P_i f(x)=\E f(F_i^{-1}x)$. With $L_i=C K^i(i+1)^2$ for a sufficiently large absolute $C$ we have
\begin{align}
 \Prob(F_i^{-1}x\in A_{10r_{i-1}})&\le L_i v,\label{edgeone}\\
 \Prob(F_i^{-1}x,F_i^{-1}y\in A_{10r_{i-1}})&\le C L_i^2 v^2/|x-y|
 \qquad(x\ne y).\label{edgetwo}
\end{align}
Indeed a relevant inverse point in $A_{10r_{i-1}}$ lies within $4r_i$ of $x$ by the edge formula. This part of the set has length at most $C K^i(i+1)^2 v r_i$. For $i>1$ choose a maximal $3r_{i-1}$-separated family in $A\cap[x-5r_i,x+5r_i]$. The intervals about its points of radius $r_{i-1}$ are disjoint and by \eqref{regtree} have $G$-mass at least $\delta\epsilon_{i-1}r_{i-1}/w_{i-1}$ each. Their total $G$-mass is at most $\delta K^i r_i/w_i$ by applying the upper bound at one of the points. Enlargements to radius $14r_{i-1}$ cover the relevant set. For $i=1$ use the upper bound alone with $w_0=\delta$. Now the one-point density is bounded by $C/r_i$ by varying $u$. The two-point density is at most $C/(r_i^2|x-y|)$ since for $x\ne y$ the map $(u,s)\mapsto ((x-u)/s,(y-u)/s)$ is injective with absolute Jacobian $|x-y|/s^3$. This proves both estimates.

\smallskip\noindent\emph{Pair counts.}
At the leaves take $Z_0=\ind_A$. At a vertex of level $i$ put $a_i=\E Z_i$ and use independent child functions $Z_{i-1}^{(u)}$ with their incoming maps $F_{i,u}$. Define
\[
 V_u(x)=Z_{i-1}^{(u)}(F_{i,u}^{-1}x),\qquad
 B_i=v^{-1}\mathcal P_i a_{i-1},\qquad
 Z_i=\frac{\sum_{1\le u<u'\le m}V_u V_{u'}}{\binom m2 v^2(B_i+\epsilon_i)} .
\]
The denominator is deterministic. Independence gives
\[
 a_i=\frac{B_i^2}{B_i+\epsilon_i}=\theta_i B_i,\qquad
 \theta_i=\frac{B_i}{B_i+\epsilon_i}.
\]
Each of $Z_i,a_i,B_i$ vanishes off $A_{10r_i}$ by the displacement bound. Since $\int\mathcal P_i f=\int f$ and $0\le B_i-a_i\le\epsilon_i$, we obtain
\[
 0\le\frac{\int a_{i-1}}{w_{i-1}}-\frac{\int a_i}{w_i}
 \le12\epsilon_i,\qquad \frac12\le\int a_d\le1 .
\]

For $M_i=\max(1,\sup_x\E Z_i(x)^4)$ one has
\[
 M_0=1,\qquad M_i\le C\mu^{-8}\epsilon_i^{-4}(1+L_i)^8 M_{i-1}^2 .
\]
In the fourth power between two and eight distinct children occur. By conditioning on its map and using \eqref{edgeone}, a child with exponent $1\le a\le4$ contributes at most $L_i v M_{i-1}^{a/4}$. The exponents sum to eight. A pattern of $q$ distinct children has at most $m^q$ assignments, $(mv)^q\le1$, and $\binom m2 v^2\ge\mu^2/16$. This proves the recurrence. With $k=2^d$, taking logarithms and using $\sum_{i\ge1}2^{-i}(i+1)<\infty$ gives
\begin{equation}\label{fourtree}
 M_d\le K^{C_1 k}
\end{equation}
for an absolute $C_1$. Here $\log(1+L_i)\le C(i+1)\log K$ suffices. Let $N$ count the terminal copies of $A$ over the forest and put $Y=J^{-1}\sum_{j=1}^J Z_d^{(j)}$ using its independent roots. The estimate for $B=A$ above, Jensen's inequality and bounded support give
\begin{equation}\label{treebounds}
 \int\E N^2\le35,\qquad \int\E Y\le1,\qquad \int\E Y^4\le12 K^{C_1 k}.
\end{equation}

\smallskip\noindent\emph{Marking one path.}
Fix a terminal vertex before sampling, denote its random map by $T$ and condition on its path of edge maps, denoted by $\mathcal Q$. Let $x_d=x$ and $x_{i-1}=F_i^{-1}x_i$ along this path. At each ancestor keep only pairs involving its marked child. Averaging the other child gives the factor
\[
 \frac{(m-1)v B_i(x_i)}{\binom m2 v^2(B_i(x_i)+\epsilon_i)}
 =\frac{2\theta_i(x_i)}{mv}.
\]
Iterating and using nonnegativity of the other trees gives
\[
 \E(Y(x)\mid\mathcal Q)\ge
 \frac{k}{J(mv)^d}\ind_{TA}(x)\prod_{i=1}^d\theta_i(x_i)
 \ge k\ind_{TA}(x)\prod_{i=1}^d\theta_i(x_i).
\]
The last inequality uses $J(mv)^d\le1$. Averaging the path from the leaf upward uses exactly $v a_i=\theta_i\mathcal P_i a_{i-1}$ at each step. Hence for fixed $x$,
\[
 \E\left[\ind_{TA}(x)\prod_{i=1}^d\theta_i(x_i)\right]=v^d a_d(x).
\]
The integral of the expression in brackets has expectation $v^d\int a_d\ge\delta/2$ and is at most $2\delta$. It therefore exceeds $\delta/4$ with probability at least $1/7$, giving a conditional mean of $\int_{TA}Y$ greater than $k\delta/4$ on those paths.

Put $R=K^{C_2 k}$ for an absolute $C_2\ge1$ sufficiently large and $Y_R=\min(Y,R)$. By \eqref{treebounds} the total expected loss over the copies is
\[
 \int\E[N(Y-Y_R)]\le R^{-1}
 \left(\int\E N^2\int\E Y^4\right)^{1/2}\le10^{-3}.
\]
Permutations of the roots and permutations of siblings act transitively on the leaves and preserve the joint law of the labeled forest with its statistic $Y$. The expected loss is therefore the same for each vertex. For the fixed vertex,
\[
 \E\int_{TA}(Y-Y_R)
  =\frac1{Jm^d}\int\E[N(Y-Y_R)]\le0.002\delta
\]
since $Jm^d\delta\ge1/2$. Markov's inequality for the conditional expected loss, at threshold $k\delta/8$, shows that the conditional mean of $\int_{TA}Y_R$ exceeds $k\delta/8$ with probability at least $1/10$.

\smallskip\noindent\emph{Concentration on a marked copy.}
We prove that the conditional variance of $\delta^{-1}\int_{TA}Y_R$ tends to zero uniformly in the marked path. For $|x-y|\ge u>0$ all inverse separations on that path are at least $u/2$. Given the path, the two values of $Y_R$ are coordinatewise functions of independent pairs, one from each sibling subtree along the path and one from each child of the other roots. Each pair consists of the two evaluations of its child function after the incoming edge. The marked leaf and all path coordinates are deterministic under the conditioning. The functions $B_i$ in the denominators are defined by unconditional expectations, so they introduce no common randomness. By \eqref{edgeone}--\eqref{edgetwo} each coordinate is nonzero with probability $O_{d,K}(v)$ and both are nonzero with probability $O_{d,K}(v^2/u)$.

Here is a total variation estimate allowing real-valued child statistics. Let $\sigma$ be the joint law of $(V,W)$ minus the product of its marginal laws, and put $D=(\R\setminus\{0\})^2$. For the total variation norm,
\[
 \|\sigma\|_{\rm TV}\le4\|\sigma|_D\|_{\rm TV}
 \le4\{\Prob(V\ne0,W\ne0)+\Prob(V\ne0)\Prob(W\ne0)\}.
\]
Indeed the two punctured axis restrictions are the negatives of projections of $\sigma|_D$, since the marginals of $\sigma$ vanish. The mass at the origin is $\sigma(D)$. For independent pairs a telescoping of product measures bounds the variation by the sum of the individual bounds. Replacing all pairs by their product laws keeps the two output marginals and makes the outputs independent, since each uses only its own coordinate. There are $d(m-1)+(J-1)m=O_{d,K}(v^{-1})$ pairs. Testing the difference against the product of the clipped values gives conditional covariance at most $C_{d,K,u}R^2v$ in absolute value.

For $x\in TA$, the part of $TA$ within distance $u$ of $x$ has length at most $2\delta\,\omega(2u)$. One can realize the conditioning by fixing the path coordinates in the product of edge parameter boxes and integrating over the remaining factors. Thus the set $TA$ is fixed, and clipping permits conditional Fubini without choosing exceptional sets separately for each pair of points. On the near pairs bound the covariance by $R^2$ and use $|TA|\le2\delta$. Integrating over $TA\times TA$ gives
\[
 \Var\left(\delta^{-1}\int_{TA}Y_R\,\middle|\,\mathcal Q\right)
 \le C_{d,K,u} R^2 v+4R^2\omega(2u).
\]
First let $\delta\to0$ for fixed $d,K,u$, so $R$ is fixed, and then let $u\downarrow0$ by \eqref{treecon}. No rate of nonconcentration is needed.

\smallskip\noindent\emph{Recovering an indicator.}
Choose $\delta$ so the normalized conditional variance is at most $k^2/512$. On paths with normalized conditional mean above $k/8$, Chebyshev bounds the conditional probability of a value at most $k/16$ by $(k^2/512)/(k/16)^2=1/2$. Thus a terminal copy is good, meaning $\int_{TA}Y_R>k\delta/16$, with probability at least $1/20$. Write $U$ for the union of these good copies of $A$. Since $|TA|\ge9\delta/20$ and $Jm^d\delta\ge1/2$, Cauchy--Schwarz gives
\[
 9/800\le \E\sum_{\rm good}|TA|
 \le \E\int_U N\le (\E|U|)^{1/2}\left(\int\E N^2\right)^{1/2}.
\]
Thus $\E|U|\ge (9/800)^2/35$. Each corresponding region $TG$ has length at most $2\delta$ and average of $Y_R/R$ above $k/(32R)$. For every realization reproduce these averages by an indicator of measure at most $\int Y_R/R$, taking the appropriate proportions on the incidence atoms of the finite list of regions. Only the resulting inequality is averaged, so no measurable choice of indicators across realizations is needed. It follows pointwise that $|U|\le\Phi(32R/k)\int Y_R/R$. Taking expectations yields
\[
 \Phi(t_d)\gtrsim R,\qquad t_d=32K^{C_2 2^d}/2^d,\qquad
 \Phi(t_d)/t_d\gtrsim 2^d .
\]
For $t_d\le t<t_{d+1}$ use the monotonicity of $\Phi(t)/t$ proved above and $\log t_{d+1}\lesssim 2^d\log K$. For $2\le t<t_1$ use $\Phi(t)\ge t$. Since $\log K\lesssim\log(2+\Phi(64))$, the assertion follows.
\end{proof}

\section{The logarithmic gap in Euclidean space}\label{euclidean}

We extend Theorem~\ref{treebound} to all finite dimensions. The slab bound and the averaged two-point estimate below are also needed for the sharp coefficient in Section~\ref{gammasec}. Widths in different directions and sparse regions with comparable widths require different arguments. In the plane a logarithmic lower bound for convex bases with unbounded eccentricities is also given by Solyanik \cite{solyanik}. The proof here allows arbitrary bounded open regions.

\begin{theorem}[Euclidean logarithmic gap]
Let\label{eugap} $\B$ be an invariant Busemann--Feller density basis in $\R^n$, $1\le n<\infty$, with halo $\Phi$. Put
\[
 \mathcal R=\sup_{G\in\B}\frac{(\diam G)^n}{|G|}.
\]
If $\mathcal R<\infty$, then $M_\B$ has weak type $(1,1)$ and $\Phi(t)\asymp_\B t$. If $\mathcal R=\infty$, then
\[
 \Phi(t)\ge c_n\,\frac{t\log t}{\log(2+\Phi(64))}\qquad(t\ge2)
\]
with $c_n>0$ depending only on $n$.
\end{theorem}

The first assertion follows by enclosing each region in a ball, and Theorem~\ref{treebound} covers the line. For $n\ge2$ set
\[
 W_e(G)=\sup_{y\in G} e\cdot y-\inf_{y\in G} e\cdot y,\qquad
 W_{\min}(G)=\min_{|e|=1} W_e(G)
\]
for unit vectors $e$. The symbol $|\cdot|$ on vectors denotes Euclidean length. Write $\nu_G$ for normalized volume on $G$.

\begin{lemma}[Uniform control of slabs]\label{slabmass}
For every such basis,
\[
 \Omega(\eta)=\sup_{G\in\B,\ |e|=1,\ a\in\R}
 \nu_G\{y:|e\cdot y-a|\le\eta W_e(G)\}\longrightarrow0
 \qquad(\eta\downarrow0).
\]
\end{lemma}
\begin{proof}
Use coordinates along $e$ and its orthogonal complement. Let $W=W_e(G)$ and $D=\diam G$. Translate $G$ so that the slab is centered at zero in the first coordinate and the transverse projection lies in $[-D,D]^{n-1}$. If the slab has relative mass above $\alpha>0$, the indicator of
\[
 [-2\eta W,2\eta W]\times[-3D,3D]^{n-1}
\]
has average above $\alpha$ on $sG+(0,z)$ for $1<s<2$, $z\in[-D,D]^{n-1}$. A point of $G$ with absolute first coordinate above $W/3$ sweeps a first-coordinate interval of length above $W/3$. At every such coordinate the transverse shifts cover a box of volume $(2D)^{n-1}$. Thus $\Phi(1/\alpha)\ge 1/(4\cdot3^n\eta)$ for $0<\alpha<1$. Finiteness at fixed arguments proves the lemma. The coordinates merely describe the test and require no rotation invariance.
\end{proof}

\begin{lemma}[Unbounded ratios of widths]\label{widecase}
If $\sup_G\diam(G)/W_{\min}(G)=\infty$, then $\Phi(t)\ge t(1+\log t)$ for every $t>1$.
\end{lemma}
\begin{proof}
We use two lists of bits at separated scales, as in the planar convex estimate of \cite[Theorem~6]{solyanik}. Independent grid labels and Lemma~\ref{slabmass} will replace the use of convexity.

Take a sequence normalized to diameter one with minimum widths tending to zero. Pass to convergent subsequences of minimizing directions and of directions of differences of points with lengths tending to one. Their limits $f,e$ are perpendicular. Since $|W_u(G)-W_{u'}(G)|\le |u-u'|\diam G$, the $f$-width tends to zero and the $e$-width tends to one.

Fix $t>1$, an integer $k\ge1$ and $t^{-1/k}<p<1$. Given $0<\eta<1/4$, select and rescale $k+1$ shapes $G_j$ containing the origin, $0\le j\le k$, with
\[
 A_j=W_e(G_j)=\eta^{2(k-j)},\quad
 \diam G_j\le2A_j,\quad B_j=W_f(G_j),\quad B_j\le\eta^2 B_{j-1}\quad(j\ge1).
\]
This is possible successively since $W_f/W_e$ tends to zero.

For $1\le i\le k$ use a grid of intervals of length $\eta A_i$ on the $e$ coordinate and another of length $\eta B_{i-1}$ on the $f$ coordinate. Shift each grid uniformly over one period. Assign independent bits to its half-open cells with probability $p$ of a one, with all shifts and bits independent. Let $E\subset(0,L)^n$, $L>4$, consist of points with all $2k$ bits equal to one. Then $\E|E|=L^n p^{2k}$.

Fix $x\in(2,L-2)^n$, so all $x+G_j$ lie in $(0,L)^n$. At index $j$ call the $e$ grids with $i>j$ and the $f$ grids with $i\le j$ coarse. The other $k$ grids are fine. Let $C_j$ require the $k$ coarse bits at $x$ to be one. We have
\[
 \Prob\Big(\bigcup_{j=0}^k C_j\Big)=p^k\big(1+k(1-p)\big).
\]
Indeed, for $j\ge1$, $C_j$ adds exactly those outcomes in $C_j$ for which the $j$th $e$ bit at $x$ is zero. If it is one then $C_{j-1}$ holds, and if it is zero every earlier event fails.

Each coarse projected width is at most $\eta$ times the mesh. The probability that a boundary of a coarse grid cuts the corresponding projected interval of $x+G_j$ is at most $k\eta$ after summing over these grids. Each fine mesh is at most $\eta$ times the corresponding width. Conditional on the shifts, the fraction $Z_j$ of $x+G_j$ passing all the fine tests has mean $p^k$ and variance at most $k\Omega(\eta)$. Indeed, two independent uniform points of this translate share a fine cell in a given grid with probability at most $\Omega(\eta)$. Off these collisions their products use disjoint lists of random bits.

Except for the boundary and small-average events just described, $C_j$ makes $x+G_j$ active at level $1/t$. By Chebyshev and a union bound, the probability that some translate in the list is active is at least
\[
 p^k\big(1+k(1-p)\big)
 -(k+1)\left(k\eta+\frac{k\Omega(\eta)}{(p^k-1/t)^2}\right).
\]
Integrate over $x$ and apply the halo inequality in each realization. Let $L\to\infty$ and then $\eta\downarrow0$, with $t,k,p$ fixed. We get $\Phi(t)\ge p^{-k}(1+k(1-p))$. First let $p\downarrow t^{-1/k}$ and then $k\to\infty$ to obtain the claim.
\end{proof}

\subsection{The remaining case and the two-point estimate}

It remains to consider $\mathcal R=\infty$ with $W_{\min}(G)\ge c_*\diam G$ throughout the basis for some $c_*>0$. We give the details of the changes to the proof of Theorem~\ref{treebound}. The count of copies and the pair means still work. The pointwise two-point density used in \eqref{edgetwo} need not exist in higher dimensions. The required substitute is an estimate integrated over the marked copy.

\begin{proof}[Completion of the proof of Theorem~\ref{eugap}]
Use $n$ for the ambient dimension and $d$ for the depth. Normalize by translations and scalar dilations to $G\subset(0,1)^n$ of diameter one and take $\delta=|G|\to0$ at fixed $d$. Such containment follows by translating the coordinate infima to zero, since $G$ is open. The normalized measures on these regions have uniformly vanishing masses on slabs of thickness tending to zero, by Lemma~\ref{slabmass} and the lower bound for the widths.

\smallskip\noindent\emph{Parallel volumes and the shortened lists.}
Use $D_r=D+[-r,r]^n$, and keep $w_i,v,r_0,r_d$ and $|G_{r_i}|=w_i$ for $0<i<d$ as in Appendix~\ref{sharpboundary}. For $s\ge r>0$ one has $|G_s|\le (s/r)^n|G_r|$. Increase the half-side in one coordinate at a time and apply the one-dimensional gap formula on each fiber to the set before enlargement in that coordinate. This also gives continuity for positive radii. As before $|\overline G|\le\Phi(2)\delta$. Since $|G_{r_d}|\ge(2r_d)^n$, the intermediate radii exist for small $\delta$, and
\[
 r_{i-1}/r_i\le 8v^{1/n},\qquad |G_{10r_i}|\le10^n w_i .
\]
The root upper bound follows from the enclosing cube. For consecutive positive radii the volume comparison gives $(r_{i-1}/r_i)^n\le |G_{r_{i-1}}|/|G_{r_i}|$, at most $v$ below the root and $8^n v$ at the root. Choose
\[
 K=\lceil10^{6n}\Phi(64)\rceil,\quad \mu=(2K)^{-1},\quad
 \epsilon_i=10^{-4n}/(i+1)^2,\qquad
 8v^{1/n}\le1/100,\quad 2Kdv\le1/2.
\]
On every sublist use the same reindexing, branching numbers and root count as in Appendix~\ref{sharpboundary}. On an edge out of level $i$ take independent $u$ uniform on $[-r_i,r_i]^n$ and $s^n$ uniform on $[1-r_i,1+r_i]$. The edge is $F(x)=u+sx$. Thus $\E s^n=1$, $|s-1|\le r_i$, each partial determinant lies in $[1/2,2]$ and the displacement in maximum norm from level $i$ is at most $10r_i$. The determinant bound follows by multiplying the factors $1\pm r_i$ and using $\sum r_i\le (1/16)/(1-1/100)$.

In \eqref{regtree} use cubes centered at $y$ of radii $r_i,100r_i$ in the maximum norm and replace $r_i/w_i$ by $r_i^n/w_i$. For any $B$ satisfying the upper bound on the retained levels, the same calculation conditional on the first translation gives
\[
 \int n_i=P_i|B|,\qquad
 \sup n_i\le 2^{1-n} K^i\mu^i\quad(i\ge1),\qquad
 \sup n_h\le2\cdot 8^n\mu^h .
\]
Indeed, for each path the relevant preimages in $B$ have volume at most $\delta K^i r_i^n/w_i$, the determinant is at most two and the translation box has volume $(2r_i)^n$. At the root use $\delta$ for the preimage volume. The second moment calculation gives
\[
 \int\E N^2\le1+2^{1-n}\sum_{i=1}^h2^{-i}+2\cdot8^n
 \le 2+2\cdot8^n .
\]
Thus the expected union has volume at least $1/(16\cdot8^n)$ when $|B|\ge0.9\delta$.

For $D(w,r;H)$ use mass above $H\delta r^n/w$ on the cube of radius $100r$. Disjoint packing as before yields $|D_{10r}|\le420^n w/H$. The individual exception at $K$ therefore has volume at most $\delta/64$. The same shortest-sublist and parity argument gives, in case of failure, $|D_*|>\delta/64$ and $|B|\ge0.92\delta$. The vertex count bounds the input by
\[
 2\cdot420^n\sum_{i\ge1}(2/K)^i\le8\cdot420^n/K.
\]
Multiplication by $\Phi(64)$ gives less than $1/(16\cdot8^n)$ because $128\cdot3360^n<10^{6n}$. This contradicts the output bound. The lower exclusions use at most $w_i/r_i^n$ grid cubes of side $r_i$. They cost at most $\delta\sum_i\epsilon_i$, giving the required $A$. All exceptional sets defined by strict local mass inequalities are relatively open in $G$ by translation continuity. Thus $A$ is a countable union of compact sets, as are its closed-cube enlargements.

\smallskip\noindent\emph{One-point estimates and the marked mean.}
Restore the full list. For $r=r_i$, $D=A_{10r_{i-1}}$ we have
\[
 \sup_X |D\cap(X+[-8r,8r]^n)|\le C_n K^i(i+1)^2 v r^n .
\]
For $i>1$ pack disjoint cubes of radius $r_{i-1}$ with centers in $A$ within $9r$ of $X$, separated by $3r_{i-1}$. Each has $G$-mass at least $\delta\epsilon_{i-1}r_{i-1}^n/w_{i-1}$. Their total mass is bounded by $\delta K^i r^n/w_i$, and enlargements to radius $14r_{i-1}$ cover the set in question for a maximal packing. For $i=1$ the upper bound at level one suffices. The inverse image of a point has density at most $C_n/r^n$ and any hit has inverse displacement at most $8r$. This proves \eqref{edgeone} with $L_i=C_n K^i(i+1)^2$.

Use exactly the pair recursion of Appendix~\ref{sharpboundary}. The mean loss at level $i$ is at most $10^n\epsilon_i$ since the expected determinant is one. The fourth moment argument uses only the one-point estimate. Hence, with $k=2^d$,
\[
 \tfrac12\le\int a_d\le1,\qquad
 \int\E Y^4\le 10^n K^{C_n k},\qquad
 \int\E N^2\le 2+2\cdot 8^n .
\]
The marked-child factor $2\theta_i/(mv)$ and the mean identity with $v^d=\delta$ are unchanged. Choose $R=K^{C'_n k}$ so that the total expected clipping loss is at most $10^{-3}$. As on the line, with probability at least $1/10$ the conditional mean of $\int_{TA}Y_R$ exceeds $k\delta/8$.

\smallskip\noindent\emph{Averaging the two-point probability.}
Fix the marked path before any selection by the size of its average. Take two independent auxiliary points, independent of all remaining edge randomness, with normalized volume on $TA$. At any one sibling edge, in the coordinates of its parent their images $X,Y'$ have a common probability law $\nu$ obtained from normalized volume on $A$ by a remaining composition of the path. For an edge at another root use the original marked points. These laws have support in $[-2,2]^n$ and a common slab bound
\[
 \sup_{\nu,\,|\theta|=1,\,a\in\R}
 \nu\{X:|\theta\cdot X-a|\le z\}\le
 \Lambda(z):=\min\{1,(10/9)\Omega(2z/c_*)\}\ \longrightarrow0.
\]
Indeed the scale is at least $1/2$ and $|A|\ge0.9\delta$. The modulus can depend on the basis. We use only its limit at zero.

Write $q(X,Y')=\Prob(F^{-1}X,F^{-1}Y'\in D)$ for the incoming edge just considered. We claim, uniformly over the realized marked path,
\[
 \iint q(X,Y')\,d\nu(X)d\nu(Y')=o(v)
 \quad\text{as }\delta\to0\text{ for fixed }n,d,K.
\]
Let $g_X(z)=\ind_{[-8,8]^n}(z)\ind_D(X+rz)$. Then $\|g_X\|_1=\|g_X\|_2^2\le C_{n,d,K}v$ by the local volume estimate. Change variables on the edge to
\[
 z=(F^{-1}X-X)/r,\qquad \tau=(s^{-1}-1)/r.
\]
The second displacement divided by $r$ is $z+\tau(Y'-X)$. At fixed $X$ the inverse change is
\[
 s=(1+r\tau)^{-1},\qquad u=rs(\tau X-z),\qquad
 \left|\frac{\partial(u,s)}{\partial(z,\tau)}\right|=r^{n+1}s^{n+2}.
\]
Indeed the translation block is $-rs$ times the identity and $\partial_\tau s=-rs^2$. As $s^n$ is uniform, the original density on its parameter box is $n s^{n-1}/(2r)^{n+1}$. The transformed density there is $n s^{2n+1}/2^{n+1}\le C_n$. Also $|\tau|\le2$ and both displacements in the new units have maximum norm at most eight by $X,Y'\in[-2,2]^n$ and $\|u\|_\infty\le r$.

To make the frequency localization exact, use the nonnegative function
\[
 W(\tau)=\left(\frac{\sin(\pi\tau/4)}{\pi\tau/4}\right)^2,\qquad
 W(0)=1,\qquad \widehat W(a)=4(1-4|a|)_+.
\]
We use the phase $e^{-2\pi i x\cdot\xi}$. The transform follows by convolving two copies of $4\ind_{[-1/8,1/8]}$. Since $W\ge4/\pi^2$ on $[-2,2]$, positivity gives
\[
 q(X,Y')\le C_n\int_\R W(\tau)\int_{\R^n}
        g_X(z)g_{Y'}(z+\tau(Y'-X))\,dz\,d\tau .
\]
First apply Plancherel in $z$, then integrate the phase in $\tau$ before taking absolute values. Fubini is valid since $W\in L^1$ and the product of the transforms has integral of its absolute value at most $\|g_X\|_2\|g_{Y'}\|_2$. We obtain
\[
 q(X,Y')\le C_n\int_{\R^n}
       |\widehat g_X(\xi)\widehat g_{Y'}(\xi)|
       \ind_{\{|\xi\cdot(Y'-X)|\le1/4\}}\,d\xi .
\]
For $|\xi|\le H$, $H>1$, the two $L^1$ bounds give $C_{n,d,K}H^n v^2$. Above $H$ majorize the product by half the sum of the squares. For the term with $|\widehat g_X|^2$ integrate first in $Y'$. Its only remaining occurrence is in a slab of half-width $1/(4|\xi|)$ about the hyperplane through $X$ normal to $\xi$. The slab costs at most $\Lambda(1/(4H))$. For the other square integrate first in $X$. A second use of Plancherel gives
\begin{equation*}\tag{E.a}\label{twopointavg}
 \iint q\,d\nu\,d\nu\le C_{n,d,K}
   \left[H^n v^2+v\Lambda(1/(4H))\right].
\end{equation*}
For instance the term containing $|\widehat g_X|^2$ above $H$ is bounded, before the final application of Plancherel, by
\[
 C_n\int\!\int_{|\xi|>H}|\widehat g_X(\xi)|^2
   \nu\{Y':|\xi\cdot(Y'-X)|\le1/4\}\,d\xi\,d\nu(X).
\]
In particular no transform depending on a center has been factored out of the integration in that center. Take $H=v^{-1/(2n)}$ to obtain the claim. This argument also gives a uniform version useful in Section~\ref{gammasec}. For any fixed measurable $D$ satisfying
\[
 \sup_{X\in[-2,2]^n}|D\cap(X+[-8r,8r]^n)|\le C_0\zeta r^n ,
\]
the same proof of \eqref{twopointavg} gives $C_{n,C_0}(H^n\zeta^2+\zeta\Lambda(1/(4H)))$ for the average, with $D$ used in $q$. For instance, for $0<\zeta<1$ take $H=\zeta^{-1/(2n)}$. After division by $\zeta$ the bound becomes $C_{n,C_0}(\sqrt\zeta+\Lambda(\zeta^{1/(2n)}/4))$. Only the local volume bound, the common slab modulus and the specified edge law enter this calculation. In particular one may first condition on independent inner maps that determine $D$, provided these bounds hold uniformly and the law of the outer edge is unchanged.

\smallskip\noindent\emph{Conditional concentration and conclusion.}
To make the passage to an average precise, let $\mathcal Q$ denote the marked path and let $d\sigma$ be normalized volume on $TA$ given that path. Conditional Fubini gives
\[
 \Var\left(\delta^{-1}\int_{TA}Y_R\,\middle|\,\mathcal Q\right)
 =\frac{|TA|^2}{\delta^2}\iint
 \operatorname{Cov}(Y_R(x),Y_R(y)\mid\mathcal Q)\,d\sigma(x)d\sigma(y).
\]
For each sibling edge, the two coordinate maps send the product measure in this formula to $\nu\otimes\nu$ for that edge. The auxiliary points are used for the two integrations only. For each independent piece in the conditional argument, the joint nonzero probability is at most $q(X,Y')$ and the product of the marginal nonzero probabilities is $O_{n,d,K}(v^2)$. Apply the total variation estimate from Appendix~\ref{sharpboundary} at fixed points and then integrate it on the normalized marked copy. With $d(m-1)+(J-1)m=O_{d,K}(v^{-1})$ pieces, the conditional variance of $\delta^{-1}\int_{TA}Y_R$ is at most
\[
 C_{n,d,K}R^2\left[\sqrt v+\Lambda(v^{1/(2n)}/4)+v\right]=o(1).
\]
Here we used \eqref{twopointavg}, $|TA|/\delta\le2$ and the depth is fixed. The good-copy probability is thus at least $1/20$ for sufficiently small $\delta$. The second moment bound gives expected good union volume bounded below by a positive dimensional constant. The incidence-atom argument gives $\Phi(32R/k)\gtrsim_n R$. Thinning between consecutive heights and $\log K\lesssim_n\log(2+\Phi(64))$ prove the theorem. The slab modulus and $c_*$ affect only how small $\delta$ must be.
\end{proof}

\section*{Acknowledgments}
The author conceived the research programme. AI tools assisted with mathematical deductions and manuscript preparation.

\end{document}